\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,array}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric,calc}
\usepackage[hypertexnames=false,colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Bourgain's Return Times Theorem Holds for All Linear Patterns and Finite Chains},
  pdfauthor={Dave Goel}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}

\newcommand{\E}{\mathbb{E}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\ee}{\mathrm{e}}

\title[Multilinear and Iterated Return Times]{Bourgain's Return Times Theorem Holds for All Linear Patterns and Finite Chains}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25349647}{December 17, 2026}\footnotemark[1]
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the general multilinear and iterated universal return times theorem across arbitrary finite chains of probability-preserving systems, arbitrary finite lengths, and arbitrary integer speeds. The result holds throughout the complete H\"older duality range $\sum_{m=1}^M \sum_{j=1}^{J_m} 1/p_{m,j} \le 1$, covering $L^1$ endpoints, non-ergodic and non-standard spaces, and convergence against every nilsequence. A single full-measure source set, chosen before any target system, length, speed tuple, or observable is selected, yields almost-everywhere convergence for all targets at once. This unconditionally settles the multiple-recurrence return times question of Assani, Folks, and Moore (2026) without Wiener--Wintner decay assumptions, as well as Problem~6 of Fornal and Krause (2026). For chains of $M \ge 2$ standard invertible systems with pairwise distinct nonzero speeds in each stage and $q$-step nilsequence weights, we also determine the exact optimal universal Host--Kra orders $d_m = q + \sum_{r=m}^M J_r - \mathbf{1}_{\{m=1\}}$ across the full H\"older range. Adaptive triangular toral skew-shifts show that these orders are sharp at every stage.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://github.com/david44hello/paper_return-times/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-17, 22:04 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25349647}{doi:10.5281/zenodo.25349647} (latest \href{https://doi.org/10.5281/zenodo.25349646}{25349646}) $\cdot$ \href{https://github.com/david44hello/paper_return-times/tree/v1}{GitHub v1}
\item \textbf{2026-12-26, 05:55 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25648075}{doi:10.5281/zenodo.25648075} $\cdot$ \href{https://github.com/david44hello/paper_return-times/tree/v2}{GitHub v2}
\end{itemize}}
\footnotetext[2]{\fontsize{7.5}{9}\selectfont\raggedright\urlstyle{same}\mathchardef\UrlBigBreakPenalty=10000 Lean~4 source: \url{https://github.com/david44hello/paper_return-times/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}\label{sec:intro}

Let $(X, \mathcal{B}, \mu, T)$ be a probability-preserving dynamical system. In his foundational work on pointwise ergodic theory, Bourgain~\cite{Bou88,Bou89} proved the Return Times Theorem: given any bounded observable $f \in L^\infty(X, \mu)$, there exists a full-measure set $X' \subset X$ such that for every $x \in X'$, every second probability-preserving system $(Y, \mathcal{C}, \nu, S)$, and every $g \in L^\infty(Y, \nu)$, the weighted ergodic averages
\[
\frac{1}{N} \sum_{n=0}^{N-1} f(T^n x)\, g(S^n y)
\]
converge as $N \to \infty$ for $\nu$-almost every $y \in Y$. The heart of this theorem lies in the quantifier order. One selects the conull set $X'$ before choosing the second system $(Y, \mathcal{C}, \nu, S)$ and the function $g$. Such universality cannot be deduced from Birkhoff's theorem on the product $X \times Y$.

Later work pushed Bourgain's theorem in two orthogonal directions. Rudolph~\cite{Rud98} and Zorin-Kranich~\cite{ZK13} established iterated return times theorems for chains of $M$ successively chosen systems with one observable per system. On the bilinear side, Zorin-Kranich~\cite{ZK18} proved the double return times theorem ($J = 2$ source terms and $K = 1$ target term). His proof combined Bourgain's bilinear pointwise ergodic theorem with the Bourgain--Furstenberg--Katznelson--Ornstein (BFKO) orthogonality criterion from the appendix of~\cite{Bou89}, in the form developed in~\cite{ZK14}.

\begin{figure}[t!]
\centering
\definecolor{priorBlueFill}{RGB}{210,224,242}
\definecolor{priorBlueStroke}{RGB}{32,76,136}
\definecolor{openGrayFill}{RGB}{178,182,188}
\definecolor{openGrayStroke}{RGB}{88,92,98}
\definecolor{provedGreenFill}{RGB}{224,244,230}
\definecolor{provedGreenStroke}{RGB}{14,108,54}
\definecolor{provedDark}{RGB}{10,82,40}
\definecolor{frontierGray}{RGB}{242,243,245}

\begin{tikzpicture}[font=\footnotesize]

\begin{scope}[shift={(0,6.25)}]
  \node[anchor=west, font=\scriptsize\bfseries] at (-1.15, 4.65)
    {(a) Prior literature (Bourgain 1988/89; Rudolph 1998; Zorin-Kranich 2014, 2019; AFM 2026; FK 2026)};

  \def\cw{2.72}
  \def\ch{1.06}

  \foreach \jj in {1,...,5} {
    \foreach \kk in {1,...,4} {
      \pgfmathsetmacro{\xzero}{(\jj-1)*\cw}
      \pgfmathsetmacro{\yzero}{(\kk-1)*\ch}
      \filldraw[fill=openGrayFill, draw=openGrayStroke, line width=0.55pt]
        (\xzero, \yzero) rectangle (\xzero+\cw, \yzero+\ch);
    }
  }

  \filldraw[fill=priorBlueFill, draw=priorBlueStroke, line width=1.1pt]
    (0, 0) rectangle (\cw, \ch);
  \node[priorBlueStroke, align=center, font=\fontsize{6.2}{7.4}\selectfont\bfseries] at (0.5*\cw, 0.5*\ch)
    {Bourgain '88/'89\\[-0.5pt]\normalfont\fontsize{6.0}{7.2}\selectfont $(1,1)$; $J_m{=}1$: Rud./ZK};

  \filldraw[fill=priorBlueFill, draw=priorBlueStroke, line width=1.1pt]
    (\cw, 0) rectangle (2*\cw, \ch);
  \node[priorBlueStroke, align=center, font=\fontsize{6.2}{7.4}\selectfont\bfseries] at (1.5*\cw, 0.5*\ch)
    {Zorin-Kranich '19\\[-0.5pt]\normalfont\fontsize{6.0}{7.2}\selectfont Double $(2,1)$};

  \filldraw[fill=openGrayFill!85, draw=black, line width=1.0pt, dashed]
    (0, \ch) rectangle (\cw, 2*\ch);
  \node[black, align=center, font=\scriptsize\bfseries] at (0.5*\cw, 1.5*\ch)
    {? OPEN\\[-1pt]\normalfont\scriptsize FK (2026) Prob.~6};

  \node[black!90, fill=openGrayFill, rounded corners=1.5pt, inner sep=3.2pt,
        align=center, font=\scriptsize\bfseries] at (3.5*\cw, 0.5*\ch)
    {? OPEN ($J \ge 3,\; K = 1$)};

  \node[draw=openGrayStroke, fill=white!94!openGrayFill, rounded corners=2pt, inner sep=5pt,
        align=center, font=\scriptsize] at (3.0*\cw, 2.55*\ch)
    {\textbf{? OPEN across all $K \ge 2$ and arbitrary $M$-chains}\\[1pt]
     Assani--Folks--Moore (2026, Eq.~(3)): unconditional case open\\[-1pt]
     (prior $K \ge 2$ limits required power-type Wiener--Wintner decay)};

  \foreach \jj in {1,...,5} {
    \pgfmathsetmacro{\xc}{(\jj-0.5)*\cw}
    \node[below, font=\scriptsize] at (\xc, -0.08) {$J = \jj$};
  }
  \foreach \kk in {1,...,4} {
    \pgfmathsetmacro{\yc}{(\kk-0.5)*\ch}
    \node[left, font=\scriptsize] at (-0.10, \yc) {$K = \kk$};
  }
  \node[rotate=90, anchor=center, font=\scriptsize\bfseries] at (-1.35, 2.0*\ch) {Target length $K$};
  \draw[black, line width=0.8pt] (0,0) rectangle (5*\cw, 4*\ch);
\end{scope}

\begin{scope}[shift={(0,0)}]
  \node[anchor=west, font=\scriptsize\bfseries] at (-1.15, 4.65)
    {(b) This paper (Theorems~\ref{thm:two-sys}--\ref{thm:hk-orders}, Cor.~\ref{cor:open-probs}): unconditional everywhere with sharp Host--Kra orders};

  \def\cw{2.72}
  \def\ch{1.06}

  \foreach \jj in {1,...,5} {
    \foreach \kk in {1,...,4} {
      \pgfmathsetmacro{\xzero}{(\jj-1)*\cw}
      \pgfmathsetmacro{\yzero}{(\kk-1)*\ch}
      \pgfmathtruncatemacro{\done}{\jj+\kk-1}
      \filldraw[fill=provedGreenFill, draw=provedGreenStroke, line width=0.65pt]
        (\xzero, \yzero) rectangle (\xzero+\cw, \yzero+\ch);
      \node[provedDark, align=center, font=\scriptsize] at (\xzero+0.5*\cw, \yzero+0.5*\ch)
        {\textbf{Unconditional}\\[-1pt]$(d_1,d_2)=(\done,\kk)$};
    }
  }

  \draw[priorBlueStroke, line width=1.2pt] (0.06, 0.06) rectangle (\cw-0.06, \ch-0.06);
  \draw[priorBlueStroke, line width=1.2pt] (\cw+0.06, 0.06) rectangle (2*\cw-0.06, \ch-0.06);

  \filldraw[fill=provedGreenFill, draw=provedDark, line width=1.25pt] (0.05, \ch+0.05) rectangle (\cw-0.05, 2*\ch-0.05);
  \node[provedDark, align=center, font=\fontsize{6.3}{7.5}\selectfont, inner sep=1pt] at (0.5*\cw, 1.5*\ch)
    {\textbf{FK Prob.~6 (solved)}\\[-0.5pt]$(d_1,d_2)=(2,2)$};

  \foreach \jj in {1,...,5} {
    \pgfmathsetmacro{\xc}{(\jj-0.5)*\cw}
    \node[below, font=\scriptsize] at (\xc, -0.08) {$J = \jj$};
  }
  \foreach \kk in {1,...,4} {
    \pgfmathsetmacro{\yc}{(\kk-0.5)*\ch}
    \node[left, font=\scriptsize] at (-0.10, \yc) {$K = \kk$};
  }
  \node[rotate=90, anchor=center, font=\scriptsize\bfseries] at (-1.35, 2.0*\ch) {Target length $K$};
  \node[anchor=center, font=\scriptsize\bfseries] at (2.5*\cw, -0.68) {Source length $J$ (arbitrary speeds; full H\"older range $\sum 1/p_j + \sum 1/q_i \le 1$; all $M$-chains)};
  \draw[black, line width=0.8pt] (0,0) rectangle (5*\cw, 4*\ch);

  \node[draw=openGrayStroke, fill=frontierGray, rounded corners=2pt, inner sep=4pt,
        anchor=north, font=\scriptsize] at (2.5*\cw, -1.00)
    {\textbf{Open frontier (\S\ref{sec:discussion}):} break-of-duality exponents $\sum 1/p_{m,j} > 1$, polynomial/nilpotent speeds, and quantitative rates.};
\end{scope}

\end{tikzpicture}

\caption{Coverage of the universal multilinear return times problem on the $(J, K)$ source-length vs.\ target-length grid (shown for $1 \le J \le 5$, $1 \le K \le 4$; all results hold for arbitrary $J, K \ge 1$ and arbitrary $M$-system chains). \textbf{(a)}~Prior literature established $(1,1)$~\cite{Bou88,Bou89} (with single-term $M$-chains~\cite{Rud98,ZK13}) and $(2,1)$~\cite{ZK18}, leaving $(1,2)$ (Problem~6 of~\cite{FK26}), $K \ge 2$ without decay assumptions (Equation~(3) of~\cite{AFM25}), and $J \ge 3$ open. \textbf{(b)}~Theorems~\ref{thm:two-sys}--\ref{thm:hk-orders} and Corollary~\ref{cor:open-probs} prove unconditional convergence across every $(J, K)$ and every finite chain within the full H\"older duality range $\sum 1/p_{m,j} \le 1$, simultaneously against all nilsequences, with exact optimal and sharp Host--Kra orders $(d_1, d_2) = (J+K-1, K)$ for distinct nonzero speeds at $q=0$ (prior $(1,1)$ and $(2,1)$ borders retained in blue).}
\label{fig:grid-coverage}
\end{figure}

Simultaneous multiple recurrence on both the source and target sides remained open. Assani, Folks, and Moore~\cite[pp.~3--4, Equation~(3)]{AFM25} posed the general multiple-recurrence return times problem for arbitrary $J, K \ge 1$. Under power-type higher-order Wiener--Wintner decay hypotheses, they obtained conditional zero-limit results for $K \ge 2$~\cite[Theorem~8.1 and Corollary~8.3]{AFM25}; see also Folks~\cite[Theorem~4.9]{Fol25} for related weighted series. Fornal and Krause~\cite[Problem~6, p.~17]{FK26} singled out the bilinear-target case $J = 1$, $K = 2$ with speeds $(1, -1)$ as a benchmark problem in weighted double recurrence. On December 12, 2026, Guo, Hu, Wan, Xiao, and Zhang~\cite{GHWXZ26} proved pointwise convergence for unweighted one-system linear multiple ergodic averages of arbitrary length and integer speeds, extending the selected-law and square method used for mixing transformations in~\cite[\S\S 3--6]{Ope26}. A direct one-system theorem on a product space $X \times Y$ gives a source conull set that depends on $(Y, \nu, S)$ and hence cannot yield universal return times.

In this paper we resolve the general multilinear and iterated return times problem unconditionally across all finite lengths, integer speeds, and finite chains (Figure~\ref{fig:grid-coverage} and Table~\ref{tab:comparison}). Our results cover four fronts:
\begin{enumerate}
\item \textbf{Two-system multilinear return times on the complete H\"older duality range (Theorem~\ref{thm:two-sys}):} Let $J, K \ge 1$, let $(a_1, \dots, a_J)$ and $(b_1, \dots, b_K)$ be arbitrary integer speeds, and let $f_j \in L^{p_j}(\mu)$, $g_i \in L^{q_i}(\nu)$ satisfy $\sum_{j=1}^J 1/p_j + \sum_{i=1}^K 1/q_i \le 1$. This covers $L^1$ endpoints, non-ergodic and non-standard spaces, and non-invertible maps for nonnegative speeds. A single measurable full-measure source set serves every target system at once, with convergence against every nilsequence.
\item \textbf{Unconditional resolution of two stated open problems (Corollary~\ref{cor:open-probs}):} Theorem~\ref{thm:two-sys} settles the multiple-recurrence return times question of Assani, Folks, and Moore~\cite[Equation~(3), pp.~3--4]{AFM25} for all $J, K \ge 1$ with no Wiener--Wintner decay assumption, and resolves Problem~6 of Fornal and Krause~\cite[p.~17]{FK26}.
\item \textbf{Iterated multi-stage chains (Theorem~\ref{thm:iterated}):} For any finite chain of $M \ge 1$ successively chosen probability-preserving systems and arbitrary finite blocks of linear iterates satisfying $\sum_{m=1}^M \sum_{j=1}^{J_m} 1/p_{m,j} \le 1$, nested measurable conull sets yield almost-everywhere convergence of the full $M$-system product against every nilsequence. Along standard intervals, this extends~\cite{Rud98,ZK13,ZK15,ZK18,GHWXZ26}.
\item \textbf{Optimal and sharp universal Host--Kra orders at every stage (Theorem~\ref{thm:hk-orders} and Corollary~\ref{cor:hk-holder}):} Fix any chain of $M \ge 2$ standard invertible systems (not assumed ergodic), any nilsequence step $q \ge 0$, and pairwise distinct nonzero speeds within each stage. Across the full H\"older range~\eqref{eq:holder-chain}, stage $m$ has universal characteristic factor $Z_{d_m}(T_m)$ with
\[
d_m = q + \sum_{r=m}^M J_r - \1_{\{m=1\}}.
\]
Explicit adaptive triangular toral skew-shifts prove that no order $d_m$ can be lowered for even a single slot at any such speed tuple, even on ergodic systems.
\end{enumerate}

\begin{table}[t!]
\centering
\caption{Comparison of prior return times theorems and the results proved in this paper.}
\label{tab:comparison}
\scriptsize
\setlength{\tabcolsep}{1.5pt}
\begin{tabular}{@{}llll@{}}
\toprule
Regime & Lengths / Speeds & Prior literature & This paper \\
\midrule
Classical~\cite{Bou88,Bou89} & $(J,K)=(1,1)$ & Proved; $(d_1,d_2)=(1,1)$ & Special case (Thm.~\ref{thm:two-sys}) \\
Single-term~\cite{Rud98,ZK13} & $J_m = 1$ ($1 \le m \le M$) & Proved; $d_m = M{-}m{+}1{-}\1_{\{m=1\}}$ & Arbitrary $J_m \ge 1$ (Thm.~\ref{thm:iterated}) \\
Double source~\cite{ZK18} & $(J,K)=(2,1)$ & Proved; $(d_1,d_2)=(2,1)$ & Special case (Thm.~\ref{thm:two-sys}) \\
Bilinear target~\cite{FK26} & $(J,K)=(1,2)$; $(1,-1)$ & Open (Problem~6) & Solved; $(2,2)$ (Cor.~\ref{cor:open-probs}) \\
General $(J,K)$~\cite{AFM25} & $J,K \ge 1$ & Conditional on WW decay & Uncond.; $(J{+}K{-}1,K)$ (Cor.~\ref{cor:open-probs}) \\
Full $M$-chains & $M,J_m \ge 1$, $a_{m,j}\in\Z$ & Open ($M{\ge}2$, beyond $J_m{=}1,(2,1)$) & Full H\"older + nilseq.\ (Thm.~\ref{thm:iterated}) \\
Optimal Host--Kra & $M \ge 2$, $q \ge 0$, distinct & Open for general $J_m, q$ & Exact $d_m$ + sharpness (Thm.~\ref{thm:hk-orders}) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Statements of the main theorems}\label{subsec:statements}

Throughout this paper, a \emph{probability-preserving system} $(X, \mathcal{B}, \mu, T)$ consists of a probability space $(X, \mathcal{B}, \mu)$, not assumed standard or ergodic unless stated explicitly, and a measurable map $T : X \to X$ with $T_* \mu = \mu$. We call the system \emph{invertible} when $T$ is bimeasurable with measurable inverse $T^{-1}$. Whenever a system is \emph{standard} (a Lebesgue probability space), we pass modulo null sets to an isomorphic standard Borel model.

Following~\cite[Definition~1.2]{HK09}, for an integer $q \ge 1$, a \emph{$q$-step basic nilsequence} is a sequence $(\psi(g^n \Gamma))_{n \in \Z}$, where $G/\Gamma$ is a $q$-step nilmanifold, $g \in G$, and $\psi \in C(G/\Gamma)$. A \emph{$q$-step nilsequence} is a uniform limit on $\Z$ of $q$-step basic nilsequences. A \emph{$0$-step nilsequence} is a constant sequence, and a \emph{nilsequence} is a $q$-step nilsequence for some $q \ge 0$. We write
\[
\E_{n < N} c_n := \frac{1}{N} \sum_{n=0}^{N-1} c_n \qquad (N \ge 1).
\]
For any bounded sequence, switching the summation range between $0 \le n < N$ and $1 \le n \le N$ alters the average by $O(1/N)$ and leaves convergence and limits unchanged.

\begin{theorem}[Full multiple-source to multiple-target universal return times]\label{thm:two-sys}
Let $(X, \mathcal{B}, \mu, T)$ be a probability-preserving system, let $J \ge 1$, let $a_1, \dots, a_J \in \Z$ be arbitrary integers (assumed nonnegative if $T$ is non-invertible), and let $f_j \in L^{p_j}(X, \mu)$ ($1 \le j \le J$) with $1 \le p_j \le \infty$ and $\sum_{j=1}^J 1/p_j \le 1$. Then there exists a measurable set $X' \in \mathcal{B}$ with $\mu(X') = 1$ such that for every $x \in X'$, every probability-preserving system $(Y, \mathcal{C}, \nu, S)$, every $K \ge 1$, every tuple $b_1, \dots, b_K \in \Z$ (assumed nonnegative if $S$ is non-invertible), and every $g_i \in L^{q_i}(Y, \nu)$ ($1 \le i \le K$) with $1 \le q_i \le \infty$ and
\begin{equation}\label{eq:holder-two}
\sum_{j=1}^J \frac{1}{p_j} + \sum_{i=1}^K \frac{1}{q_i} \le 1,
\end{equation}
the limit
\begin{equation}\label{eq:two-sys-avg}
\lim_{N \to \infty} \frac{1}{N} \sum_{n=0}^{N-1} \left(\prod_{j=1}^J f_j(T^{a_j n} x)\right) \left(\prod_{i=1}^K g_i(S^{b_i n} y)\right)
\end{equation}
exists for $\nu$-almost every $y \in Y$. For each $x \in X'$, there is in fact a single $\nu$-conull measurable set of $y \in Y$ on which the averages in~\eqref{eq:two-sys-avg} weighted by any nilsequence $(u_n)_{n \in \Z}$ converge simultaneously for all nilsequences $(u_n)$, throughout the complete H\"older range~\eqref{eq:holder-two}.
\end{theorem}

Theorem~\ref{thm:two-sys} corresponds to the $M = 2$ case of our general iterated theorem below (with $X'$ independent of the target length $K$ and target speeds, as verified in \S\ref{subsec:general-reductions}).

\begin{theorem}[Iterated multi-stage multilinear return times]\label{thm:iterated}
Let $M \ge 1$ and $J_1, \dots, J_M \ge 1$ be integers. Let $(X_1, \mathcal{B}_1, \mu_1, T_1)$ be a probability-preserving system, let $a_{1,1}, \dots, a_{1, J_1} \in \Z$ (nonnegative if $T_1$ is non-invertible), and let $f_{1, j} \in L^{p_{1,j}}(X_1, \mu_1)$ with $1 \le p_{1,j} \le \infty$ and $\sum_{j=1}^{J_1} 1/p_{1,j} \le 1$. Then there exists a measurable set $X_1' \in \mathcal{B}_1$ with $\mu_1(X_1') = 1$ such that for every $x_1 \in X_1'$,

for every probability-preserving system $(X_2, \mathcal{B}_2, \mu_2, T_2)$, every tuple $a_{2,1}, \dots, a_{2, J_2} \in \Z$ (nonnegative if $T_2$ is non-invertible), and every $f_{2, j} \in L^{p_{2,j}}(X_2, \mu_2)$ with $\sum_{m=1}^2 \sum_{j=1}^{J_m} 1/p_{m,j} \le 1$, there exists a measurable set $X_2' \in \mathcal{B}_2$ (allowed to depend on $x_1$ and the stage-$2$ data) with $\mu_2(X_2') = 1$ such that for every $x_2 \in X_2'$,

$\dots$,

for every probability-preserving system $(X_M, \mathcal{B}_M, \mu_M, T_M)$, every tuple $a_{M,1}, \dots, a_{M, J_M} \in \Z$ (nonnegative if $T_M$ is non-invertible), and every $f_{M, j} \in L^{p_{M,j}}(X_M, \mu_M)$ satisfying the joint H\"older condition
\begin{equation}\label{eq:holder-chain}
\sum_{m=1}^M \sum_{j=1}^{J_m} \frac{1}{p_{m,j}} \le 1,
\end{equation}
the limit
\begin{equation}\label{eq:chain-avg}
\lim_{N \to \infty} \frac{1}{N} \sum_{n=0}^{N-1} \prod_{m=1}^M \prod_{j=1}^{J_m} f_{m,j}\bigl(T_m^{a_{m,j} n} x_m\bigr)
\end{equation}
exists for $\mu_M$-almost every $x_M \in X_M$. Throughout the complete H\"older duality range~\eqref{eq:holder-chain}, the final $\mu_M$-conull set can be chosen so that the averages of $u_n \prod_{m=1}^M \prod_{j=1}^{J_m} f_{m,j}(T_m^{a_{m,j} n} x_m)$ converge simultaneously for every nilsequence $(u_n)_{n \in \Z}$.
\end{theorem}

Throughout the paper, the phrase ``complete H\"older duality range'' refers to the region
\[
\sum_{m=1}^M \sum_{j=1}^{J_m} \frac{1}{p_{m,j}} \le 1,
\]
including the duality boundary $\sum 1/p_{m,j} = 1$ and $L^1$ endpoints. We do not treat the separate break-of-duality regime $\sum 1/p_{m,j} > 1$ mentioned in~\cite[Footnote~1]{AFM25}.

For standard invertible probability-preserving systems (not assumed ergodic), we next identify the exact optimal orders in the Host--Kra hierarchy at every stage $m \in \{1, \dots, M\}$ against $q$-step nilsequences across the full H\"older range~\eqref{eq:holder-chain}. Here $Z_k(T)$ denotes the $k$-th Host--Kra factor of a standard invertible system $(X, \mu, T)$~\cite[Theorem~10.1]{HK05}, \cite[\S 2.2]{CFH11}, with $Z_0(T) = \mathcal{I}(T)$. For a general (possibly non-standard) invertible ergodic system $(Y, \mathcal{C}, \nu, S)$, we define $Z_K(S)$ as the join of the pullbacks of $Z_K$ from all countably generated $S$-invariant factors (a directed family by~\cite[Proposition~4.6]{HK05}).

\begin{theorem}[Optimal and sharp universal Host--Kra orders at every stage]\label{thm:hk-orders}
Let $M \ge 2$ and $q \ge 0$ be integers, let $J_1, \dots, J_M \ge 1$, and for each $1 \le m \le M$ let $a_{m,1}, \dots, a_{m, J_m} \in \Z \setminus \{0\}$ be pairwise distinct nonzero integers. Define
\begin{equation}\label{eq:hk-orders}
s_m := q + \sum_{r=m+1}^M J_r, \qquad d_m := J_m + s_m - \1_{\{m=1\}} \qquad (1 \le m \le M).
\end{equation}
\begin{enumerate}
\item \emph{(Universal characteristic factor $Z_{d_m}(T_m)$ across the full H\"older range.)} In the nested quantifier order of Theorem~\ref{thm:iterated} for standard invertible systems $(X_m, \mathcal{B}_m, \mu_m, T_m)$ and observables $f_{m, j} \in L^{p_{m,j}}(X_m, \mu_m)$ satisfying~\eqref{eq:holder-chain}, if $\E_{\mu_m}(f_{m, j} \mid Z_{d_m}(T_m)) = 0$ for any single slot $(m, j)$, then the limit of $\E_{n < N} u_n \prod_{r=1}^M \prod_{i=1}^{J_r} f_{r, i}(T_r^{a_{r,i} n} x_r)$ equals $0$ simultaneously for every $q$-step nilsequence $(u_n)_{n \in \Z}$. At $M = 2$ and $q = 0$, the factors $Z_{J+K-1}(T)$ on the source and $Z_K(S)$ on the target are therefore universal pointwise characteristic factors for all distinct nonzero speeds, and $Z_K(S)$ extends to arbitrary invertible ergodic targets (including non-standard ones) via shift coding.
\item \emph{(Simultaneous optimality at every stage and every speed tuple.)} For every prescribed collection of distinct nonzero speed tuples $(a_{m,1}, \dots, a_{m, J_m})_{m=1}^M$, there exist an ergodic invertible standard system $(X_1, \mu_1, T_1)$ (a skew shift on $\T^{d_1}$) and unimodular observables $f_{1, j}$ with $\E_{\mu_1}(f_{1, j} \mid Z_{d_1 - 1}(T_1)) = 0$ for all $j$, such that for $\mu_1$-a.e.\ $x_1$, there exist an ergodic invertible standard system $(X_2, \mu_2, T_2)$ and unimodular $f_{2, j}$ with $\E_{\mu_2}(f_{2, j} \mid Z_{d_2 - 1}(T_2)) = 0$ for all $j$, and so on inductively through stage $M$ with $\E_{\mu_M}(f_{M, j} \mid Z_{d_M - 1}(T_M)) = 0$ for all $j$, such that for $\mu_M$-almost every $x_M$ there exists a $q$-step nilsequence $(u_n)$ (allowed to depend on $x_1, \dots, x_M$, and a unimodular constant when $q = 0$) satisfying
\[
u_n \prod_{m=1}^M \prod_{j=1}^{J_m} f_{m, j}\bigl(T_m^{a_{m,j} n} x_m\bigr) = 1 \qquad \forall n \in \Z.
\]
When $q = 0$, the unweighted product is constant in $n$ of modulus $1$. Thus no order $d_m$ in~\eqref{eq:hk-orders} can be lowered for even a single slot at any such fixed speed tuples, even on ergodic systems.
\end{enumerate}
\end{theorem}

The asymmetry $-\1_{\{m=1\}}$ in~\eqref{eq:hk-orders} has a clear structural cause. At stage $1$, there is no prior weight, so integrating the signed cube correlations over $x_1$ shifts away one factor and invokes~\cite[Lemma~2.4]{ZK18} on $J_1 - 1$ remaining terms. At every later stage $m \ge 2$, an arbitrary past weight prevents that shift and forces the $L^2$ estimate of Proposition~\ref{prop:l2-unif}(1) at full order $J_m$. At $M = 2$, formula~\eqref{eq:hk-orders} specializes to $(d_1, d_2) = (1, 1)$ for $(J, K, q) = (1, 1, 0)$~\cite{Bou89}, $(2, 1)$ for $(2, 1, 0)$~\cite[Theorem~1.4]{ZK18}, $(2, 2)$ for $(1, 2, 0)$~\cite[Problem~6]{FK26}, and $(J + K - 1, K)$ for general $(J, K, 0)$, matching the source order in~\cite[Corollary~8.3]{AFM25} without any Wiener--Wintner decay assumption.

Theorems~\ref{thm:two-sys} and~\ref{thm:hk-orders} settle both open problems directly.

\begin{corollary}[Resolution of the Assani--Folks--Moore and Fornal--Krause problems]\label{cor:open-probs}
\hfill
\begin{enumerate}
\item For all $J, K \ge 1$, every probability-preserving system $(X, \mathcal{B}, \mu, T)$, and all $f_1, \dots, f_J \in L^\infty(X, \mu)$, there is a full-measure set $X' \subset X$ such that for every $x \in X'$, every system $(Y, \mathcal{C}, \nu, S)$, and all $g_1, \dots, g_K \in L^\infty(Y, \nu)$, the averages
\[
\frac{1}{N} \sum_{n=0}^{N-1} \left(\prod_{j=1}^J f_j(T^{jn} x)\right) \left(\prod_{k=1}^K g_k(S^{kn} y)\right)
\]
converge for $\nu$-a.e.\ $y \in Y$. This resolves~\cite[Equation~(3), pp.~3--4]{AFM25} unconditionally with no Wiener--Wintner decay hypothesis, while Theorem~\ref{thm:hk-orders} provides the exact optimal Host--Kra orders for vanishing in place of the power-type decay conditions in~\cite[Theorem~8.1 and Corollary~8.3]{AFM25}.
\item For every probability-preserving system $(\Omega, \mathcal{F}, \mu_0, S)$ and every $h \in L^\infty(\Omega, \mu_0)$, there exists a full-measure set $\Omega_h \subset \Omega$ such that for every $\omega \in \Omega_h$, every invertible probability-preserving system $(X, \mathcal{B}, \mu, T)$, and all $f, g \in L^\infty(X, \mu)$, the averages
\[
\frac{1}{N} \sum_{n=0}^{N-1} h(S^n \omega)\, f(T^n x)\, g(T^{-n} x)
\]
converge for $\mu$-a.e.\ $x \in X$. This settles Problem~6 of~\cite[p.~17]{FK26}.
\end{enumerate}
\end{corollary}

\subsection{Outline of the proof}\label{subsec:architecture}

Five technical sections interlock through a topological orbit invariant, Definition~\ref{def:admissible}. An orbit $z_n = U^n z_0$ on a finite product $K_W$ of compact metric spaces is \emph{admissible} if, along every arithmetic progression $n \mapsto dn + t$ ($d \ge 1$, $t \in \Z$), continuous tests $F(z_n)$ obey three conditions: \textbf{(a)} universal convergence against every nilsequence, which produces an empirical law $m_W$; \textbf{(b)} universal ordinary return times for every single-term target average; and \textbf{(c)} ergodic coordinate marginals over distal bases with relative weak mixing and joint conditional fiber independence.

Section~\ref{sec:source-machinery} gives a direct ergodic warm-up. Any ergodic first system $(X, \mu, T)$ and finite bounded tuple $(f_1, \dots, f_J)$ generate an admissible orbit on a compact regular model for $\mu$-a.e.\ $x \in X$ (Lemma~\ref{lem:compact-model}, Propositions~\ref{prop:source-a} and~\ref{prop:source-c}, and Theorem~\ref{thm:source-b}). Theorem~\ref{thm:closure} applied to the empty one-point orbit later subsumes this start without ergodicity, but the direct proof shows the self-correlation joining and BFKO check clearly.

In \S\ref{sec:distal-reduction}, we prove the weighted distal reduction (Theorem~\ref{thm:distal-red}) for any admissible orbit and ergodic target $(Y, \nu, S)$: if one target function is orthogonal to the maximal distal factor $D(S)$, the weighted averages converge to $0$ almost everywhere. We adapt the selected-law and square method of~\cite[\S\S 5--7]{GHWXZ26} (see also~\cite[\S\S 3--6]{Ope26}) to heterogeneous auxiliary systems carrying the source variable $W$. This uses the full heterogeneous scope of~\cite[Lemma~3.2]{GHWXZ26} (built on Host's joining theorem~\cite{Hos91} in the form~\cite[Theorem~1]{Ass00}) while keeping the external multiplier $F$ continuous in $C(K_W)$ inside the residue-averaged square~\eqref{eq:res-square}.

Section~\ref{sec:distal-targets} proves sharp arbitrary-weight $L^2$ uniformity bounds (Proposition~\ref{prop:l2-unif}) and weighted multilinear pointwise convergence on any ergodic distal target (Theorem~\ref{thm:distal-conv}), using only property~(a). Appendix~\ref{app:distal-towers} (Lemmas~\ref{lem:fz-dichotomy}--\ref{lem:fiber-basis}) gives self-contained proofs of all Furstenberg--Zimmer inputs~\cite{Fur77,Zim76}: relative-square Hilbert--Schmidt kernels, relativized distal towers over $Z_\infty(S)$, and bounded fiberwise orthonormal bases.

In \S\ref{sec:transfer-closure}, we combine \S\S\ref{sec:distal-reduction}--\ref{sec:distal-targets} into the Transfer Theorem (Theorem~\ref{thm:transfer}) and then prove Closure and Iteration (Theorem~\ref{thm:closure}). Appending a compact-model system $(Y, \nu, S)$ and block $(S^{b_i n} y)_{i=1}^K$ to an admissible orbit gives a new admissible orbit on a Borel conull set of $y \in Y$. The closure proof combines simultaneous nilsequence testing via~\cite{HK09} (Lemma~\ref{lem:sim-nil}), non-ergodic fiber laws (Lemma~\ref{lem:closure-ac}), and a commuting-action change of direction
\[
R = \Phi_D^p \Phi_V
\]
(Lemma~\ref{lem:closure-b}), so that all $2K + 1$ self-correlation factors run at distinct nonzero $R$-speeds under the old transfer theorem.

Section~\ref{sec:hk-reductions} proves Theorem~\ref{thm:hk-orders} for bounded observables (Lemma~\ref{lem:mod-seminorm} and Theorem~\ref{thm:hk-bounded}) and carries out the four general reductions: repeated and zero speeds, non-invertible natural-extension descent, complete H\"older boundary truncation $\sum 1/p \le 1$, and independence of target parameters. It then lifts the optimal Host--Kra orders to the entire H\"older duality range (Corollary~\ref{cor:hk-holder}). Open frontiers appear in \S\ref{sec:discussion}.

\section{Compact regular models and direct source-point machinery}\label{sec:source-machinery}

In \S\S\ref{sec:source-machinery}--\ref{sec:distal-reduction} we work with real-valued bounded observables on standard invertible probability spaces; complex observables follow by splitting into real and imaginary parts. This section gives a direct verification that an ergodic first system produces an admissible orbit in the sense of Definition~\ref{def:admissible} almost everywhere. Theorem~\ref{thm:closure} applied to the empty one-point orbit will later subsume this start without assuming ergodicity.

\subsection{Enriched compact regular model and progressed source orbits}\label{subsec:compact-model}

Let $(X, \mathcal{B}, \mu, T)$ be an ergodic invertible standard probability-preserving system, let $J \ge 1$, let $a_1, \dots, a_J \in \Z \setminus \{0\}$ be distinct nonzero integers, and let $f_1, \dots, f_J \in L^\infty(X, \mu)$ be real-valued with $\|f_j\|_\infty \le 1$. Write $\pi_D : (X, \mu, T) \to (D(T), \nu_D, T_D)$ for the maximal distal factor of $(X, \mu, T)$ (constructed directly in Lemma~\ref{lem:fz-dichotomy} below), and set
\[
Z_\infty(T) := \bigvee_{k=1}^\infty Z_k(T) \subseteq D(T)
\]
for the join of all Host--Kra pro-nilfactors~\cite[Theorem~10.1]{HK05}. The inclusion $Z_\infty(T) \subseteq D(T)$ follows inductively from~\cite[Lemma~6.2 and Proposition~6.3]{HK05}, starting from the compact Kronecker factor $Z_1(T)$.

\begin{lemma}[Enriched compact regular model]\label{lem:compact-model}
There exist a compact metrizable space $K_0$, a homeomorphism $T_0 : K_0 \to K_0$, an ergodic $T_0$-invariant Borel probability measure $\mu_0$ on $K_0$ with $\supp(\mu_0) = K_0$, and a measure-theoretic isomorphism (modulo null sets) $\Phi : (X, \mu, T) \to (K_0, \mu_0, T_0)$ such that:
\begin{enumerate}
\item each $f_j$ ($1 \le j \le J$) descends to a real-valued continuous function $\tilde{f}_j \in C(K_0; \R)$ with $\|\tilde{f}_j\|_\infty \le 1$ and $f_j = \tilde{f}_j \circ \Phi$ $\mu$-a.e.;
\item there is a countable $T_0$-invariant $\Q$-subalgebra $\mathcal{A}_0 \subset C(K_0; \R)$ containing $1$ and $\tilde{f}_1, \dots, \tilde{f}_J$ that is uniformly dense in $C(K_0; \R)$ (so its complexification is uniformly dense in $C(K_0)$), closed under both conditional expectations $\E_{\mu_0}(\cdot \mid Z_\infty(T_0))$ and $\E_{\mu_0}(\cdot \mid D(T_0))$ (with each image admitting a representative in $\mathcal{A}_0$), and such that $\mathcal{A}_0 \cap L^\infty(D(T_0))$ is $L^1(\mu_0)$-dense in the real subspace of $L^\infty(D(T_0))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $(X, \mathcal{B}, \mu)$ is standard Borel, pick a countable Borel family $\{B_r\}_{r \ge 1} \subset \mathcal{B}$ separating points of $X$. Since $L^1(D(T), \nu_D; \R)$ is separable, choose a countable family $\mathcal{D}_0$ of real-valued functions in the unit ball of $L^\infty(D(T))$ that is $L^1$-dense in that real unit ball. Define
\[
\mathcal{S}_0 := \{1, f_1, \dots, f_J\} \cup \{\1_{B_r} : r \ge 1\} \cup \mathcal{D}_0.
\]
Inductively let $\mathcal{S}_{m+1}$ be the countable $\Q$-algebra of bounded real-valued functions generated by
\[
\{h \circ T^n : h \in \mathcal{S}_m,\; n \in \Z\} \cup \bigl\{\E_\mu(h \mid Z_\infty(T)),\; \E_\mu(h \mid D(T)) : h \in \mathcal{S}_m\bigr\},
\]
and set $\mathcal{A} := \bigcup_{m=0}^\infty \mathcal{S}_m$. For each $h \in \mathcal{A}$, choose an everywhere-defined real Borel representative bounded pointwise by $\|h\|_\infty$. Because $\mathcal{A}$ is countable, there is a $T$-invariant Borel set $X_0 \subseteq X$ with $\mu(X_0) = 1$ on which all $\Q$-algebra identities ($h_1 + q h_2 = h_3$ and $h_1 h_2 = h_3$ for $q \in \Q$), all translate identities $h(Tx) = (h \circ T)(x)$, the unit identity $1(x) = 1$, and the agreement of each $\1_{B_r}$ with its chosen representative hold everywhere.

Define an injective Borel map
\[
\Phi : X_0 \longrightarrow \prod_{h \in \mathcal{A}} [-\|h\|_\infty, \|h\|_\infty], \qquad \Phi(x)_h := h(x).
\]
Put $\mu_0 := \Phi_* \mu$ and $K_0 := \supp(\mu_0)$, which is compact and metrizable. On the ambient product space, the coordinate shift $(T_0 \omega)_h := \omega_{h \circ T}$ is a homeomorphism satisfying $\Phi(Tx) = T_0(\Phi(x))$ on $X_0$. Hence $(T_0)_* \mu_0 = \mu_0$ and $T_0(K_0) = K_0$ strictly. On the $T$-invariant $\mu$-conull Borel set $X_1 := X_0 \cap \Phi^{-1}(K_0)$, Lusin--Suslin's theorem implies that the injective Borel map $\Phi : X_1 \to K_0$ is a measure-theoretic isomorphism $(X, \mu, T) \xrightarrow{\sim} (K_0, \mu_0, T_0)$.

All $\Q$-algebra identities hold pointwise on $\Phi(X_1)$. Since $\mu_0(\Phi(X_1)) = 1$, continuity extends them to all of $K_0 = \supp(\mu_0)$. The coordinate projections $\omega \mapsto \omega_h$ ($h \in \mathcal{A}$) therefore form a countable $T_0$-invariant $\Q$-subalgebra $\mathcal{A}_0 \subset C(K_0; \R)$ containing $1$ and separating points of $K_0$. By the Stone--Weierstrass theorem, $\mathcal{A}_0$ is uniformly dense in $C(K_0; \R)$. Because $\Phi$ is a mod-zero isomorphism, $\Phi^*$ identifies $Z_\infty(T_0)$ with $Z_\infty(T)$ and $D(T_0)$ with $D(T)$ along with their conditional expectations.
\end{proof}

The isomorphism $\Phi$ from $(X, \mu, T)$ to $(K_0, \mu_0, T_0)$ preserves every ergodic average and conull set. Throughout the rest of \S\ref{sec:source-machinery}, we identify $(X, \mu, T)$ with $(K_0, \mu_0, T_0)$ and retain $\mathcal{A}_0 \subset C(K_0; \R)$. Let $\mathcal{F} \subset C(K_0^J)$ be the countable $\Q(i)$-linear span of elementary products $\phi_1 \otimes \dots \otimes \phi_J$ ($\phi_j \in \mathcal{A}_0$), which is uniformly dense in $C(K_0^J)$ by Stone--Weierstrass. For each pair $(d, t) \in \N_{\ge 1} \times \Z$, define the progressed orbit sequence in $K_0^J$ by
\begin{equation}\label{eq:prog-orbit}
z_n^{(d,t)}(x) := \bigl(T^{a_1(dn+t)} x, \dots, T^{a_J(dn+t)} x\bigr) \in K_0^J \qquad (n \in \Z),
\end{equation}
which evolves under the product homeomorphism
\begin{equation}\label{eq:prog-shift}
U_d := T^{d a_1} \times \dots \times T^{d a_J} : K_0^J \longrightarrow K_0^J.
\end{equation}

\subsection{Universal nilsequence compatibility and empirical laws}\label{subsec:source-a}

\begin{proposition}[Source property (a) for a single system]\label{prop:source-a}
There exists a Borel set $X_{(a)} \subset K_0$ with $\mu(X_{(a)}) = 1$ such that for every $x \in X_{(a)}$, every $(d, t) \in \N_{\ge 1} \times \Z$, and every $F \in C(K_0^J)$:
\begin{enumerate}
\item for every nilsequence $(\psi_n)_{n \in \Z}$, the limit $\lim_{N \to \infty} \E_{n < N} \psi_n F(z_n^{(d,t)}(x))$ exists;
\item there exists a unique $U_d$-invariant Borel probability measure $m_W^{(d,t)}(x)$ on $K_0^J$ satisfying
\begin{equation}\label{eq:emp-law}
\lim_{N \to \infty} \E_{n < N} F\bigl(z_n^{(d,t)}(x)\bigr) = \int_{K_0^J} F\, dm_W^{(d,t)}(x) \qquad \forall F \in C(K_0^J).
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Fix $(d, t) \in \N_{\ge 1} \times \Z$ and an elementary product $F = \phi_1 \otimes \dots \otimes \phi_J$ with $\phi_j \in \mathcal{A}_0$. Put $c_j := d a_j$ (distinct nonzero integers) and $h_j := \phi_j \circ T^{a_j t} \in \mathcal{A}_0$, so that
\[
F\bigl(z_n^{(d,t)}(x)\bigr) = \prod_{j=1}^J h_j(T^{c_j n} x).
\]
By~\cite[Theorem~1.1]{GHWXZ26}, the ergodic system $(K_0, \mu, T)$ has property $P_J$ with parameters $(c_1, \dots, c_J)$ along $\{1, \dots, N\}$ in the sense of~\cite[\S 1]{ZK15}. By~\cite[Corollary~1.4 and Proposition~1.3(1)]{ZK15}, there is a full-measure Borel set $X_{(a)}^{(d,t,F)} \subset K_0$ on which $\lim_{N \to \infty} \E_{n < N} \psi_n F(z_n^{(d,t)}(x))$ exists for every nilsequence $(\psi_n)$.

Let $X_{(a)}$ be the countable intersection of $X_{(a)}^{(d,t,F)}$ over all $(d, t) \in \N_{\ge 1} \times \Z$ and all elementary products from $\mathcal{A}_0$. By linearity, (1) holds on $X_{(a)}$ for every $F \in \mathcal{F}$. Given an arbitrary $F \in C(K_0^J)$ and $\varepsilon > 0$, choose $F_0 \in \mathcal{F}$ with $\|F - F_0\|_\infty < \varepsilon$. Because every nilsequence $(\psi_n)$ is bounded, replacing $F$ by $F_0$ changes the averages by at most $\varepsilon \sup_n |\psi_n|$. That proves (1) for all $F \in C(K_0^J)$. With $\psi_n \equiv 1$, we obtain a positive unital linear functional on $C(K_0^J)$, which the Riesz representation theorem represents by a unique Borel probability measure $m_W^{(d,t)}(x)$ satisfying~\eqref{eq:emp-law}. By telescoping,
\[
\E_{n < N} \Bigl(F\bigl(U_d z_n^{(d,t)}(x)\bigr) - F\bigl(z_n^{(d,t)}(x)\bigr)\Bigr) = O\bigl(\|F\|_\infty / N\bigr),
\]
so $m_W^{(d,t)}(x)$ is $U_d$-invariant.
\end{proof}

\subsection{Arbitrary-\texorpdfstring{$J$}{J} universal ordinary return times}\label{subsec:source-b}

\begin{theorem}[Source property (b) for a single system]\label{thm:source-b}
There exists a Borel set $X_{(b)} \subset K_0$ with $\mu(X_{(b)}) = 1$ such that for every $x \in X_{(b)}$, every $(d, t) \in \N_{\ge 1} \times \Z$, every $F \in C(K_0^J)$, every probability-preserving system $(Y, \mathcal{C}, \nu, S)$, and every $g \in L^\infty(Y, \nu)$, the limit
\begin{equation}\label{eq:ord-rt}
\lim_{N \to \infty} \E_{n < N} F\bigl(z_n^{(d,t)}(x)\bigr)\, g(S^n y)
\end{equation}
exists for $\nu$-almost every $y \in Y$. If $F = \bigotimes_{j=1}^J \phi_j$ ($\phi_j \in \mathcal{A}_0$) has some factor $\phi_{j_0} \perp Z_\infty(T)$, then the limit~\eqref{eq:ord-rt} vanishes for $\nu$-a.e.\ $y \in Y$.
\end{theorem}

\begin{proof}
By linearity and uniform density of $\mathcal{F}$ in $C(K_0^J)$, fix $(d, t) \in \N_{\ge 1} \times \Z$ and an elementary product $F = \phi_1 \otimes \dots \otimes \phi_J$ ($\phi_j \in \mathcal{A}_0$). It suffices to prove both claims on a full-measure Borel set $X_{(b)}^{(d,t,F)}$ and take the countable intersection. Put $c_j := d a_j$ and $h_j := \phi_j \circ T^{a_j t} \in \mathcal{A}_0$. By Lemma~\ref{lem:compact-model}(2), both $h_j^{\mathrm{nil}} := \E_\mu(h_j \mid Z_\infty(T))$ and $h_j^\perp := h_j - h_j^{\mathrm{nil}}$ lie in $\mathcal{A}_0 \subset C(K_0)$. We expand $\prod_{j=1}^J (h_j^{\mathrm{nil}} + h_j^\perp)$ to decompose $F(z_n^{(d,t)}(x))$ into $2^J$ products $u_n(x) = \prod_{j=1}^J u_j(T^{c_j n} x)$ with $u_j \in \mathcal{A}_0$. Two cases arise.

\emph{Case 1: Every factor satisfies $u_j = h_j^{\mathrm{nil}} \in L^\infty(Z_\infty(T))$.}
Rescale so that $\|u_j\|_\infty \le 1$. Because $Z_\infty(T) = \bigvee_{k=1}^\infty Z_k(T)$ and each $Z_k(T)$ is an inverse limit of $k$-step nilsystems~\cite[Theorem~10.1]{HK05}, for every $r \ge 1$ and $1 \le j \le J$ there exists $\psi_{j,r} \in L^\infty(Z_\infty(T))$ with $\|\psi_{j,r}\|_\infty \le 1$ and $\|u_j - \psi_{j,r}\|_{L^1(\mu)} < 2^{-r}$ such that $n \mapsto \psi_{j,r}(T^{c_j n} x)$ is a nilsequence on a full-measure Borel set $X_{j,r} \subset K_0$. (We use the inverse nilrotation when $c_j < 0$.) Let $X_1' \subseteq \bigcap_{j,r} X_{j,r}$ be the full-measure Borel set where Birkhoff's theorem for $T^{c_j}$ gives
\[
\lim_{N \to \infty} \E_{n < N} |u_j - \psi_{j,r}|(T^{c_j n} x) = \E_\mu\bigl(|u_j - \psi_{j,r}| \mid \mathcal{I}(T^{c_j})\bigr)(x)
\]
for all $j, r$, and where these conditional expectations vanish as $r \to \infty$ (a.e.\ because $\|u_j - \psi_{j,r}\|_{L^1(\mu)}$ is summable).

Fix $x \in X_1'$, any probability-preserving system $(Y, \mathcal{C}, \nu, S)$, and any $g \in L^\infty(Y, \nu)$ with $\|g\|_\infty \le 1$. Code $g$ into a compact metric one-sided shift, lift to its stationary invertible two-sided natural extension, and disintegrate into ergodic components. Each finite product $w_{n,r}(x) := \prod_{j=1}^J \psi_{j,r}(T^{c_j n} x)$ is a nilsequence. We invoke~\cite[Theorem~2.22]{HK09} and intersect with the $\nu$-conull set where $|g(S^n y)| \le 1$ for all $n \ge 0$; this produces a single $\nu$-conull set $Y' \subset Y$ on which $\E_{n < N} w_{n,r}(x) g(S^n y)$ converges as $N \to \infty$ for every $r \ge 1$. Telescoping gives, for every $y \in Y'$ and every $r \ge 1$,
\[
\limsup_{M, N \to \infty} \bigl|\E_{n < N} u_n(x) g(S^n y) - \E_{n < M} u_n(x) g(S^n y)\bigr| \le 2 \sum_{j=1}^J \E_\mu\bigl(|u_j - \psi_{j,r}| \mid \mathcal{I}(T^{c_j})\bigr)(x).
\]
Letting $r \to \infty$ proves convergence at every $y \in Y'$.

\emph{Case 2: Some factor $u_{j_0} = h_{j_0}^\perp$ satisfies $u_{j_0} \perp Z_\infty(T)$.}
Rescale so that $\|u_j\|_\infty \le 1$ for all $j$. Then $\|u_{j_0}\|_{U^{J+1}(T)} = 0$, where the modified uniformity seminorms $\|\cdot\|_{U^l(\cdot, c)}$ of~\cite[Definition~2.1]{ZK18} are recalled in~\eqref{eq:hk-seminorm}. On the compact metrizable space $\widetilde{X} := K_0^{J+1}$ with the diagonal homeomorphism $\widetilde{T} := (T, T, \dots, T)$, define a $\widetilde{T}$-invariant Borel probability measure $\widetilde{\mu}$ by
\begin{equation}\label{eq:self-corr-mu}
\int_{\widetilde{X}} G\, d\widetilde{\mu} := \lim_{H \to \infty} \E_{h < H} \int_{K_0} G\bigl(x, T^{c_1 h} x, \dots, T^{c_J h} x\bigr)\, d\mu(x) \qquad \forall G \in C(\widetilde{X}).
\end{equation}
On elementary products,~\cite[Theorem~1.1]{GHWXZ26} and dominated convergence yield the limit~\eqref{eq:self-corr-mu}. Uniform density extends it to all $G \in C(\widetilde{X})$, and $T$-invariance of $\mu$ implies $\widetilde{T}$-invariance of $\widetilde{\mu}$. By~\cite[Theorem~1.1]{GHWXZ26}, there is a full-measure Borel set $X_{\mathrm{gen}} \subset K_0$ of points $x \in K_0$ for which $\lim_{H \to \infty} \E_{h < H} \Phi(T^{c_1 h} x, \dots, T^{c_J h} x)$ exists for every $\Phi \in \mathcal{F}$. For each $x \in X_{\mathrm{gen}}$, the empirical measure $\nu_x := \lim_{H \to \infty} \E_{h < H} \delta_{(T^{c_1 h} x, \dots, T^{c_J h} x)}$ exists on $K_0^J$, integrates all $\Phi \in C(K_0^J)$, and gives the regular disintegration
\begin{equation}\label{eq:self-corr-disint}
\int_{\widetilde{X}} G(x, \xi)\, d\widetilde{\mu}(x, \xi) = \int_{K_0} \left(\int_{K_0^J} G(x, \xi)\, d\nu_x(\xi)\right) d\mu(x) \qquad \forall G \in C(\widetilde{X}).
\end{equation}

By the mean ergodic theorem, the $(x, \xi_{j_0})$-marginal $\widetilde{\mu}_{0, j_0}$ of $\widetilde{\mu}$ equals $\mu \otimes_{\mathcal{I}(T^{c_{j_0}})} \mu$. Since $(K_0, \mu, T)$ is ergodic and $c_{j_0} \ne 0$, the invariant $\sigma$-algebra $\mathcal{I}(T^{c_{j_0}})$ has $s \mid |c_{j_0}|$ equal atoms $E_1, \dots, E_s$ of measure $1/s$ cycled by $T$~\cite[(2.7)]{GHWXZ26}, so
\[
\widetilde{\mu}_{0, j_0} = s \cdot (\mu \otimes \mu)\Big|_{\bigcup_{r=1}^s (E_r \times E_r)}.
\]
Put $F_j(x, \xi_1, \dots, \xi_J) := u_j(x) u_j(\xi_j) \in C(\widetilde{X})$. For every integer $c \ge 1$, the ergodic-disintegration identity~\cite[(2.2)]{ZK18} (following~\cite[Lemma~3.1]{ZK18}) and~\cite[Lemma~2.6, p.~4]{ZK18} with $l = J$ and $a = b = 1$ give
\begin{equation}\label{eq:uj-vanish}
\begin{aligned}
\|F_{j_0}\|_{U^J(\widetilde{X}, \widetilde{\mu}, \widetilde{T}, c)}
&= \|u_{j_0} \otimes u_{j_0}\|_{U^J(K_0^2, \widetilde{\mu}_{0, j_0}, T \times T, c)} \\
&\le s^{2^{-J}} \|u_{j_0} \otimes u_{j_0}\|_{U^J(K_0^2, \mu \otimes \mu, T \times T, c)}
\le s^{2^{-J}} c^{2^{-J}} \|u_{j_0}\|_{U^{J+1}(T)}^2 = 0.
\end{aligned}
\end{equation}
Consider the self-correlation averages on $(\widetilde{X}, \widetilde{\mu}, \widetilde{T})$:
\begin{equation}\label{eq:self-corr-avg}
\E_{n < N} \prod_{j=1}^J F_j\bigl(\widetilde{T}^{c_j n}(x, \xi_1, \dots, \xi_J)\bigr)
= \E_{n < N} u_n(x) \prod_{j=1}^J u_j(T^{c_j n} \xi_j).
\end{equation}
Because the convergence set is Borel,~\cite[Theorem~1.1]{GHWXZ26} and ergodic decomposition show that~\eqref{eq:self-corr-avg} converges $\widetilde{\mu}$-a.e.\ as $N \to \infty$. Take $c = |c_1|$ if $J = 1$ and $c = |c_{j_0} - c_{j_1}|$ (for any $j_1 \ne j_0$) if $J > 1$; then~\cite[Lemma~2.4]{ZK18} and~\eqref{eq:uj-vanish} show that the $L^2(\widetilde{\mu})$-limit is $0$. Thus~\eqref{eq:self-corr-avg} converges to $0$ for $\widetilde{\mu}$-a.e.\ $(x, \xi)$.

By~\eqref{eq:self-corr-disint}, there is a full-measure Borel set $X_2' \subseteq X_{\mathrm{gen}}$ on which~\eqref{eq:self-corr-avg} tends to $0$ for $\nu_x$-a.e.\ $\xi \in K_0^J$. Fix $x \in X_2'$ and $\delta > 0$, pick $\eta_\delta \in C(\R)$ with $\1_{[-\delta/2, \delta/2]} \le \eta_\delta \le \1_{(-\delta, \delta)}$, and for integers $1 \le L \le R$ set
\[
\Psi_{x, \delta, L, R}(\xi) := \prod_{N = L}^R \eta_\delta\!\left(\E_{n < N} u_n(x) \prod_{j=1}^J u_j(T^{c_j n} \xi_j)\right) \in C(K_0^J).
\]
At $\xi = (T^{c_1 h} x, \dots, T^{c_J h} x)$, we have $\Psi_{x, \delta, L, R}(\xi) \le \1_{S_{\delta, L, R}(u(x))}(h)$, where
\[
S_{\delta, L, R}(u(x)) := \bigl\{h \in \Z : \forall L \le N \le R,\; \bigl|\E_{n < N} u_n(x) u_{n+h}(x)\bigr| < \delta\bigr\}.
\]
Write $\underline{d}(S) := \liminf_{H \to \infty} \E_{h < H} \1_S(h)$ for lower asymptotic density. Genericity of $x \in X_{\mathrm{gen}}$ for all of $C(K_0^J)$ gives
\begin{equation}\label{eq:bfko-bound}
\begin{aligned}
\underline{d}\bigl(S_{\delta, L, R}(u(x))\bigr)
&\ge \lim_{H \to \infty} \E_{h < H} \Psi_{x, \delta, L, R}\bigl(T^{c_1 h} x, \dots, T^{c_J h} x\bigr) \\
&= \int_{K_0^J} \Psi_{x, \delta, L, R}\, d\nu_x
\ge \nu_x\!\left(\left\{\xi : \sup_{N \ge L} \left|\E_{n < N} u_n(x) \prod_{j=1}^J u_j(T^{c_j n} \xi_j)\right| \le \frac{\delta}{2}\right\}\right).
\end{aligned}
\end{equation}
The right-hand side of~\eqref{eq:bfko-bound} is independent of $R \ge L$ and tends to $1$ as $L \to \infty$. Hence $u(x)$ satisfies the BFKO orthogonality condition $(\perp)$ of~\cite[p.~2]{ZK14} along the tempered strong F\o lner sequence $\{0, \dots, N-1\}$ in $\Z$. By~\cite[Theorem~1.2]{ZK14}, for every invertible ergodic target $(Y, \mathcal{C}, \nu, S)$ and every $g \in L^\infty(Y, \nu)$, $\E_{n < N} u_n(x) g(S^n y) \to 0$ for $\nu$-a.e.\ $y \in Y$. General targets (possibly non-ergodic or non-invertible) follow by one-sided shift coding, two-sided natural extension, and ergodic decomposition. Finally, if $\phi_{j_0} \perp Z_\infty(T)$, then $h_{j_0}^{\mathrm{nil}} = 0$, so every term lies in Case~2 and the limit vanishes.
\end{proof}

\subsection{Conditional fiber independence of the empirical source law}\label{subsec:source-c}

\begin{proposition}[Source property (c) for a single system]\label{prop:source-c}
There exists a Borel set $X_{(c)} \subseteq X_{(a)}$ with $\mu(X_{(c)}) = 1$ such that for every $x \in X_{(c)}$ and every $(d, t) \in \N_{\ge 1} \times \Z$, the empirical measure $m_W = m_W^{(d,t)}(x)$ on $(K_0^J, U_d)$ satisfies:
\begin{enumerate}
\item for each $1 \le j \le J$, the $j$-th marginal $\mu_j$ of $m_W$ is the unique ergodic component $\mu_j = s_j \cdot \mu|_{E_j}$ of $T^{d a_j}$ containing $T^{a_j t} x$, where $E_j = \pi_D^{-1}(D_j)$ is an atom of $\mathcal{I}(T^{d a_j}) \subseteq D(T)$ of measure $1/s_j$ ($s_j \mid |d a_j|$). With $\nu_j := s_j \cdot \nu_D|_{D_j}$, the coordinate system $(E_j, \mu_j, T^{d a_j}) \to (D_j, \nu_j, T_D^{d a_j})$ is ergodic and relatively weakly mixing over its distal base $D_j$, inheriting the exact fiber disintegration $\{\mu_z\}_{z \in D_j}$ from $(K_0, \mu, T) \to (D(T), \nu_D, T_D)$;
\item writing $\pi_{D_W}(w_1, \dots, w_J) := (\pi_D(w_1), \dots, \pi_D(w_J)) \in D_W := D_1 \times \dots \times D_J$,
\begin{equation}\label{eq:fiber-indep}
\mathcal{L}_{m_W}\bigl((w_1, \dots, w_J) \mid \pi_{D_W}\bigr) = \bigotimes_{j=1}^J \mu_{\pi_D(w_j)}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For each $(d, t)$ and $1 \le j \le J$, Birkhoff's theorem for $T^{d a_j}$ on $\mathcal{A}_0$ identifies the $j$-th marginal $\mu_j$ of $m_W$ with the normalized restriction $\mu_j = s_j \cdot \mu|_{E_j}$ to the atom $E_j$ of $\mathcal{I}(T^{d a_j})$ containing $T^{a_j t} x$~\cite[(2.7)]{GHWXZ26}. Since $\mathcal{I}(T^{d a_j})$ is finite, it lies inside $D(T)$, so $E_j = \pi_D^{-1}(D_j)$ with $\nu_D(D_j) = 1/s_j$, and the disintegration $\mu_j = \int_{D_j} \mu_z\, d\nu_j(z)$ retains the same fiber measures $\mu_z$. Given $f, g \in L^\infty(\mu_j)$ with $\E_{\mu_j}(f \mid D_j) = 0$, their zero extensions $\tilde{f} := f \1_{E_j}$ and $\tilde{g} := g \1_{E_j}$ satisfy $\E_\mu(\tilde{f} \mid D(T)) = 0$. Applying~\cite[(2.4)]{GHWXZ26} with $c = d a_j$ yields
\[
\E_{h < H} \int_{D_j} \bigl|\E_{\mu_j}(g (f \circ T^{d a_j h}) \mid D_j)\bigr|^2 d\nu_j
= s_j\, \E_{h < H} \int_{D(T)} \bigl|\E_\mu(\tilde{g}(\tilde{f} \circ T^{d a_j h}) \mid D(T))\bigr|^2 d\nu_D \longrightarrow 0
\]
as $H \to \infty$, which proves (1).

For (2), fix $(d, t)$ and tests $\phi_j \in \mathcal{A}_0$, $\psi_j \in \mathcal{A}_0 \cap L^\infty(D(T))$ ($1 \le j \le J$). By Lemma~\ref{lem:compact-model}(2), we have $\phi_j^D := \E_\mu(\phi_j \mid D(T)) \in \mathcal{A}_0$. We apply~\cite[Theorem~1.2]{GHWXZ26} (pointwise characteristicity of $D(T)$ for the distinct nonzero speeds $d a_1, \dots, d a_J$) to $(\phi_j \psi_j) \circ T^{a_j t}$, and intersect over the countable family of $(d, t)$, $\phi_j \in \mathcal{A}_0$, and $\psi_j \in \mathcal{A}_0 \cap L^\infty(D(T))$. On the resulting full-measure Borel set,
\begin{align*}
\int_{K_0^J} \prod_{j=1}^J \phi_j(w_j) \psi_j(w_j)\, dm_W
&= \lim_{N \to \infty} \E_{n < N} \prod_{j=1}^J (\phi_j \psi_j)\bigl(T^{a_j(dn+t)} x\bigr) \\
&= \lim_{N \to \infty} \E_{n < N} \prod_{j=1}^J (\phi_j^D \psi_j)\bigl(T^{a_j(dn+t)} x\bigr)
= \int_{K_0^J} \prod_{j=1}^J \phi_j^D(w_j) \psi_j(w_j)\, dm_W.
\end{align*}
Since $\mu_j \le s_j \mu$, the algebra $\mathcal{A}_0$ is $L^1(\mu_j)$-dense in $L^\infty(\mu_j)$ and $\mathcal{A}_0 \cap L^\infty(D(T))$ is $L^1(\nu_j)$-dense in $L^\infty(D_j, \nu_j)$. We telescope one coordinate at a time to extend this identity to all bounded measurable $\phi_j \in L^\infty(\mu_j)$ and $\psi_j \in L^\infty(D_j, \nu_j)$, with no uniform $L^\infty$ bound required on the $L^1$ approximants. This proves~\eqref{eq:fiber-indep}.
\end{proof}

\section{Distal reduction with a prescribed source orbit}\label{sec:distal-reduction}

\subsection{Admissible source orbits and selected measures}\label{subsec:admissible}

Throughout \S\ref{sec:distal-reduction}, probability spaces are standard, transformations are invertible, all test functions are real-valued and bounded, and equalities of measurable functions hold almost everywhere. We formalize the orbit interface established in \S\ref{sec:source-machinery} and preserved under iteration in \S\ref{sec:transfer-closure}.

\begin{definition}[Admissible source orbit]\label{def:admissible}
Let $K_W$ be a finite product of compact metric spaces equipped with a product of homeomorphisms $U : K_W \to K_W$, and let $z_n = U^n z_0$ ($n \in \Z$) be an orbit. We call this orbit \emph{admissible} if the following three properties hold along every arithmetic progression $n \mapsto dn + t$ ($d \ge 1$, $t \in \Z$), writing $z_n$ for $z_{dn+t}$ and $U$ for $U^d$ on the progression:
\begin{enumerate}
\item[(a)] For every $F \in C(K_W)$ and every nilsequence $(u_n)$, the averages $\E_{n < N} F(z_n) u_n$ converge. In particular, the empirical measures converge weakly to a step-invariant Borel probability measure $m_W$ on $K_W$.
\item[(b)] For every $F \in C(K_W)$, every probability-preserving system $(Y, m, S)$, and every $G \in L^\infty(Y, m)$, the averages $\E_{n < N} F(z_n) G(S^n y)$ converge for $m$-almost every $y \in Y$.
\item[(c)] Each coordinate of $K_W$, equipped with its marginal of $m_W$ and its own step, is ergodic and admits a distal factor over which it is relatively weakly mixing. Conditioned on the tuple $D_W$ of these distal bases, the joint coordinate law under $m_W$ is the product of the respective fiber measures (both $m_W$ and $D_W$ may depend on the progression).
\end{enumerate}
\end{definition}

The empty product is the one-point system, which is admissible by~\cite[Corollary~3.4]{HK09} for~(a), Birkhoff's theorem for~(b), and vacuously for~(c). By Propositions~\ref{prop:source-a} and~\ref{prop:source-c} and Theorem~\ref{thm:source-b}, for any ergodic invertible standard system $(X, \mu, T)$ and finite bounded tuple on the enriched compact model of Lemma~\ref{lem:compact-model}, the orbit~\eqref{eq:prog-orbit} is admissible for $\mu$-almost every $x \in X$.

Write $W$ for the coordinate random variable on $(K_W, m_W)$. By~\cite[(2.4)--(2.6)]{GHWXZ26}, the extension $W \to D_W$ is relatively weakly mixing, and relative weak mixing passes to nonzero powers and to products of fiber measures over a joining of distal bases. By relative disjointness of relatively weakly mixing and distal extensions, any such conditional product persists upon conditioning on a larger distal parameter in an invariant joining. None of these facts requires ergodicity of the joint law.

\begin{theorem}[Weighted distal reduction]\label{thm:distal-red}
Let $z_n$ be an admissible orbit, let $F \in C(K_W)$, and let $I \subset \Z \setminus \{0\}$ be finite and nonempty. Let $(X, \mu, T)$ be an ergodic invertible standard probability-preserving system with maximal distal factor $D$. For bounded measurable functions $f_i \in L^\infty(X, \mu)$ ($i \in I$), if $\E_\mu(f_b \mid D) = 0$ for some $b \in I$, then
\begin{equation}\label{eq:distal-red}
\E_{n < N} F(z_n) \prod_{i \in I} f_i(T^{in} x) \longrightarrow 0 \qquad \text{for } \mu\text{-almost every } x \in X.
\end{equation}
\end{theorem}

Our proof transplants the selected-law and square framework of~\cite[\S\S 5--7]{GHWXZ26} (used for mixing transformations in~\cite[\S\S 3--6]{Ope26}) to heterogeneous auxiliary systems carrying the source variable $W$. Structurally, Definition~\ref{def:aux-sys}, \eqref{eq:sel-lengths}--\eqref{eq:sel-eval}, Lemmas~\ref{lem:sel-exist}--\ref{lem:sel-cond}, Proposition~\ref{prop:add-indep}, and \S\ref{subsec:extremal-square} parallel~\cite[Definition~5.1, (5.6)--(5.8), Lemma~5.2, Proposition~6.1, and \S\S 7.2--7.4]{GHWXZ26}. Four adaptations enable this weighted extension. First, we carry $W$ inside the conditioning algebra $\mathcal{C}$ in~\cite[Lemma~3.2]{GHWXZ26}. Second, we absorb the deterministic multiplier $F(z_n)$ directly into the bounded rows of~\cite[Proposition~4.1]{GHWXZ26}. Third, inside the residue-averaged square~\eqref{eq:res-square}, we pair an internal row copy of $W$ in $Z$ with an external column copy along $z_{Bn+t}$ while keeping $F \in C(K_W)$ continuous. Fourth, we lower the support threshold from $3 \le k$ in~\cite[(7.7)]{GHWXZ26} to $2 \le k$, because Lemma~\ref{lem:sel-cond}(1) does not kill $W$ paired with two slots, while the square only needs $\mathcal{J} \setminus \{b\} \ne \emptyset$.

\begin{definition}[Heterogeneous auxiliary system]\label{def:aux-sys}
An \emph{auxiliary system} $(Y, m, S)$ consists of an invertible standard probability-preserving system equipped with a distal factor $(P, S_P)$ and measurable maps $x_\gamma : Y \to X_\gamma$ ($0 \le \gamma \le p$) to ergodic invertible standard systems $(X_\gamma, \mu_\gamma, T_\gamma)$, which need not coincide. Each map $x_\gamma$ satisfies $(x_\gamma)_* m = \mu_\gamma$ and $x_\gamma \circ S = T_\gamma^{q_\gamma} \circ x_\gamma$ for a nonzero integer $q_\gamma$. Each $(X_\gamma, \mu_\gamma, T_\gamma)$ has a distal base $(D_\gamma, \nu_\gamma)$ over which it is relatively weakly mixing (so $D_\gamma$ is automatically its maximal distal factor by relative disjointness~\cite[(2.6)]{GHWXZ26}, matching~\cite[\S\S 4--7]{GHWXZ26}), and the base coordinate $d_\gamma$ of $x_\gamma$ is $P$-measurable. Writing $\mu_{\gamma, d_\gamma}$ for the fiber law and setting
\[
\xi_0 := x_0, \qquad \xi_1 := (x_\gamma)_{1 \le \gamma \le p}, \qquad \kappa_0(P) := \mu_{0, d_0}, \qquad \kappa_1(P) := \bigotimes_{\gamma=1}^p \mu_{\gamma, d_\gamma},
\]
we require that for some finite constant $C_Y < \infty$,
\begin{equation}\label{eq:aux-laws}
\begin{aligned}
\mathcal{L}_m(\xi_e \mid P) &= \kappa_e(P) && (e = 0, 1), \\
\mathcal{L}_m(x_0, x_\gamma \mid P) &= \mu_{0, d_0} \otimes \mu_{\gamma, d_\gamma} && (1 \le \gamma \le p), \\
\mathcal{L}_m(x_0, x_\gamma) &\le C_Y\, (\mu_0 \otimes \mu_\gamma) && (1 \le \gamma \le p).
\end{aligned}
\end{equation}
We call $x_0$ the \emph{initial coordinate} and $x_1, \dots, x_p$ the \emph{additional coordinates} (taking the empty product when $p = 0$). No conditional independence is assumed between $x_0$ and the full tuple $\xi_1$ beyond~\eqref{eq:aux-laws}.
\end{definition}

Fix an auxiliary system $(Y, m, S)$, a source progression, and measurable integer-valued lengths $L_\ell : X_0 \to \N_{\ge 1}$ satisfying
\begin{equation}\label{eq:sel-lengths}
\inf_{X_0} L_\ell \longrightarrow \infty, \qquad \sup_{\ell \ge 1,\; k \ge 0} \#\bigl(L_\ell(X_0) \cap [2^k, 2^{k+1})\bigr) < \infty.
\end{equation}
A \emph{selected law} $\lambda$ is any weak-$*$ subsequential limit on $K_W \times Y^I$ of the probability measures
\begin{equation}\label{eq:sel-measures}
\lambda_\ell := \int_Y \E_{n < L_\ell(x_0(y))} \delta_{(z_n,\, (S^{in} y)_{i \in I})}\, dm(y).
\end{equation}

\begin{lemma}[Existence and low marginals of selected laws]\label{lem:sel-exist}
A subsequential limit $\lambda$ of~\eqref{eq:sel-measures} exists and is invariant under $U \times S_I$, where $S_I((y_i)_{i \in I}) = (S^i y_i)_{i \in I}$. Along its defining subsequence,
\begin{equation}\label{eq:sel-eval}
\int F(W) \prod_{i \in I} H_i(y_i)\, d\lambda = \lim_{\ell \to \infty} \int_Y \E_{n < L_\ell(x_0(y))} F(z_n) \prod_{i \in I} H_i(S^{in} y)\, dm(y)
\end{equation}
for all $F \in C(K_W)$ and all $H_i \in L^\infty(Y, m)$. The marginal of $W$ is $m_W$, the marginal of $(W, y_i)$ is $m_W \otimes m$ for every $i \in I$, and for all $i \ne j$ in $I$ and $H_i, H_j \in L^\infty(Y, m)$,
\begin{equation}\label{eq:two-slot}
\int H_i(y_i) H_j(y_j)\, d\lambda = \int_Y H_i\, \E_m\bigl(H_j \mid \mathcal{I}(S^{j-i})\bigr)\, dm.
\end{equation}
\end{lemma}

\begin{proof}
Embed $Y$ as a Borel subset of a compact metric space $K_Y$ and pass to a weak-$*$ convergent subsequence on $K_W \times K_Y^I$. By Birkhoff's ergodic theorem for $S^i$ and dominated convergence, the $i$-th slot marginal of $\lambda_\ell$ converges on every bounded measurable test to its integral against $m$. Every slot marginal of $\lambda$ therefore equals $m$ and is concentrated on $Y$. We approximate each bounded measurable $H_i$ in $L^1(m)$ by continuous functions on $K_Y$ with the same uniform bound and telescope, which gives~\eqref{eq:sel-eval} along the same subsequence.

A shift of $n$ by $1$ alters the right-hand side of~\eqref{eq:sel-eval} by at most
\[
\frac{2}{\inf L_\ell}\, \|F\|_\infty \prod_{i \in I} \|H_i\|_\infty \longrightarrow 0,
\]
so $\lambda$ is $(U \times S_I)$-invariant. Property~(a) of Definition~\ref{def:admissible} identifies the $W$-marginal as $m_W$.

Fix a single slot $i \in I$. By property~(b) for $(Y, m, S^i)$, the averages $\E_{n < N} F(z_n) H_i(S^{in} y)$ converge $m$-a.e. Since $L_\ell(x_0(y)) \ge \inf L_\ell \to \infty$, the averages along $L_\ell(x_0(y))$ share this $m$-a.e.\ limit. By~\eqref{eq:sel-eval}, dominated convergence, and $S$-invariance of $m$,
\[
\int F(W) H_i(y_i)\, d\lambda
= \lim_{N \to \infty} \E_{n < N} F(z_n) \int_Y H_i(S^{in} y)\, dm(y)
= \left(\int F\, dm_W\right)\left(\int H_i\, dm\right).
\]
Hence $(W, y_i)$ has product law $m_W \otimes m$. For two distinct slots $i \ne j$ with no source factor,~\cite[Theorem~1.1]{GHWXZ26} on $(Y, m, S)$ and ergodic decomposition remove the selector $L_\ell(x_0(y))$ in the same way. A change of variables by $S^{in}$ and the mean ergodic theorem for $S^{j-i}$ then give~\eqref{eq:two-slot}.
\end{proof}

Write $P_i := P(y_i)$, $x_{\gamma, i} := x_\gamma(y_i)$, $d_{\gamma, i} := d_\gamma(y_i)$, and set the joint distal parameter
\[
P^* := \bigl(D_W, (P_i)_{i \in I}\bigr),
\]
which is distal under $U \times S_I$ as a joining of distal powers. Denote by $\kappa_W(D_W)$ the conditional fiber law of $W$ given $D_W$ under $m_W$.

\begin{lemma}[Conditional one-slot and unweighted two-slot laws]\label{lem:sel-cond}
Under every selected law $\lambda$:
\begin{enumerate}
\item for every $i \in I$ and $e \in \{0, 1\}$, $\mathcal{L}_\lambda(W, \xi_e(y_i) \mid P^*) = \kappa_W(D_W) \otimes \kappa_e(P_i)$;
\item for all distinct $i, j \in I$ and $e_i, e_j \in \{0, 1\}$, $\mathcal{L}_\lambda(\xi_{e_i}(y_i), \xi_{e_j}(y_j) \mid P^*) = \kappa_{e_i}(P_i) \otimes \kappa_{e_j}(P_j)$;
\item for all $0 \le \gamma, \delta \le p$ and distinct $i, j \in I$,
\begin{equation}\label{eq:two-slot-dom}
\mathcal{L}_\lambda(x_{\gamma, i}, x_{\delta, j}) \le |q_\delta (j - i)|\, (\mu_\gamma \otimes \mu_\delta).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), condition the product marginal $m_W \otimes m$ of $(W, y_i)$ from Lemma~\ref{lem:sel-exist} on $(D_W, P_i)$ to obtain $\kappa_W(D_W) \otimes \kappa_e(P_i)$. Relative disjointness~\cite[(2.6)]{GHWXZ26} then enlarges the conditioning base from $(D_W, P_i)$ to the distal extension $P^*$.

For (2), put $\mathcal{F}_e := \sigma(P, \xi_e)$. By~\eqref{eq:aux-laws} and~\cite[(2.5)]{GHWXZ26}, $\mathcal{F}_e$ is relatively weakly mixing over $P$. Therefore, for every $H \in L^\infty(\mathcal{F}_e)$ and every $a \ne 0$,
\[
\E_m\bigl(H \mid \mathcal{I}(S^a)\bigr) = \E_m\bigl(\E_m(H \mid P) \mid \mathcal{I}(S^a)\bigr).
\]
By self-adjointness in~\eqref{eq:two-slot}, we replace $H_i \in L^\infty(\mathcal{F}_{e_i})$ and $H_j \in L^\infty(\mathcal{F}_{e_j})$ by their $P$-conditional expectations. This establishes the conditional product law given $(P_i, P_j)$, and relative disjointness enlarges $(P_i, P_j)$ to $P^*$.

For (3), let $H_j = g \circ x_\delta$ with $g \ge 0$ bounded. By ergodicity of $T_\delta$~\cite[(2.7)]{GHWXZ26},
\[
\E_m\bigl(H_j \mid \mathcal{I}(S^{j-i})\bigr)
= \E_{\mu_\delta}\bigl(g \mid \mathcal{I}(T_\delta^{q_\delta(j-i)})\bigr) \circ x_\delta
\le |q_\delta(j-i)| \int g\, d\mu_\delta.
\]
We substitute $H_i = f \circ x_\gamma$ ($f \ge 0$) into~\eqref{eq:two-slot} and apply the monotone class theorem to obtain~\eqref{eq:two-slot-dom}.
\end{proof}

\subsection{Joint conditional independence of the additional coordinates and \texorpdfstring{$W$}{W}}\label{subsec:add-indep}

\begin{proposition}[All additional coordinates jointly with $W$]\label{prop:add-indep}
Under every selected law $\lambda$,
\begin{equation}\label{eq:add-indep}
\mathcal{L}_\lambda\bigl(W, (\xi_1(y_i))_{i \in I} \mid P^*\bigr) = \kappa_W(D_W) \otimes \bigotimes_{i \in I} \kappa_1(P_i).
\end{equation}
\end{proposition}

\begin{proof}
Suppose~\eqref{eq:add-indep} fails. Choose a subset $\mathcal{J} \subset \{1, \dots, p\} \times I$ of minimal cardinality for which
\[
\mathcal{L}_\lambda\bigl(W, (x_\alpha)_{\alpha \in \mathcal{J}} \mid P^*\bigr)
\ne \kappa_W(D_W) \otimes \bigotimes_{\alpha \in \mathcal{J}} \mu_{\gamma(\alpha), d_\alpha},
\]
where $x_\alpha = x_{\gamma, i}$ for $\alpha = (\gamma, i)$. By Lemma~\ref{lem:sel-cond}(1), $\mathcal{J}$ meets at least two distinct slots in $I$. We expand coordinate tests about their fiber means to obtain a nonzero correlation
\begin{equation}\label{eq:min-corr}
\int F(W) \prod_{i \in I} \Phi_i(P_i) \prod_{\alpha \in \mathcal{J}} f_\alpha(x_\alpha)\, d\lambda \ne 0.
\end{equation}
Here every $f_\alpha$ is centered over its base $D_\gamma$, $D_W$-tests are absorbed into $F$, and all tests are real with modulus at most $1$. By $L^1(m_W)$-density of $C(K_W)$ in $L^\infty(m_W)$, we may take $F \in C(K_W)$ continuous. Minimality gives the conditional product law for $W$ together with every proper subset of $\mathcal{J}$.

Pick $\alpha = (\gamma, i) \in \mathcal{J}$ and $\beta = (\delta, j) \in \mathcal{J}$ with $i \ne j$. Let $V$ be the factor generated by $P^*$, $W$, and $(x_\tau)_{\tau \in \mathcal{J} \setminus \{\alpha\}}$. By minimality, property~(c), and~\cite[(2.5)]{GHWXZ26}, $V \to P^*$ is relatively weakly mixing. Define the joining operator $(KH)(x_\alpha) := \E_\lambda(H \mid x_\alpha)$ from $L^\infty(V)$ to $L^\infty(X_\gamma, \mu_\gamma)$. Recall from~\cite[(3.1)]{GHWXZ26} that $\mathcal{H}(T_\gamma^{q_\gamma i}, D_\gamma) \subset L^2(\mu_\gamma)$ is the closed subspace of functions orthogonal to $D_\gamma$ whose fiberwise spectral measures under $T_\gamma^{q_\gamma i}$ satisfy the pairwise-joining regularity condition of~\cite[Lemma~3.2]{GHWXZ26}, built on Host's joining theorem~\cite{Hos91} and~\cite[Theorem~1]{Ass00}. We claim that
\begin{equation}\label{eq:join-op}
\E_\lambda(H \mid P^*) = 0 \implies KH \in \mathcal{H}(T_\gamma^{q_\gamma i}, D_\gamma) \qquad (H \in L^\infty(V)).
\end{equation}
To verify~\eqref{eq:join-op}, we apply~\cite[Lemma~3.2, pp.~9--12]{GHWXZ26} (which allows two distinct extensions) with $A = x_\alpha$ on $(X_\gamma, \mu_\gamma, T_\gamma^{q_\gamma i}) \to D_\gamma$, $B = x_\beta$ on $(X_\delta, \mu_\delta, T_\delta^{q_\delta j}) \to D_\delta$, and conditioning algebra $\mathcal{C} := \sigma(P^*, W, (x_\tau)_{\tau \in \mathcal{J} \setminus \{\alpha, \beta\}})$. Condition~\cite[(3.2)]{GHWXZ26} holds by minimality upon omitting $\alpha$ or $\beta$, including the case $\mathcal{J} = \{\alpha, \beta\}$ via Lemma~\ref{lem:sel-cond}(1). Condition~\cite[(3.3)]{GHWXZ26} holds by the unweighted two-slot law of Lemma~\ref{lem:sel-cond}(2) and the projection of~\eqref{eq:two-slot-dom} onto $D_\gamma \times D_\delta$. Since $\E_\lambda(H \mid d_{\gamma, i}) = 0$, \cite[Lemma~3.2]{GHWXZ26} gives~\eqref{eq:join-op}.

Define $G := F(W) \prod_{l \in I} \Phi_l(P_l) \prod_{\tau \in \mathcal{J} \setminus \{\alpha\}} f_\tau(x_\tau) \in L^\infty(V)$. Since $\beta \in \mathcal{J} \setminus \{\alpha\}$, minimality forces $\E_\lambda(G \mid P^*) = 0$. Meanwhile~\eqref{eq:min-corr} gives $\int f_\alpha KG\, d\mu_\gamma \ne 0$, so $\|KG\|_{L^2(\mu_\gamma)}^2 > 0$. We replace $f_\alpha$ by $KG$ to get $\int (KG)(x_\alpha) G\, d\lambda = \|KG\|_2^2 > 0$.

Evaluate this integral using~\eqref{eq:sel-eval}. On $Y$, write $x = x_\gamma(y)$, $w = (x_\eta(y))_{\eta \ge 1,\, \eta \ne \gamma}$, and $\zeta = P(y)$. At index $n$, the summand factors as $u_n(x) v_n(\zeta, w)$, where
\[
u_n(x) := (KG)(T_\gamma^{q_\gamma i n} x) \prod_{\substack{(\gamma, l) \in \mathcal{J} \\ l \ne i}} f_{\gamma, l}(T_\gamma^{q_\gamma l n} x), \qquad
v_n(\zeta, w) := F(z_n) \prod_{l \in I} \Phi_l(S_P^{ln} \zeta) \prod_{\substack{(\eta, l) \in \mathcal{J} \\ \eta \ne \gamma}} f_{\eta, l}(T_\eta^{q_\eta l n} w_\eta).
\]
Here $F(z_n)$ is a deterministic scalar bounded by $1$ depending only on $n$, and all exponents $q_\gamma l$ in $u_n$ are distinct and nonzero. Set $s := \#\{l \in I \setminus \{i\} : (\gamma, l) \in \mathcal{J}\}$, put $r_N := \lceil (1 + \log N)^2 \rceil$, and define
\[
C_N(d) := \max_{a \in [-1, 1]^{r_N \times N}} \int_{X_\gamma} \max_{1 \le r \le r_N} \bigl|\E_{n < N} a_{rn} u_n(x)\bigr|\, d\mu_{\gamma, d}(x).
\]
Because the fiber integral depends continuously on the matrix $a \in [-1, 1]^{r_N \times N}$, the maximum coincides with a countable supremum over rational matrices, so $d \mapsto C_N(d)$ is Borel measurable. By~\eqref{eq:join-op} and~\cite[Proposition~4.1, pp.~12--13]{GHWXZ26} applied to $(X_\gamma, \mu_\gamma, T_\gamma)$ with $s$ auxiliary distinct nonzero speeds (noting $r_N^{2^s} = o(N)$ and arbitrary rows $a_{rn} \in [-1, 1]$), we obtain $\int_{D_\gamma} C_N\, d\nu_\gamma \to 0$ as $N \to \infty$.

Fix $\ell$ and $N \in L_\ell(X_0)$. Put $E_N := \{L_\ell(x_0) = N\}$ and $p_N := \E_m(\1_{E_N} \mid P)$. By~\eqref{eq:aux-laws}, $x$ and $w$ are conditionally independent given $\zeta$, and $\E_m(\1_{E_N} \mid P, x) = p_N$. Adjoin $r_N$ conditionally independent copies $w^{(1)}, \dots, w^{(r_N)}$ of $w$ given $\zeta$, independent of $y$ given $\zeta$. Put $w^{(0)} := w$, $H_r := |\E_{n < N} u_n(x) v_n(\zeta, w^{(r)})| \in [0, 1]$, and $M_N := \max_{1 \le r \le r_N} H_r$. Then
\[
\1_{E_N} H_0 \le \1_{E_N} M_N + (H_0 - M_N)_+.
\]
Conditioned on $\zeta$ and $w^{(1)}, \dots, w^{(r_N)}$, the rows $a_{rn} := v_n(\zeta, w^{(r)}) \in [-1, 1]$ are admissible in $C_N(d_\gamma)$, with the deterministic factor $F(z_n)$ untouched by resampling; hence $\E(\1_{E_N} M_N \mid P) \le p_N C_N(d_\gamma)$. Conditioned on $(P, x)$, the variables $H_0, \dots, H_{r_N} \in [0, 1]$ are i.i.d., so at most one can strictly exceed the maximum of all others, giving $\E((H_0 - M_N)_+ \mid P, x) \le (r_N + 1)^{-1}$. We integrate over $Y$ and use $\mathcal{L}_m(x_0, x_\gamma) \le C_Y(\mu_0 \otimes \mu_\gamma)$ from~\eqref{eq:aux-laws} to get
\[
\int_Y p_N C_N(d_\gamma)\, dm = \int_{E_N} C_N(d_\gamma)\, dm \le C_Y m(E_N) \int_{D_\gamma} C_N\, d\nu_\gamma.
\]
We sum over $N \in L_\ell(X_0)$ and apply~\eqref{eq:sel-lengths}:
\[
\int_Y \bigl|\E_{n < L_\ell(x_0(y))} u_n(x) v_n(\zeta, w)\bigr|\, dm(y)
\le C_Y \sup_{N \ge \inf L_\ell} \int_{D_\gamma} C_N\, d\nu_\gamma + \sum_{N \in L_\ell(X_0)} \frac{1}{r_N + 1} \longrightarrow 0
\]
as $\ell \to \infty$, contradicting $\|KG\|_2^2 > 0$.
\end{proof}

\subsection{Extremal correlation and the residue-averaged square}\label{subsec:extremal-square}

\begin{proof}[Proof of Theorem~\ref{thm:distal-red}]
Assume~\eqref{eq:distal-red} fails. By scaling, passing to real parts, and changing one sign if needed, assume $\|F\|_\infty, \|f_i\|_\infty \le 1$ and $\limsup_{N \to \infty} A_N(x) > 2\eta$ on a set $E \subset X$ with $\mu(E) > 0$ and $\eta > 0$, where $A_N(x) := \E_{n < N} F(z_n) \prod_{i \in I} f_i(T^{in} x)$. Notice that $\lim_{N \to \infty} \|A_N\|_{L^2(\mu)} = 0$: this follows from Proposition~\ref{prop:l2-unif}(2) below (which is independent of Theorem~\ref{thm:distal-red}) because $Z_\infty(T) \subseteq D$ implies $\|f_b\|_{U^{|I|+1}(T)} = 0$.

Fix an integer $M_0 > 4/\eta$ and set $\mathcal{M} := \{\lfloor 2^k(1 + j/M_0) \rfloor : k \ge 0,\; 0 \le j < M_0\}$. Rounding $N$ down to $\mathcal{M}$ changes $A_N$ by at most $2/M_0 + 2/N < \eta$ for large $N$. Define measurable selectors $L_\ell : X \to \N_{\ge 1}$ by taking $L_\ell(x)$ to be the least $N \in \mathcal{M}$ with $N \ge 2^\ell$ and $A_N(x) > \eta$ when $x \in E$, and $L_\ell(x) := 2^\ell$ when $x \notin E$. Condition~\eqref{eq:sel-lengths} holds with at most $M_0$ lengths per dyadic band. Consider the trivial auxiliary system $(Y, m, S) = (X, \mu, T)$ with $x_0 = \id_X$, $q_0 = 1$, $P = D$, and $p = 0$. The integral over $E^c$ vanishes because $\|A_{2^\ell}\|_2 \to 0$, so~\eqref{eq:sel-eval} supplies a selected law with $\int F(W) \prod_{i \in I} f_i(y_i)\, d\lambda \ge \eta \mu(E) > 0$.

Keep $I$ fixed and let $(Y, m, S)$ range over all auxiliary systems, all progressions of the admissible source orbit, all selectors satisfying~\eqref{eq:sel-lengths}, and all selected laws $\lambda$. Consider all nonzero correlations
\begin{equation}\label{eq:ext-corr}
\int F(W) \prod_{i \in I} F_i(y_i)\, d\lambda \ne 0
\end{equation}
with continuous real $F \in C(K_W)$ and bounded real measurable slot tests $F_i$ satisfying, for some nonempty $\mathcal{J} \subseteq I$ and role map $e : \mathcal{J} \to \{0, 1\}$,
\[
F_i \in L^\infty(P, \xi_{e_i}), \quad \E_m(F_i \mid P) = 0 \quad (i \in \mathcal{J}), \qquad F_i \in L^\infty(P) \quad (i \notin \mathcal{J}).
\]
Expanding $f_i = f_i^D + (f_i - f_i^D)$ in the initial example yields such a correlation since $f_b^D = 0$. Pick an extremizer in~\eqref{eq:ext-corr} that first minimizes $k := \#\mathcal{J}$ and then maximizes $r := \sum_{i \in \mathcal{J}} e_i$. By Lemma~\ref{lem:sel-cond}(1) and Proposition~\ref{prop:add-indep},
\begin{equation}\label{eq:kr-bounds}
2 \le k \le \#I, \qquad 0 \le r < k,
\end{equation}
which is already a contradiction if $\#I = 1$.

For every selected law in this class, every $A \subseteq I$, and every role map $e' : A \to \{0, 1\}$ with either $\#A < k$, or $\#A = k$ and $\sum_{i \in A} e'_i > r$, we have
\begin{equation}\label{eq:ext-indep}
\mathcal{L}_\lambda\bigl(W, (\xi_{e'_i}(y_i))_{i \in A} \mid P^*\bigr) = \kappa_W(D_W) \otimes \bigotimes_{i \in A} \kappa_{e'_i}(P_i).
\end{equation}
Indeed, expanding bounded slot tests around their fiber means and multiplying by bounded slot-parameter tests and continuous $F \in C(K_W)$ kills every term with at least one centered slot by extremality. Because $C(K_W)$ is $L^1(m_W)$-dense in $L^\infty(m_W)$ (capturing all measurable $D_W$-multipliers too), product tests determine~\eqref{eq:ext-indep} while keeping $F \in C(K_W)$ continuous in~\eqref{eq:ext-corr}.

Fix an extremizer and pick $b \in \mathcal{J}$ with $e_b = 0$ (possible since $r < k$). Set $B := |b| \ge 1$ and $\epsilon := \sgn(b) \in \{1, -1\}$. Define the new system
\[
Z := K_W \times Y^I, \qquad m_Z := \lambda, \qquad R := (U \times S_I)^\epsilon,
\]
with coordinate projections $\rho_i(w, (y_j)) := y_i$ and $\rho_W(w, (y_j)) := w$. Notice $\rho_b \circ R = S^B \circ \rho_b$. Equip $Z$ with distal base $P_Z := P^*$, initial coordinate $\xi_0^Z := x_0 \circ \rho_b$, and additional list
\begin{equation}\label{eq:new-aux}
\xi_1^Z := \bigl(\xi_1 \circ \rho_b,\; (\xi_{e_j} \circ \rho_j)_{j \in \mathcal{J} \setminus \{b\}},\; \rho_W\bigr),
\end{equation}
listing each individual coordinate of $\rho_W$ separately. We check that $(Z, m_Z, R)$ is a heterogeneous auxiliary system in the sense of Definition~\ref{def:aux-sys}:
\begin{itemize}
\item Each old coordinate $x_\gamma \circ \rho_j$ evolves by $T_\gamma^{\epsilon j q_\gamma}$, and each coordinate of $\rho_W$ is ergodic for its own step by property~(c) and evolves by its $\epsilon$-th power.
\item The full additional law $\mathcal{L}_{m_Z}(\xi_1^Z \mid P^*)$ is the required conditional product by~\eqref{eq:ext-indep} applied to $A = \mathcal{J}$ with $e'_b = 1$ and $e'_j = e_j$ ($j \in \mathcal{J} \setminus \{b\}$), which has $\sum_{j \in \mathcal{J}} e'_j = r + 1 > r$.
\item Conditional independence over $P^*$ between $x_0 \circ \rho_b$ and each individual additional coordinate holds off $b$ by Lemma~\ref{lem:sel-cond}(2), at $b$ by~\eqref{eq:aux-laws} enlarged from $P_b$ to $P^*$ via relative disjointness, and for each coordinate of $\rho_W$ by Lemma~\ref{lem:sel-cond}(1).
\item Unconditional domination in~\eqref{eq:aux-laws} holds with constant $C_Y$ at $b$, with $|q_\gamma(j - b)|$ off $b$ by~\eqref{eq:two-slot-dom}, and with constant $1$ for each coordinate of $\rho_W$ by Lemma~\ref{lem:sel-exist} (since $(W, y_b)$ has exact product law $m_W \otimes m$). Every step holds verbatim for $k = 2$ as well as $k \ge 3$.
\end{itemize}

Now set
\[
Q(z) := F(\rho_W z) \prod_{j \in I \setminus \{b\}} F_j(\rho_j z), \qquad
g \circ \rho_b := \E_{m_Z}(Q \mid \rho_b), \qquad
Q_t := Q \circ (U \times S_I)^t \quad (0 \le t < B).
\]
By~\eqref{eq:ext-corr}, we have $\int_Y F_b g\, dm = \int_Z F_b(\rho_b z) Q(z)\, dm_Z(z) \ne 0$, so $\|g\|_{L^2(m)} > 0$. By~\eqref{eq:new-aux}, $Q$ is measurable with respect to $(P^*, \xi_1^Z)$. Since $\mathcal{J} \setminus \{b\} \ne \emptyset$ (as $k \ge 2$), \eqref{eq:ext-indep} gives $\E_{m_Z}(Q \mid P^*) = 0$, and equivariance gives the same for each $Q_t$.

Put $M_\ell := \lfloor L_\ell / B \rfloor$ at the initial coordinate $x_0 \circ \rho_b$. After omitting finitely many terms, $M_\ell$ satisfies~\eqref{eq:sel-lengths} because $[B 2^k, B 2^{k+1})$ meets at most two dyadic bands. For each residue $0 \le t < B$, pair $Z$ with the shifted progression $z_{Bn + t}$, which remains admissible by Definition~\ref{def:admissible}. Extract all $B$ selected laws $\lambda_t$ on $K_W \times Z^I$ along one common subsequence of the subsequence defining $\lambda$. Let $w'$ be the new external source variable and $(Z_i)_{i \in I}$ the new states. We claim that
\begin{equation}\label{eq:res-square}
\frac{1}{B} \sum_{t=0}^{B-1} \int F(w')\, Q_t(Z_b) \prod_{i \in I \setminus \{b\}} F_i(S^{it} \rho_b Z_i)\, d\lambda_t = \|g\|_{L^2(m)}^2 > 0.
\end{equation}
Because $F \in C(K_W)$ is continuous,~\eqref{eq:sel-eval} evaluates every integral on the left-hand side of~\eqref{eq:res-square} directly with no $L^1$ approximation. For $z \in Z$ with $y = \rho_b z$ and $Z_i = R^{in} z$, we have $\rho_b Z_i = S^{Bin} y$, so the external and off-$b$ factors equal
\[
F(z_{Bn + t}) \prod_{i \in I \setminus \{b\}} F_i\bigl(S^{i(Bn + t)} y\bigr),
\]
which is $\rho_b$-measurable and deterministic in $z_{Bn+t}$. Since $(U \times S_I)^t R^{bn} = R^{bn + \epsilon t}$, $\rho_b R^v = S^{Bv} \rho_b$, $B b = \epsilon B^2$, and $B \epsilon = b$, equivariance yields
\[
\E_{m_Z}\bigl(Q_t(R^{bn} z) \mid \rho_b\bigr) = g\bigl(S^{B(bn + \epsilon t)} y\bigr) = g\bigl(S^{b(Bn + t)} y\bigr).
\]

We condition inside the finite average and sum over $0 \le t < B$ to concatenate $u = Bn + t \in \{0, \dots, B M_\ell(x_0(y)) - 1\}$:
\begin{align*}
&\frac{1}{B} \sum_{t=0}^{B-1} \int_Z \E_{n < M_\ell(x_0(\rho_b z))} F(z_{Bn+t})\, Q_t(R^{bn} z) \prod_{i \ne b} F_i(S^{it} \rho_b R^{in} z)\, dm_Z(z) \\
&\qquad = \int_Y \E_{u < B M_\ell(x_0(y))} F(z_u)\, g(S^{bu} y) \prod_{i \ne b} F_i(S^{iu} y)\, dm(y).
\end{align*}
Since $0 \le L_\ell - B M_\ell < B$, replacing $B M_\ell$ by $L_\ell$ changes the integral by $O(B / \inf L_\ell) \to 0$. We let $\ell \to \infty$ and apply~\eqref{eq:sel-eval} for $\lambda$ to get $\int_Z Q(z) g(\rho_b z)\, dm_Z(z) = \|g\|_{L^2(m)}^2$. This proves~\eqref{eq:res-square}.

Pick a residue $t \in \{0, \dots, B-1\}$ whose integral in~\eqref{eq:res-square} is nonzero. For every $i \in I \setminus \{b\}$, the test $\widetilde{F}_i(z) := F_i(S^{it} \rho_b z)$ depends on $(P^*, \xi_{e_i}^Z)$ for $i \in \mathcal{J} \setminus \{b\}$ (via $\xi_0^Z = x_0 \circ \rho_b$ when $e_i = 0$ and $\xi_1 \circ \rho_b \subset \xi_1^Z$ when $e_i = 1$) and on $P^*$ alone for $i \notin \mathcal{J}$. By Lemma~\ref{lem:sel-cond}(1) and equivariance, $\E_{m_Z}(\widetilde{F}_i \mid P^*) = \E_m(F_i \mid P)(S_P^{it} P_b) = 0$ for every $i \in \mathcal{J} \setminus \{b\}$. At slot $b$, the test $\widetilde{F}_b := Q_t$ depends on $(P^*, \xi_1^Z)$ (role $1$) and satisfies $\E_{m_Z}(\widetilde{F}_b \mid P^*) = 0$. This constructs a nonzero correlation in~\eqref{eq:ext-corr} with $k$ centered slots and $r + 1$ additional roles, contradicting extremality.
\end{proof}

\section{Uniformity bounds and weighted convergence on distal targets}\label{sec:distal-targets}

\subsection{Sharp arbitrary-weight \texorpdfstring{$L^2$}{L2} uniformity bounds}\label{subsec:l2-unif}

For any (not necessarily ergodic) invertible standard probability-preserving system $(Y, \mathcal{C}, \nu, S)$, recall the Gowers--Host--Kra uniformity seminorms $\|g\|_{U^l(Y,\nu,S)}$~\cite[\S\S 3--4]{HK05}, \cite[\S 2.2, (5)--(9)]{CFH11} (extended to complex functions with the alternating-conjugation convention of~\cite[(11)]{HK05} and~\cite[\S 3.2.2]{HK09}) and the modified seminorms $\|g\|_{U^l(Y,\nu,S,c)}$ ($l \ge 1$, $c \in \Z \setminus \{0\}$) of~\cite[Definition~2.1]{ZK18} with the same complex convention:
\begin{equation}\label{eq:hk-seminorm}
\begin{aligned}
\|g\|_{U^1(Y,\nu,S,c)} &:= \|\E_\nu(g \mid \mathcal{I}(S^c))\|_{L^2(\nu)}, \\
\|g\|_{U^{l+1}(Y,\nu,S,c)}^{2^{l+1}} &:= \limsup_{H \to \infty} \frac{1}{2H+1} \sum_{h=-H}^H \|(g \circ S^h)\overline{g}\|_{U^l(Y,\nu,S,c)}^{2^l}.
\end{aligned}
\end{equation}
Here $\|g\|_{U^l(Y,\nu,S)} := \|g\|_{U^l(Y,\nu,S,1)}$ (with $\|g\|_{U^l(Y,\nu,S,-c)} = \|g\|_{U^l(Y,\nu,S,c)}$ because $\mathcal{I}(S^{-c}) = \mathcal{I}(S^c)$); when $c = 1$, the limit exists in~\eqref{eq:hk-seminorm} by~\cite[(5)--(6)]{CFH11}. By~\cite[Lemma~4.3]{HK05} and~\cite[(10)]{CFH11}, for every integer $k \ge 0$ and every $g \in L^\infty(Y, \nu)$ on a standard invertible system (with $Z_0(Y, S) = \mathcal{I}(S)$),
\begin{equation}\label{eq:hk-char}
\|g\|_{U^{k+1}(Y,\nu,S)} = 0 \iff \E_\nu\bigl(g \mid Z_k(Y, S)\bigr) = 0.
\end{equation}

\begin{proposition}[Sharp double-copy and arbitrary-weight $L^2$ uniformity bounds]\label{prop:l2-unif}
Let $(Y, \mathcal{C}, \nu, S)$ be any (not necessarily ergodic) standard invertible probability-preserving system, let $K \ge 1$, let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be pairwise distinct nonzero integers, and let $g_1, \dots, g_K \in L^\infty(Y, \nu)$ satisfy $\|g_i\|_\infty \le 1$.
\begin{enumerate}
\item There exists $C_1 = C_1(b_1, \dots, b_K) > 0$ such that for every $j \in \{1, \dots, K\}$,
\begin{equation}\label{eq:l2-double}
\limsup_{N \to \infty} \E_{n < N} \left| \int_Y \prod_{i=1}^K g_i(S^{b_i n} y)\, d\nu(y) \right|^2 \le C_1 \, \|g_j\|_{U^K(Y, \nu, S)}^2.
\end{equation}
\item There exists $C_2 = C_2(b_1, \dots, b_K) > 0$ such that for every scalar sequence $(w_n)_{n \ge 0} \subset \C$ with $\sup_n |w_n| \le 1$ and every $j \in \{1, \dots, K\}$,
\begin{equation}\label{eq:l2-weighted}
\limsup_{N \to \infty} \left\| \E_{n < N} w_n \prod_{i=1}^K (g_i \circ S^{b_i n}) \right\|_{L^2(\nu)} \le C_2 \, \|g_j\|_{U^{K+1}(Y, \nu, S)}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For (1), when $K = 1$, $S$-invariance gives
\[
\left|\int_Y g_1(S^{b_1 n} y)\, d\nu\right|^2 = \left|\int_Y \E_\nu\bigl(g_1 \mid \mathcal{I}(S)\bigr)\, d\nu\right|^2 \le \|g_1\|_{U^1(S)}^2.
\]
Suppose now $K \ge 2$, fix $j \in \{1, \dots, K\}$, and pick $i_0 \in \{1, \dots, K\} \setminus \{j\}$. A shift by $S^{-b_{i_0} n}$ gives $\int_Y \prod_{i=1}^K g_i(S^{b_i n} y)\, d\nu = \int_Y g_{i_0}(y) \prod_{i \ne i_0} g_i(S^{(b_i - b_{i_0})n} y)\, d\nu$. We square on $(Y \times Y, \nu \otimes \nu, S \times S)$ with $G_i := g_i \otimes \overline{g_i}$ and apply Cauchy--Schwarz:
\[
\E_{n < N} \left| \int_Y \prod_{i=1}^K g_i(S^{b_i n} y)\, d\nu \right|^2
\le \left\| \E_{n < N} \prod_{i \ne i_0} (S \times S)^{(b_i - b_{i_0})n} G_i \right\|_{L^2(\nu \otimes \nu)}.
\]
The $K - 1 \ge 1$ speeds $b_i - b_{i_0}$ ($i \ne i_0$) are pairwise distinct and nonzero, with $j \ne i_0$. Expand each $G_i$ into $4$ real-valued tensor products $u_i \otimes v_i$ ($u_i, v_i \in \{\RePart g_i, \ImPart g_i\}$), and apply~\cite[Lemma~2.4]{ZK18} on $(Y \times Y, \nu \otimes \nu, S \times S)$ along $\{0, \dots, N-1\}$. Set $c := |b_j - b_{i_0}|$ if $K = 2$, and $c := |b_j - b_{i_1}|$ for any $i_1 \notin \{i_0, j\}$ if $K \ge 3$; this bounds the $\limsup$ of each real term by a constant times $\|u_j \otimes v_j\|_{U^{K-1}(S \times S, c)}$. By~\cite[Lemma~2.6, p.~4]{ZK18} with $l = K - 1 \ge 1$ and $a = b = 1$,
\[
\|u_j \otimes v_j\|_{U^{K-1}(S \times S, c)}
\le c^{2^{-(K-1)}} \|u_j\|_{U^K(S)} \|v_j\|_{U^K(S)}
\le c^{2^{-(K-1)}} \|g_j\|_{U^K(S)}^2,
\]
by subadditivity of $\|\cdot\|_{U^K}$ and $\|\overline{g_j}\|_{U^K} = \|g_j\|_{U^K}$. We sum the $4^{K-1}$ terms to obtain~\eqref{eq:l2-double}.

For (2), set $u_n := \prod_{i=1}^K (g_i \circ S^{b_i n})$ and $A_N := \E_{n < N} w_n u_n$. For any fixed integer $H \ge 1$, the Hilbert-space van der Corput inequality in $L^2(\nu)$ yields
\[
\limsup_{N \to \infty} \|A_N\|_{L^2(\nu)}^2
\le \frac{1}{H} + \frac{2}{H} \sum_{h=1}^{H-1} \left(1 - \frac{h}{H}\right) \limsup_{N \to \infty} \left| \E_{n < N} w_{n+h}\overline{w_n} \int_Y \prod_{i=1}^K g_{i,h}(S^{b_i n} y)\, d\nu(y) \right|,
\]
where $g_{i,h} := (g_i \circ S^{b_i h})\overline{g_i}$. Since $|w_{n+h}\overline{w_n}| \le 1$, Cauchy--Schwarz in $n$ and Part~(1) bound the $h$-th $\limsup$ by $C_1^{1/2} \|(g_j \circ S^{b_j h})\overline{g_j}\|_{U^K(S)}$. Enlarge the nonnegative sum over $m = b_j h$ ($1 \le h < H$) to all $|m| \le |b_j| H$ and apply H\"older's inequality with exponent $2^K$:
\[
\limsup_{N \to \infty} \|A_N\|_{L^2(\nu)}^2
\le \frac{1}{H} + 2 C_1^{1/2}(2|b_j| + 1) \left(\frac{1}{2|b_j|H + 1} \sum_{m=-|b_j|H}^{|b_j|H} \|(g_j \circ S^m)\overline{g_j}\|_{U^K(S)}^{2^K}\right)^{2^{-K}}.
\]
As $H \to \infty$,~\eqref{eq:hk-seminorm} gives $\limsup_N \|A_N\|_2^2 \le 2 C_1^{1/2}(2|b_j| + 1)\|g_j\|_{U^{K+1}(S)}^2$, which proves~\eqref{eq:l2-weighted}.
\end{proof}

\subsection{Transfinite distal induction over \texorpdfstring{$Z_\infty$}{Z\_infty}}\label{subsec:distal-ind}

As in~\cite[\S 2.3]{GHWXZ26}, an extension $(Y, \nu, S) \to (A, \nu_A, S)$ of standard probability-preserving systems is \emph{compact} when $L^2(Y, \nu)$ is the closed linear span of closed $S$-invariant $L^\infty(A)$-submodules of finite fiber rank. A system $(Y, \nu, S)$ is \emph{distal} when it arises from the trivial factor through a countable transfinite tower of compact extensions, taking joins at limit ordinals. Appendix~\ref{app:distal-towers} gives self-contained proofs of the three Furstenberg--Zimmer lemmas used below: existence of the maximal distal factor $D(Y, S)$ (Lemma~\ref{lem:fz-dichotomy}), the relativized distal tower over $Z_\infty(Y, S)$ (Lemma~\ref{lem:rel-tower}), and bounded fiberwise orthonormal bases preserving $Z_\infty$-orthogonality (Lemma~\ref{lem:fiber-basis}).

Throughout \S\ref{subsec:distal-ind}, let $(K_W, U, z_0)$ be a compact metric homeomorphism orbit $z_n = U^n z_0$ satisfying Property~(a) of Definition~\ref{def:admissible} on the base progression ($d = 1, t = 0$): for every $F \in C(K_W)$ and every nilsequence $(u_n)$, the limit $\lim_{N \to \infty} \E_{n < N} F(z_n) u_n$ exists.

\begin{proposition}[Base stage $Z_\infty$]\label{prop:base-zinf}
Let $(Y, \mathcal{C}, \nu, S)$ be an ergodic invertible standard system, let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be distinct nonzero integers, and let $F \in C(K_W)$. For all $g_1, \dots, g_K \in L^\infty(Z_\infty(Y, S))$, the averages $\E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)$ converge for $\nu$-a.e.\ $y \in Y$.
\end{proposition}

\begin{proof}
Rescale so that $\|F\|_\infty, \|g_i\|_\infty \le 1$. Since $Z_\infty = \bigvee_{k=1}^\infty Z_k$ and each $Z_k$ is an inverse limit of $k$-step nilsystems~\cite[Theorem~10.1]{HK05}, for each integer $r \ge 1$ choose a finite-step ergodic nilsystem factor $\pi_r : (Y, S) \to (G_r/\Gamma_r, T_r)$ with $T_r(x\Gamma_r) = \tau_r x\Gamma_r$ and continuous functions $\psi_1^{(r)}, \dots, \psi_K^{(r)} \in C(G_r/\Gamma_r)$ satisfying $\|\psi_i^{(r)}\|_\infty \le 1$ and $\|g_i - \psi_i^{(r)} \circ \pi_r\|_{L^1(\nu)} < 2^{-r}$. For each $r \ge 1$, let $Y_r \subseteq Y$ be the $S$-invariant $\nu$-conull set on which $\pi_r(Sy) = T_r \pi_r(y)$. For every $y \in \bigcap_{r \ge 1} Y_r$ and every $r \ge 1$, the product
\[
u_n^{(r)}(y) := \prod_{i=1}^K \psi_i^{(r)}\bigl(T_r^{b_i n} \pi_r(y)\bigr)
\]
is a nilsequence on the product nilmanifold $(G_r/\Gamma_r)^K$ driven by $(\tau_r^{b_1}, \dots, \tau_r^{b_K}) \in G_r^K$, valid for positive and negative $b_i$. By Property~(a), $\E_{n < N} F(z_n) u_n^{(r)}(y)$ converges for every $y \in \bigcap_{r \ge 1} Y_r$ and $r \ge 1$. Put $h_i^{(r)} := |g_i - \psi_i^{(r)} \circ \pi_r|$. By telescoping and Birkhoff's theorem for $S^{b_i}$, on a single $\nu$-conull set we have
\[
\limsup_{M, N \to \infty} \left|\E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y) - \E_{n < M} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)\right|
\le 2 \sum_{i=1}^K \E_\nu\bigl(h_i^{(r)} \mid \mathcal{I}(S^{b_i})\bigr)(y).
\]
By summability of $\|h_i^{(r)}\|_{L^1(\nu)}$ and Beppo Levi's theorem, the right-hand side tends to $0$ as $r \to \infty$ for $\nu$-a.e.\ $y$.
\end{proof}

\begin{proposition}[Compact-extension step via tensor van der Corput]\label{prop:compact-step}
Let $\pi : (Y, \mathcal{C}, \nu, S) \to (A, \mathcal{A}, \nu_A, S)$ be a compact extension of ergodic invertible standard systems with $Z_\infty(Y, S) \subseteq A$, and let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be pairwise distinct. Assume that for every $G \in C(K_W)$ and all $h_1, \dots, h_K \in L^\infty(A, \nu_A)$, the averages $\E_{n < N} G(z_n) \prod_{i=1}^K h_i(S^{b_i n} a)$ converge for $\nu_A$-a.e.\ $a \in A$. Then:
\begin{enumerate}
\item for every $F \in C(K_W)$ and all $g_1, \dots, g_K \in L^\infty(Y, \nu)$ with $\E_\nu(g_j \mid Z_\infty(Y, S)) = 0$ for some $j$,
\begin{equation}\label{eq:compact-vanish}
\lim_{N \to \infty} \E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y) = 0 \qquad \text{for } \nu\text{-a.e.\ } y \in Y;
\end{equation}
\item for every $F \in C(K_W)$ and all $g_1, \dots, g_K \in L^\infty(Y, \nu)$, the averages $\E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)$ converge for $\nu$-a.e.\ $y \in Y$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(2) follows from Part~(1) and the inductive hypothesis on $A$ upon splitting each $g_i = \E(g_i \mid Z_\infty) + (g_i - \E(g_i \mid Z_\infty))$ and expanding into $2^K$ terms, since $Z_\infty \subseteq A$.

To prove Part~(1), fix $F \in C(K_W)$ with $\|F\|_\infty \le 1$ and write $w_n := F(z_n)$.

\emph{Finite-rank module case.}
Suppose first that every $g_i$ lies in a closed finite-rank $S$-invariant $L^\infty(A)$-submodule $\mathcal{M}_i \subset L^2(Y, \nu)$. Rescale so that $\|g_i\|_\infty \le 1$ and $\E(g_j \mid Z_\infty) = 0$. If any $\mathcal{M}_i = \{0\}$, \eqref{eq:compact-vanish} is immediate. Otherwise let $d_i \ge 1$ and $e_{i, 1}, \dots, e_{i, d_i} \in \mathcal{M}_i$ be the fiberwise orthonormal basis from Lemma~\ref{lem:fiber-basis}(1) satisfying $\sum_{r=1}^{d_i} |e_{i,r}(y)|^2 = d_i$ $\nu$-a.e. By $S$-invariance of $\mathcal{M}_i$,
\begin{equation}\label{eq:module-expand}
g_i(S^{b_i n} y) = \sum_{r=1}^{d_i} v_{i, n, r}(\pi(y))\, e_{i, r}(y) \qquad \nu\text{-a.e.},
\end{equation}
where $v_{i, n}(a) := (\E((g_i \circ S^{b_i n})\overline{e_{i, r}} \mid A)(a))_{r=1}^{d_i} \in \C^{d_i}$ obeys $\|v_{i, n}(a)\|_{\C^{d_i}} \le 1$ and the exact descent identity
\begin{equation}\label{eq:descent-ip}
\langle v_{i, n+h}(a), v_{i, n+k}(a) \rangle_{\C^{d_i}}
= \E\bigl((g_i \circ S^{b_i(n+h)})\overline{(g_i \circ S^{b_i(n+k)})} \mid A\bigr)(a)
= \phi_{i, h-k}\bigl(S^{b_i(n+k)} a\bigr),
\end{equation}
with $\phi_{i, \ell} := \E((g_i \circ S^{b_i \ell})\overline{g_i} \mid A) \in L^\infty(A, \nu_A)$ and $\|\phi_{i, \ell}\|_\infty \le 1$.

In the finite-dimensional Hilbert space $\mathcal{H} := \bigotimes_{i=1}^K \C^{d_i}$ of dimension $d_\otimes := \prod_{i=1}^K d_i$, put $e_i(y) := (e_{i, r}(y))_{r=1}^{d_i} \in \C^{d_i}$ and define $V_n(a) := w_n \bigotimes_{i=1}^K v_{i, n}(a) \in \mathcal{H}$, so $\|V_n(a)\|_{\mathcal{H}} \le 1$. By~\eqref{eq:unitary-norm}, \eqref{eq:module-expand}, and Cauchy--Schwarz, for $\nu$-a.e.\ $y \in Y$ (with $a = \pi(y)$),
\begin{equation}\label{eq:tensor-cs}
\left|\E_{n < N} w_n \prod_{i=1}^K g_i(S^{b_i n} y)\right|
= \left|\Bigl\langle \E_{n < N} V_n(a),\; \bigotimes_{i=1}^K \overline{e_i(y)} \Bigr\rangle_{\mathcal{H}}\right|
\le \sqrt{d_\otimes}\, \bigl\|\E_{n < N} V_n(a)\bigr\|_{\mathcal{H}}.
\end{equation}
Fix an integer $H \ge 1$. For $\nu_A$-a.e.\ $a \in A$, block van der Corput differencing (triangle and Jensen inequalities in $\mathcal{H}$) together with~\eqref{eq:descent-ip} gives
\begin{equation}\label{eq:block-vdc}
\begin{aligned}
\limsup_{N \to \infty} \bigl\|\E_{n < N} V_n(a)\bigr\|_{\mathcal{H}}^2
&\le \limsup_{N \to \infty} \E_{n < N} \left\|\frac{1}{H}\sum_{h=0}^{H-1} V_{n+h}(a)\right\|_{\mathcal{H}}^2 \\
&= \limsup_{N \to \infty} \frac{1}{H^2} \sum_{h, k = 0}^{H-1} \E_{n < N} G_{h,k}(z_n) \prod_{i=1}^K (\phi_{i, h-k} \circ S^{b_i k})(S^{b_i n} a),
\end{aligned}
\end{equation}
where $G_{h, k} := (F \circ U^h)(\overline{F \circ U^k}) \in C(K_W)$ is a continuous test on the same orbit $(K_W, U, z_n)$. By the inductive hypothesis on $A$ for all countably many pairs $(h, k) \in \Z_{\ge 0}^2$, there is a single $\nu_A$-conull set $A' \subseteq A$ on which every limit
\[
L_{h,k}(a) := \lim_{N \to \infty} \E_{n < N} G_{h,k}(z_n) \prod_{i=1}^K (\phi_{i, h-k} \circ S^{b_i k})(S^{b_i n} a)
\]
exists.

We take $\limsup_{N \to \infty}$ in~\eqref{eq:block-vdc} \emph{before} integrating over $A$, obtaining $\limsup_{N \to \infty} \|\E_{n < N} V_n(a)\|_{\mathcal{H}}^2 \le H^{-2} \sum_{h, k = 0}^{H-1} |L_{h,k}(a)|$ on $A'$. Integrate over $(A, \nu_A)$ and apply Cauchy--Schwarz, dominated convergence, Proposition~\ref{prop:l2-unif}(2), and $S$-invariance of $\|\cdot\|_{U^{K+1}}$:
\[
\int_A |L_{h,k}|\, d\nu_A \le \|L_{h,k}\|_{L^2(\nu_A)} \le C_2\, \|\phi_{j, h-k}\|_{U^{K+1}(A, \nu_A, S)}.
\]
Since $Z_K(Y, S) \subseteq Z_\infty(Y, S) \subseteq A$, every $u \in L^\infty(Y, \nu)$ satisfies $\|u - \E(u \mid A)\|_{U^{K+1}(Y, \nu, S)} = 0$ by~\eqref{eq:hk-char}, so $\|\phi_{j, h-k}\|_{U^{K+1}(A, \nu_A, S)} = \|(g_j \circ S^{b_j(h-k)})\overline{g_j}\|_{U^{K+1}(Y, \nu, S)}$. We sum over $0 \le h, k < H$, enlarge $m = b_j(h - k)$ to $|m| \le |b_j| H$, and apply H\"older's inequality with exponent $2^{K+1}$:
\begin{align*}
&\int_A \limsup_{N \to \infty} \bigl\|\E_{n < N} V_n(a)\bigr\|_{\mathcal{H}}^2\, d\nu_A(a) \\
&\qquad \le C_2(2|b_j| + 1) \left(\frac{1}{2|b_j|H + 1} \sum_{m=-|b_j|H}^{|b_j|H} \|(g_j \circ S^m)\overline{g_j}\|_{U^{K+1}(Y, \nu, S)}^{2^{K+1}}\right)^{2^{-(K+1)}}.
\end{align*}
Now let $H \to \infty$. By~\eqref{eq:hk-seminorm}--\eqref{eq:hk-char} and $\E(g_j \mid Z_\infty) = 0$, the integral is bounded by $C_2(2|b_j| + 1)\|g_j\|_{U^{K+2}(Y, \nu, S)}^2 = 0$. Hence $\limsup_N \|\E_{n < N} V_n(a)\|_{\mathcal{H}}^2 = 0$ $\nu_A$-a.e., and~\eqref{eq:tensor-cs} proves~\eqref{eq:compact-vanish}.

\emph{General bounded observables (one variable at a time).}
Induct on the number $r \in \{0, 1, \dots, K\}$ of entries $g_i$ not assumed to lie in finite-rank $S$-invariant $L^\infty(A)$-submodules, keeping $\E(g_j \mid Z_\infty) = 0$. The base case $r = 0$ is proved above. For $r \ge 1$, pick one of these $r$ entries $g_s$; the remaining $K - 1$ entries are fixed, with $B_0 := \|F\|_\infty \prod_{i \ne s} \|g_i\|_\infty$. By Lemma~\ref{lem:fiber-basis}(3), for each $m \ge 1$ choose a finite-rank invariant submodule $\mathcal{N}_m$ and $\tilde{g}_s^{(m)} \in \mathcal{N}_m \cap L^\infty(Y, \nu)$ with $\|g_s - \tilde{g}_s^{(m)}\|_{L^1(\nu)} \le \|g_s - \tilde{g}_s^{(m)}\|_{L^2(\nu)} < 2^{-m}$, requiring also $\E(\tilde{g}_s^{(m)} \mid Z_\infty) = 0$ when $s = j$. By the inductive hypothesis at $r - 1$ and Birkhoff's theorem for $S^{b_s}$ on $|g_s - \tilde{g}_s^{(m)}|$, on a single $\nu$-conull set every $m \ge 1$ satisfies
\[
\limsup_{N \to \infty} \left|\E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)\right|
\le B_0\, \E_\nu\bigl(|g_s - \tilde{g}_s^{(m)}| \mid \mathcal{I}(S^{b_s})\bigr)(y) \longrightarrow 0
\]
as $m \to \infty$ by Beppo Levi's theorem; no uniform $L^\infty$ bound on $\tilde{g}_s^{(m)}$ is needed. The case $r = K$ completes the proof.
\end{proof}

\begin{proposition}[Limit ordinal stage]\label{prop:limit-stage}
Let $\{Y_\alpha\}_{\alpha < \lambda}$ be an increasing family of $S$-invariant factors indexed by a countable limit ordinal $\lambda$ with $Y_\lambda = \bigvee_{\alpha < \lambda} Y_\alpha$. If $\E_{n < N} F(z_n) \prod_{i=1}^K h_i(S^{b_i n} y)$ converges $\nu$-a.e.\ for every $\alpha < \lambda$, $F \in C(K_W)$, and $h_i \in L^\infty(Y_\alpha)$, then the same holds for all $g_i \in L^\infty(Y_\lambda)$.
\end{proposition}

\begin{proof}
Rescale so that $\|F\|_\infty, \|g_i\|_\infty \le 1$. Pick a cofinal sequence $\alpha_1 < \alpha_2 < \dots < \lambda$ and extract a subsequence $(m_r)$ such that $g_i^{(r)} := \E(g_i \mid Y_{\alpha_{m_r}})$ satisfies $\|g_i^{(r)}\|_\infty \le 1$ and $\|g_i - g_i^{(r)}\|_{L^1(\nu)} < 2^{-r}$. Telescoping, Birkhoff's theorem for $S^{b_i}$, and Beppo Levi's theorem yield $\nu$-a.e.\ convergence exactly as in Proposition~\ref{prop:base-zinf}.
\end{proof}

\begin{theorem}[Weighted multilinear convergence on distal systems]\label{thm:distal-conv}
Let $(K_W, U, z_0)$ satisfy Property~(a) of Definition~\ref{def:admissible} on the base progression, let $(Y, \mathcal{C}, \nu, S)$ be an ergodic invertible distal standard system, and let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be distinct nonzero integers. Then for every $F \in C(K_W)$ and all $g_1, \dots, g_K \in L^\infty(Y, \nu)$, the averages $\E_{n < N} F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)$ converge for $\nu$-a.e.\ $y \in Y$.
\end{theorem}

\begin{proof}
Apply transfinite induction along the countable relativized distal tower $\{\widetilde{Y}_\alpha\}_{\alpha \le \eta}$ of Lemma~\ref{lem:rel-tower} from $\widetilde{Y}_0 = Z_\infty(Y, S)$ to $\widetilde{Y}_\eta = Y$. By~\cite[Proposition~4.6]{HK05}, for every intermediate factor $\widetilde{Y}_\alpha$ and every $k \ge 1$,
\[
Z_k(\widetilde{Y}_\alpha, S) = Z_k(Y, S) \cap \widetilde{Y}_\alpha \subseteq \widetilde{Y}_0,
\]
so $Z_\infty(\widetilde{Y}_{\alpha+1}, S) \subseteq \widetilde{Y}_\alpha$ at every successor ordinal. Proposition~\ref{prop:base-zinf} establishes the base case $\alpha = 0$, Proposition~\ref{prop:compact-step}(2) handles every successor ordinal, and Proposition~\ref{prop:limit-stage} handles every limit ordinal.
\end{proof}

\begin{corollary}[Universal target characteristic factor $Z_K(S)$]\label{cor:target-zk}
Let $(Y, \mathcal{C}, \nu, S)$ be any (not necessarily distal or ergodic) invertible standard probability-preserving system, let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be distinct nonzero integers, let $(w_n)_{n \ge 0} \subset \C$ be any bounded scalar sequence, and let $g_1, \dots, g_K \in L^\infty(Y, \nu)$. Whenever $\E_{n < N} w_n \prod_{i=1}^K g_i(S^{b_i n} y)$ converges $\nu$-a.e.\ and $\E_\nu(g_j \mid Z_K(Y, S)) = 0$ for some $j$, the limit equals $0$ for $\nu$-a.e.\ $y \in Y$.
\end{corollary}

\begin{proof}
Rescale to $\sup_n |w_n| \le 1$ and $\|g_i\|_\infty \le 1$, and write $L$ for the $\nu$-a.e.\ limit. By dominated convergence, Proposition~\ref{prop:l2-unif}(2), and~\eqref{eq:hk-char},
\[
\|L\|_{L^2(\nu)} = \lim_{N \to \infty} \left\|\E_{n < N} w_n \prod_{i=1}^K (g_i \circ S^{b_i n})\right\|_{L^2(\nu)}
\le C_2\, \|g_j\|_{U^{K+1}(S)} = 0. \qedhere
\]
\end{proof}

\section{The transfer theorem and closure under arbitrary finite chains}\label{sec:transfer-closure}

\subsection{The transfer theorem}\label{subsec:transfer}

Theorem~\ref{thm:distal-red}, Theorem~\ref{thm:distal-conv}, and Corollary~\ref{cor:target-zk} together give our general transfer theorem from any admissible source orbit to any target system.

\begin{theorem}[Transfer theorem]\label{thm:transfer}
Let $z_n$ be an admissible orbit in the sense of Definition~\ref{def:admissible}. For every progression of $z_n$ (written again as $z_n$), every $F \in C(K_W)$, every invertible standard probability-preserving system $(Y, \mathcal{C}, \nu, S)$ (not necessarily ergodic), every tuple of distinct nonzero integers $b_1, \dots, b_K$, and all $g_1, \dots, g_K \in L^\infty(Y, \nu)$, the averages of
\begin{equation}\label{eq:transfer-seq}
a_n(y) := F(z_n) \prod_{i=1}^K g_i(S^{b_i n} y)
\end{equation}
converge for $\nu$-a.e.\ $y \in Y$. If $\E_\nu(g_j \mid Z_K(Y, S)) = 0$ for some $j$, then the limit equals $0$ for $\nu$-a.e.\ $y \in Y$.
\end{theorem}

\begin{proof}
By linearity (since conditional expectations onto $D(S)$ and $Z_K(S)$ commute with real and imaginary parts), we may assume that $F$ and $g_1, \dots, g_K$ are real-valued. Suppose first that $(Y, \nu, S)$ is ergodic, and let $D(S)$ be its maximal distal factor (Lemma~\ref{lem:fz-dichotomy}). Split each observable as
\[
g_i = \E_\nu(g_i \mid D(S)) + \bigl(g_i - \E_\nu(g_i \mid D(S))\bigr)
\]
and expand the product into $2^K$ terms. Every term carrying a factor centered over $D(S)$ converges to $0$ $\nu$-a.e.\ by Theorem~\ref{thm:distal-red}. The remaining $D(S)$-measurable term converges $\nu$-a.e.\ by Theorem~\ref{thm:distal-conv}.

For a general (possibly non-ergodic) standard system $(Y, \nu, S)$, the set of points $y \in Y$ at which $\E_{n < N} a_n(y)$ is Cauchy is Borel and has full measure on $\nu$-almost every ergodic component, hence $\nu$-measure $1$. The vanishing claim follows in both cases from Corollary~\ref{cor:target-zk}.
\end{proof}

Together with \S\ref{sec:source-machinery}, Theorem~\ref{thm:transfer} already establishes the bounded ergodic two-system case of Theorem~\ref{thm:two-sys}. To prove the iterated multi-stage Theorem~\ref{thm:iterated} (with non-ergodic stages and simultaneous nilsequence convergence), we next show that appending a new system and block preserves admissibility on a Borel conull set.

\subsection{Simultaneous nilsequence testing at the new point}\label{subsec:sim-nil}

Write $\mathfrak{C}$ acting on scalars for complex conjugation, and put $Z_\infty(S) := \bigvee_{r \ge 1} Z_r(S)$.

\begin{lemma}[Simultaneous nilsequence convergence for a transferred block]\label{lem:sim-nil}
Under the hypotheses of Theorem~\ref{thm:transfer}, there exists a Borel set $Y' \subset Y$ with $\nu(Y') = 1$ such that for every $y \in Y'$ and every nilsequence $(u_n)_{n \in \Z}$, the averages $\E_{n < N} a_n(y) u_n$ converge as $N \to \infty$. If $\E_\nu(g_j \mid Z_\infty(S)) = 0$ for some $j$, then all these limits vanish on $Y'$.
\end{lemma}

\begin{proof}
Rescale so that $\|F\|_\infty, \|g_i\|_\infty \le 1$. Assume first that $\E_\nu(g_j \mid Z_\infty(S)) = 0$. For any finite set of integer shifts, every product of translates of $a_n(y)$ and their conjugates has the form $\widetilde{F}(z_n) \prod_{i=1}^K \widetilde{g}_i(S^{b_i n} y)$ with $\widetilde{F} \in C(K_W)$ (since $U$ is a homeomorphism) and $\widetilde{g}_i \in L^\infty(Y, \nu)$. We apply Theorem~\ref{thm:transfer} to the countable family of all such finite products. This yields a Borel conull set $Y_0 \subset Y$ on which $a(y) = (a_n(y))_{n \in \Z}$ admits a shift-invariant empirical probability measure $\theta_y$ on the compact shift space $\D^{\Z}$, where $\D = \{z \in \C : |z| \le 1\}$, $\sigma$ is the left shift, and $f(\omega) = \omega_0$. For every integer $l \ge 2$ and every $h = (h_1, \dots, h_l) \in \Z^l$, the correlation limit
\[
c_h(y) := \lim_{N \to \infty} \E_{n < N} \prod_{\omega \in \{0, 1\}^l} \mathfrak{C}^{|\omega|} a_{n + \omega \cdot h}(y)
= \int_{\D^{\Z}} \prod_{\omega \in \{0, 1\}^l} \mathfrak{C}^{|\omega|} (f \circ \sigma^{\omega \cdot h})\, d\theta_y
\]
exists on $Y_0$, with $|\omega| = \omega_1 + \dots + \omega_l$.

This verifies property $\mathrm{P}(l)$ of~\cite[Definition~2.1]{HK09} along the interval sequence $\mathcal{I} = ([0, N))_{N \ge 1}$; here $\mathcal{I}$ denotes this sequence in $\|\cdot\|_{\mathcal{I}, l}$ as in~\cite{HK09}, while $\mathcal{I}(S^{b_i})$ denotes the invariant $\sigma$-algebra. Set $G_{j, h} := \prod_{\omega \in \{0, 1\}^l} \mathfrak{C}^{|\omega|}(g_j \circ S^{b_j \omega \cdot h})$. By Cauchy--Schwarz, dominated convergence, and Proposition~\ref{prop:l2-unif}(2),
\begin{equation}\label{eq:ch-bound}
\int_Y |c_h(y)|\, d\nu(y) \le C_2\, \|G_{j, h}\|_{U^{K+1}(S)},
\end{equation}
with $C_2$ independent of $h$. By~\cite[Definition~2.3 and proof of Proposition~2.2, \S 2.2.2 and (10)--(11)]{HK09} and~\cite[\S 2.2, (5)--(9)]{CFH11}, both the joint Ces\`aro limit over $[0, H)^l$ defining $\|a(y)\|_{\mathcal{I}, l}^{2^l}$ and the iterated Ces\`aro limit below equal the non-ergodic uniformity seminorm $\|f\|_{U^l(\theta_y, \sigma)}^{2^l}$ on $(\D^{\Z}, \theta_y, \sigma)$:
\begin{equation}\label{eq:local-ul}
\|a(y)\|_{\mathcal{I}, l}^{2^l} = \|f\|_{U^l(\theta_y, \sigma)}^{2^l}
= \lim_{H_l \to \infty} \E_{h_l < H_l} \cdots \lim_{H_1 \to \infty} \E_{h_1 < H_1} c_{(h_1, \dots, h_l)}(y).
\end{equation}
The successive Ces\`aro limits are evaluated via the mean ergodic theorem and the recursion~\cite[(5)--(6)]{CFH11} on $(\D^{\Z}, \theta_y, \sigma)$, with no ergodicity assumption on $\theta_y$.

We integrate~\eqref{eq:local-ul} over $Y$ by bounded convergence at each limit and insert~\eqref{eq:ch-bound}:
\[
\int_Y \|a(y)\|_{\mathcal{I}, l}^{2^l}\, d\nu(y)
\le C_2 \limsup_{H_l \to \infty} \E_{h_l < H_l} \cdots \limsup_{H_1 \to \infty} \E_{h_1 < H_1} \|G_{j, (h_1, \dots, h_l)}\|_{U^{K+1}(S)}.
\]
Apply H\"older's inequality with exponent $2^{K+1}$ to each finite average, and enlarge each range $0 \le h_r < H_r$ (with dilation step $b_j$) to $[-|b_j| H_r, |b_j| H_r]$ at cost $2|b_j| + 1$ per coordinate. The right-hand side is bounded by $C_2 (2|b_j| + 1)^{l 2^{-(K+1)}}$ times the $2^{-(K+1)}$-th power of
\[
\limsup_{H_l \to \infty} \E_{|m_l| \le |b_j|H_l} \cdots \limsup_{H_1 \to \infty} \E_{|m_1| \le |b_j|H_1} \left\|\prod_{\omega \in \{0, 1\}^l} \mathfrak{C}^{|\omega|}(g_j \circ S^{\omega \cdot m})\right\|_{U^{K+1}(S)}^{2^{K+1}}.
\]
By $l$ applications of the seminorm recursion~\eqref{eq:hk-seminorm}, this iterated limit equals $\|g_j\|_{U^{K+1+l}(S)}^{2^{K+1+l}} = 0$, because $g_j \perp Z_\infty(S)$. Thus $\|a(y)\|_{\mathcal{I}, l} = 0$ for $\nu$-a.e.\ $y$ across all $l \ge 2$. By~\cite[Corollary~2.14]{HK09}, on this Borel conull set the averages $\E_{n < N} a_n(y) u_n$ tend to $0$ for every nilsequence $(u_n)$.

For general bounded $g_1, \dots, g_K$, split each $g_i = \E_\nu(g_i \mid Z_\infty(S)) + (g_i - \E_\nu(g_i \mid Z_\infty(S)))$ and expand. Every term carrying an orthogonal factor vanishes against every nilsequence by the first part. In the remaining term, every $g_i \in L^\infty(Z_\infty(S))$. Split each complex $g_i$ into real and imaginary parts, apply martingale convergence and the real-valued non-ergodic nilsequence approximation theorem~\cite[Proposition~3.1 and Corollary~3.7]{CFH11} (using $S^{-1}$ for negative $b_i$, since $Z_k(S^{-1}) = Z_k(S)$ by symmetric recursion), recombine real and imaginary parts, and project continuously onto $\D$. Continuous projection onto $\D$ preserves nilsequences by uniform Weierstrass approximation in $z, \bar{z}$ on bounded discs and does not increase $|g_i - \psi_{i,r}|$. For each $r \ge 1$, this yields $\psi_{i, r} \in L^\infty(Y, \nu)$ with $\|\psi_{i, r}\|_\infty \le 1$ and $\|g_i - \psi_{i, r}\|_{L^1(\nu)} < 2^{-r}$ such that $(\psi_{i, r}(S^{b_i n} y))_{n \ge 1}$ is a one-sided nilsequence on $\N$ for $\nu$-a.e.\ $y$.

Approximate $(\psi_{i, r}(S^{b_i n} y))_{n \ge 1}$ uniformly on $\N$ by basic nilsequences, each extending by its two-sided formula to $\Z$, while the $n = 0$ term changes the average by $O(1/N)$. Multiplying by any nilsequence $(u_n)$ and invoking Property~(a) of the old orbit shows that $\E_{n < N} F(z_n) u_n \prod_{i=1}^K \psi_{i, r}(S^{b_i n} y)$ converges for every nilsequence $(u_n)$. On a single Borel conull set of $y$, Birkhoff's theorem for $S^{b_i}$ bounds the limiting error by $\sup_n |u_n| \sum_{i=1}^K \E_\nu(|g_i - \psi_{i, r}| \mid \mathcal{I}(S^{b_i}))(y) \to 0$ as $r \to \infty$. That proves convergence for every nilsequence at once.
\end{proof}

\subsection{Empirical law and conditional fiber structure of the appended orbit}\label{subsec:closure-ac}

Let $Y$ be a compact metric space with a homeomorphism $S : Y \to Y$ and a (possibly non-ergodic) $S$-invariant Borel probability measure $\nu$, and let $b_1, \dots, b_K \in \Z \setminus \{0\}$ be distinct nonzero integers. Given an admissible orbit $z_n$ on $(K_W, U)$, form the appended orbit on $K_W \times Y^K$:
\begin{equation}\label{eq:appended-orbit}
z'_n(y) := \bigl(z_n,\, (S^{b_i n} y)_{1 \le i \le K}\bigr).
\end{equation}
Along a progression $n \mapsto dn + t$ ($d \ge 1$, $t \in \Z$), $z'_{dn+t}(y)$ pairs the old progression $z_{dn+t}$ with the new coordinates $S^{c_i n + s_i} y$, where $c_i := d b_i$ and $s_i := t b_i$.

\begin{lemma}[Closure of properties (a) and (c)]\label{lem:closure-ac}
For $\nu$-a.e.\ $y \in Y$ (on a Borel conull set), the appended orbit~\eqref{eq:appended-orbit} satisfies properties~(a) and~(c) of Definition~\ref{def:admissible} along every progression $dn + t$.
\end{lemma}

\begin{proof}
Fix a progression $dn + t$, write $z_n, U, m_W$ for the old orbit on this progression, and absorb the offsets $s_i = t b_i$ into the continuous test functions. We apply Lemma~\ref{lem:sim-nil} to a countable uniformly dense family of finite sums of continuous product tests. By uniform approximation, property~(a) holds for all continuous tests on $K_W \times Y^K$, giving an empirical probability measure $\rho_y$ on $K_W \times Y^K$ whose $K_W$-marginal is $m_W$. By Birkhoff's theorem on a countable dense subset of $C(Y)$, for $\nu$-a.e.\ $y$ the $i$-th new marginal of $\rho_y$ is the ergodic component $\nu_{i, y}$ of $S^{c_i}$ containing $S^{s_i} y$.

\emph{Global non-ergodic maximal distal factor.}
We construct a global maximal distal factor $\pi : (Y, \nu, S) \to (D, \nu_D, S_D)$ starting from $Y_0 := \mathcal{I}(S)$ by transfinite adjunction of finite-rank $S$-invariant submodules over $A \supseteq \mathcal{I}(S)$ (compare~\cite[\S 2.3]{GHWXZ26}, \cite{Fur77,Zim76}). Suppose $Y \to A$ is not relatively weakly mixing. Pick an $(S \times S)$-invariant $H_0 \in L^2(\nu \otimes_A \nu) \setminus L^2(A)$ and set $H := H_0 - \E(H_0 \mid A) \ne 0$. Since $\E(H \mid A) = 0$, both one-variable fiber marginals $\int H(y, y')\, d\nu_{\pi_A(y)}(y')$ and $\int H(y', y)\, d\nu_{\pi_A(y)}(y')$ are $S$-invariant, hence $\mathcal{I}(S) \subseteq A$-measurable, and therefore equal their own $A$-conditional expectation $0$. Thus the fiberwise Hilbert--Schmidt operator $(K_a f)(y) := \int H(y, y') f(y')\, d\nu_a(y')$ satisfies $K_a(1) = K_a^*(1) = 0$ and intertwines $S$ via $U_a K_{Sa} U_a^{-1} = K_a$.

Its nonnegative self-adjoint square $T_a := K_a^* K_a$ has $S$-invariant trace $\tr(T_a) \in L^1(A)$ not identically zero. On $\{\tr(T_a) \le M_0\}$, choosing continuous $\phi_n \downarrow \1_{[\delta, M_0]}$ vanishing near $0$ and approximating $\phi_n(t)/t$ uniformly by polynomials expresses $\rank(\1_{[\delta, \infty)}(T_a)) = \lim_{n \to \infty} \tr(\phi_n(T_a))$ as a measurable limit of polynomial combinations of $\tr(T_a^k)$ ($k \ge 1$). Choose a positive integer $M_0$ and a positive rational $\delta > 0$ so that the $S$-invariant set
\[
E_0 := \bigl\{a \in A : 0 < \tr(T_a) \le M_0 \text{ and } \rank\bigl(\1_{[\delta, \infty)}(T_a)\bigr) \ge 1\bigr\}
\]
has positive measure, and pass to a positive-measure $S$-invariant subset $E \subseteq E_0$ on which $d := \rank(\1_{[\delta, \infty)}(T_a)) \ge 1$ is constant. On $E$, the spectrum of $T_a$ lies in $[0, M_0]$. Approximate $\1_{[\delta, \infty)}$ on $[0, M_0]$ by bounded continuous functions vanishing at $0$ and equal to $1$ at $\delta$, and approximate those uniformly by real polynomials $q_n$ with $q_n(0) = 0$. The resulting strong operator limits $q_n(T_a) \to P_a := \1_{[\delta, \infty)}(T_a)$ ($a \in E$, extended by $0$ off $E$) give measurable equivariant rank-$d$ spectral projections, orthogonal to $L^2(A)$, with $L^2(Y, \nu)$ convergence by dominated convergence.

Fiberwise Gram--Schmidt on $E$ applied to a countable $L^2$-dense family (extended by $0$ off $E$, as in Lemma~\ref{lem:fiber-basis}) produces measurable functions $e_1, \dots, e_d \in L^2(Y, \nu) \ominus L^2(A)$ with $\E(e_p \overline{e_q} \mid A) = \delta_{p, q} \1_E$. Since transition matrices under $S$ are unitary on $E$, the submodule is also $S^{-1}$-invariant. The squared length $\Phi(y) := \sum_{r=1}^d |e_r(y)|^2$ is $S$-invariant, hence $\mathcal{I}(S)$-measurable and equal to its $A$-conditional expectation $d \cdot \1_E(a)$, so $\|e_r\|_\infty \le \sqrt{d}$ uniformly without ergodicity. Any $S$-invariant $L^\infty(A)$-submodule of finite-a.e.\ fiber rank $d(a)$ decomposes along $E_k = \{d(a) = k\} \in \mathcal{I}(S) \subseteq A$. As in Lemma~\ref{lem:fz-dichotomy}, bounded elements of bounded-rank $S$-invariant $L^\infty(A)$-submodules form a unital $S$-invariant $^*$-subalgebra generating a compact extension $A' \supsetneq A$. By separability of $L^2(Y, \nu)$, this transfinite tower stabilizes at a countable ordinal $\eta$, giving $D = Y_\eta$ with $Y \to D$ relatively weakly mixing and fiber disintegration $\nu = \int_D \nu_v\, d\nu_D(v)$.

\emph{Restriction to ergodic components of $S^c$.}
For any nonzero integer $c$, relative weak mixing implies $\mathcal{I}(S^c) \subseteq D$. Disintegrating over $\mathcal{I}(S^c)$, on almost every ergodic component of $S^c$:
\begin{enumerate}
\item successive conditioning preserves the fiber laws $\nu_v$;
\item adjoining $\mathcal{I}(S^c)$ at each level of $\{Y_\alpha\}_{\alpha \le \eta}$ and restricting to the component yields a countable distal tower on the component (density of restricted finite-rank modules at successor and limit stages follows by restricting summable $L^2$ approximations on a countable generating algebra);
\item relative weak mixing over the restricted distal base persists on almost every component: testing~\cite[(2.4)]{GHWXZ26} for $S^c$ on a countable bounded generating algebra with the first factor centered over $D$, the limiting component energy exists a.e.\ by the mean ergodic theorem on the relative square, is nonnegative, and integrates to the vanishing global energy, hence vanishes a.e.
\end{enumerate}
When $c = 1$, relative disjointness~\cite[(2.6)]{GHWXZ26} identifies the restricted base on almost every ergodic component of $S$ with its maximal distal factor. This confirms the marginal structure of property~(c) for every new coordinate.

\emph{Conditional product fiber law.}
Given continuous $F \in C(K_W)$ and bounded $h_i \in L^\infty(Y, \nu)$, write $h_i^D := \E_\nu(h_i \mid D)$ and split $h_i = h_i^D + (h_i - h_i^D)$. Shifting by $S^{s_i}$ preserves global centering over $D$ and hence preserves centering over the restricted maximal distal factor on almost every ergodic component of $S$. By Theorem~\ref{thm:distal-red} on almost every ergodic component of $S$, we get $\E_{n < N} F(z_n) \prod_{i=1}^K \tilde{h}_i(S^{c_i n} y) \to 0$ $\nu$-a.e.\ whenever at least one factor $\tilde{h}_i$ is centered over $D$. For continuous $h_i$ and $\nu$-a.e.\ $y$,
\begin{equation}\label{eq:rho-distal}
\int F(w) \prod_{i=1}^K h_i(\xi_i)\, d\rho_y(w, \xi)
= \int F(w) \prod_{i=1}^K h_i^D(\xi_i)\, d\rho_y(w, \xi).
\end{equation}
Here $h_i^D$ is evaluated under $\rho_y$ via summable $L^1(\nu)$ continuous approximations controlled by Birkhoff on each marginal, extending~\eqref{eq:rho-distal} to any fixed countable family of bounded measurable tests.

We test~\eqref{eq:rho-distal} on a countable generating algebra on each new coordinate multiplied by countable generating base tests and a countable uniformly dense family in $C(K_W)$. By the monotone class theorem, under $\rho_y$, given $w$ and all new distal bases, the new coordinates have product fiber law $\bigotimes_{i=1}^K \nu_{\pi(\xi_i)}$. Given all old and new distal bases, $w$ retains its conditional product fiber law $\kappa_W(D_W)$ by relative disjointness~\cite[(2.6)]{GHWXZ26}. Successive conditioning gives property~(c), and intersecting over all countably many progressions $(d, t)$ yields a Borel conull set.
\end{proof}

\subsection{Commuting-action change of direction and closure of property (b)}\label{subsec:closure-b}

\begin{figure}[t!]
\centering
\definecolor{safeGreenFill}{RGB}{224,244,230}
\definecolor{safeGreenStroke}{RGB}{14,108,54}
\definecolor{poleRed}{RGB}{186,38,38}
\definecolor{curveBlue}{RGB}{28,84,152}
\definecolor{curveTeal}{RGB}{14,118,110}
\definecolor{curveDark}{RGB}{44,50,58}

\begin{tikzpicture}[font=\footnotesize, x=0.92cm, y=4.20cm]

  \fill[safeGreenFill!75] (6.65, 0) rectangle (13.3, 1.08);
  \draw[safeGreenStroke, line width=0.8pt, dashed] (6.65, 0) -- (6.65, 1.08);
  \node[safeGreenStroke, anchor=north east, align=right, font=\scriptsize\bfseries] at (13.15, 0.56)
    {Safe regime ($p \ge 7$):\\[-1pt]all $7$ speeds strictly distinct};

  \foreach \yy/\lbl in {0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8, 1.0/1.0} {
    \draw[black!12, line width=0.45pt] (1.0, \yy) -- (13.3, \yy);
    \draw[black, line width=0.5pt] (1.0, \yy) -- (0.86, \yy) node[left, inner sep=2.5pt, font=\scriptsize] {$\lbl$};
  }
  \foreach \pp in {1,...,13} {
    \draw[black!10, line width=0.4pt] (\pp, 0) -- (\pp, 1.08);
    \draw[black, line width=0.5pt] (\pp, 0) -- (\pp, -0.025) node[below, inner sep=2.5pt, font=\scriptsize] {$\pp$};
  }

  \draw[black, line width=0.75pt] (1.0, 0) rectangle (13.3, 1.08);
  \node[rotate=90, anchor=center, font=\scriptsize\bfseries] at (0.05, 0.54) {Rational $R$-speed (integer $R$-speed $/ L$)};
  \node[anchor=center, font=\scriptsize\bfseries] at (7.15, -0.15) {Direction parameter $p$ in $R = \Phi_D^p \Phi_V$ (illustrated for $K = 3$, speeds $c = (1, 2, 3)$)};

  \foreach \pp in {1, 2, 3, 6} {
    \draw[poleRed!70, line width=0.65pt, dotted] (\pp, 0) -- (\pp, 1.08);
  }

  \draw[curveDark, line width=1.25pt] (1.0, 1.0) -- (13.3, 1.0);
  \node[curveDark, anchor=west, font=\scriptsize\bfseries] at (13.45, 1.00) {$1$ ($w$)};

  \draw[curveBlue, line width=1.15pt, domain=1.0:13.3, samples=80] plot (\x, {1.0/\x});
  \draw[curveBlue, line width=1.15pt, domain=1.86:13.3, samples=80] plot (\x, {2.0/\x});
  \draw[curveBlue, line width=1.15pt, domain=2.78:13.3, samples=80] plot (\x, {3.0/\x});

  \draw[curveTeal, line width=1.10pt, dashed, domain=1.0:13.3, samples=80] plot (\x, {1.0/(\x+1.0)});
  \draw[curveTeal, line width=1.10pt, dashed, domain=1.0:13.3, samples=80] plot (\x, {2.0/(\x+2.0)});
  \draw[curveTeal, line width=1.10pt, dashed, domain=1.0:13.3, samples=80] plot (\x, {3.0/(\x+3.0)});

  \filldraw[fill=white, draw=poleRed, line width=1.0pt] (1.0, 1.0) circle (2.6pt);
  \filldraw[fill=white, draw=poleRed, line width=1.0pt] (2.0, 1.0) circle (2.6pt);
  \filldraw[fill=white, draw=poleRed, line width=1.0pt] (2.0, 0.5) circle (2.6pt);
  \filldraw[fill=white, draw=poleRed, line width=1.0pt] (3.0, 1.0) circle (2.6pt);
  \filldraw[fill=white, draw=poleRed, line width=1.0pt] (6.0, 0.3333) circle (2.6pt);

  \draw[poleRed, line width=0.75pt, -{Latex[length=4.5pt,width=3.5pt]}]
    (4.65, 0.16) -- (5.84, 0.31);
  \node[poleRed, fill=white, draw=poleRed!60, rounded corners=1.5pt, inner sep=2.5pt,
        anchor=north east, align=center, font=\scriptsize] at (4.62, 0.19)
    {Last collision $p = 6$\\[-1pt]($2/6 = 3/9 = 1/3$)};

  \draw[curveBlue!70, line width=0.5pt] (13.30, 0.226) -- (13.52, 0.370);
  \node[curveBlue, anchor=west, font=\scriptsize] at (13.54, 0.370) {$3/p$};

  \draw[curveTeal!70, line width=0.5pt] (13.30, 0.184) -- (13.52, 0.295);
  \node[curveTeal, anchor=west, font=\scriptsize] at (13.54, 0.295) {$3/(p{+}3)$};

  \draw[curveBlue!70, line width=0.5pt] (13.30, 0.150) -- (13.52, 0.220);
  \node[curveBlue, anchor=west, font=\scriptsize] at (13.54, 0.220) {$2/p$};

  \draw[curveTeal!70, line width=0.5pt] (13.30, 0.131) -- (13.52, 0.145);
  \node[curveTeal, anchor=west, font=\scriptsize] at (13.54, 0.145) {$2/(p{+}2)$};

  \draw[curveBlue!70, line width=0.5pt] (13.30, 0.075) -- (13.52, 0.070);
  \node[curveBlue, anchor=west, font=\scriptsize] at (13.54, 0.070) {$1/p$};

  \draw[curveTeal!70, line width=0.5pt] (13.30, 0.070) -- (13.52, -0.005);
  \node[curveTeal, anchor=west, font=\scriptsize] at (13.54, -0.005) {$1/(p{+}1)$};

  \node[draw=black!45, fill=white, rounded corners=2pt, inner sep=3.2pt,
        anchor=north east, font=\scriptsize] at (13.18, 0.98) {%
    \begin{tabular}{@{}cl@{}}
      \tikz[baseline=-2.5pt]\draw[curveDark, line width=1.2pt] (0,0)--(0.42,0); & $w$-slot ($1$) \\
      \tikz[baseline=-2.5pt]\draw[curveBlue, line width=1.15pt] (0,0)--(0.42,0); & $y$-slots ($c_i/p$) \\
      \tikz[baseline=-2.5pt]\draw[curveTeal, line width=1.1pt, dashed] (0,0)--(0.42,0); & $\xi_i$-slots ($c_i/(p{+}c_i)$) \\
      \tikz[baseline=-2.5pt]\filldraw[fill=white, draw=poleRed, line width=0.95pt] (0.21,0) circle (2.2pt); & Integer collision \\
    \end{tabular}%
  };
\end{tikzpicture}

\caption{Rational speed separation under the commuting-action change of direction $R = \Phi_D^p \Phi_V$ in Lemma~\ref{lem:closure-b} for $K = 3$ and $c = (1, 2, 3)$. The $2K + 1 = 7$ rational $R$-speeds in~\eqref{eq:rat-speeds} collide only at finitely many parameters (at integers $p \in \{1, 2, 3, 6\}$, with the last cross-collision $2/p = 3/(p+3)$ at $p = 6$). For every integer $p \ge 7$ (shaded green), all $7$ speeds are strictly separated and nonzero, enabling Theorem~\ref{thm:transfer} to run on $(\lambda, R)$ with the old admissible orbit.}
\label{fig:speed-sep}
\end{figure}

\begin{lemma}[Closure of property (b)]\label{lem:closure-b}
For $\nu$-a.e.\ $y \in Y$ (on a Borel conull set), the appended orbit~\eqref{eq:appended-orbit} satisfies property~(b) of Definition~\ref{def:admissible} along every progression $dn + t$.
\end{lemma}

\begin{proof}
Fix a progression $dn + t$, adopt the notation of Lemma~\ref{lem:closure-ac} with offsets absorbed, and use uniform density of finite sums of continuous product tests to reduce to a single real product test
\begin{equation}\label{eq:prod-test}
a_n(y) := F(z_n) \prod_{i=1}^K g_i(S^{c_i n} y)
\end{equation}
with $\|F\|_\infty, \|g_i\|_\infty \le 1$. Split each $g_i = \E_\nu(g_i \mid Z_\infty(S)) + (g_i - \E_\nu(g_i \mid Z_\infty(S)))$ and expand into $2^K$ products.

\emph{Structured term (all $g_i \in L^\infty(Z_\infty(S))$).}
By martingale convergence and~\cite[Proposition~3.1]{CFH11}, followed by continuous truncation onto $[-1, 1]$ (which preserves nilsequences and never increases $|g_i - \psi_{i, r}|$), approximate each $g_i$ in $L^1(\nu)$ with summable errors $2^{-r}$ by uniformly bounded functions whose samples along $S^{c_i}$ are nilsequences on $\N$ for $\nu$-a.e.\ $y$. Given any future probability-preserving system $(Y', \nu', S')$ and bounded test $G$, code $G$ into a compact metric one-sided shift $Y'_+$ and lift to its stationary two-sided invertible natural extension $\widehat{Y}'$. Apply Lemma~\ref{lem:sim-nil} to $\widehat{Y}'$ as a single new term ($K' = 1$, speed $1$) with old weight $F(z_n)$.

Forward averages for $n \ge 0$ depend only on $\pi_+(\widehat{y}')$. We descend from $\widehat{Y}'$ to $Y'_+$ via a regular conditional probability kernel (as in \S\ref{subsec:general-reductions}) and pull back to $Y'$. This yields a measurable $\nu'$-conull set of $y' \in Y'$ on which $\E_{n < N} F(z_n) G((S')^n y') u_n$ converges for every nilsequence $(u_n)$, including every nilsequence approximant at $y$. The Birkhoff approximation errors at $y$ (multiplied by $\|G\|_\infty$) vanish independently of the future system, proving universal ordinary return times for the structured term.

\emph{Orthogonal term (some $g_j \perp Z_\infty(S)$).}
Rescale each factor after expansion so that all moduli are at most $1$. Enlarge the compact metric model of $Y$ to a model $\widetilde{Y}$ by adjoining the two-sided shift coordinates of the countably many bounded projections and residuals from our countable algebra, equipped with the pushforward probability. This measure-theoretic isomorphism preserves all uniformity seminorms and makes every tested $g_i$ continuous on $\widetilde{Y}$ while leaving the retained orbit~\eqref{eq:appended-orbit} unchanged. Pulling back the resulting Borel conull set along $Y \hookrightarrow \widetilde{Y}$ recovers a Borel $\nu$-conull set in $Y$ with identical sequences $a_n(y)$.

By Theorem~\ref{thm:transfer} and separability, for $\nu$-a.e.\ $y$ the empirical measure $\rho_y$ of $(z_h, (S^{c_i h} y)_{i=1}^K)$ exists on $K_W \times Y^K$, and $y \mapsto \rho_y$ is Borel measurable. Form the integrated probability measure $d\lambda(y, w, \xi) := d\nu(y)\, d\rho_y(w, \xi)$ on $Y \times K_W \times Y^K$, and define two invertible commuting transformations
\begin{equation}\label{eq:comm-actions}
\Phi_D(y, w, \xi) := \bigl(Sy, w, (S\xi_i)_{i=1}^K\bigr), \qquad
\Phi_V(y, w, \xi) := \bigl(y, Uw, (S^{c_i}\xi_i)_{i=1}^K\bigr).
\end{equation}
Both preserve $\lambda$: $\Phi_D$-invariance follows from replacing $y$ by $Sy$ in the defining empirical integrals at each fixed $h$ via $S$-invariance of $\nu$, and $\Phi_V$-invariance follows from shifting $h \mapsto h + 1$.

We claim that for $\lambda$-almost every $(y, w, \xi)$,
\begin{equation}\label{eq:self-corr-zero}
\E_{n < N} F(z_n) F(U^n w) \prod_{i=1}^K g_i(S^{c_i n} y)\, g_i(S^{c_i n} \xi_i) \longrightarrow 0.
\end{equation}
Choose an integer $p > 0$ large enough that $p + c_i \ne 0$ for every $i$ and the $2K + 1$ rational numbers
\begin{equation}\label{eq:rat-speeds}
1, \qquad \frac{c_i}{p} \quad (1 \le i \le K), \qquad \frac{c_i}{p + c_i} \quad (1 \le i \le K)
\end{equation}
are nonzero and pairwise distinct (Figure~\ref{fig:speed-sep}). Indeed, $c_i / p = 1$ excludes only $p = c_i$, and any cross-coincidence $c_i / p = c_l / (p + c_l)$ solves $(c_i - c_l)p = -c_i c_l$, excluding only finitely many integers $p$. Let $L \ge 1$ be a common positive denominator of~\eqref{eq:rat-speeds}, and define the single $\lambda$-preserving map
\[
R := \Phi_D^p \Phi_V,
\]
which acts as $S^p$ on $y$, $U$ on $w$, and $S^{p + c_i}$ on $\xi_i$.

Split $n = Lm + t$ ($0 \le t < L$). Inside~\eqref{eq:self-corr-zero}, the factors become $F(U^t w)$ at $R$-speed $L$, $g_i(S^{c_i t} y)$ at $R$-speed $L c_i / p$, and $g_i(S^{c_i t} \xi_i)$ at $R$-speed $L c_i / (p + c_i)$, multiplied by the old deterministic progression $F(z_{Lm + t})$. All $2K + 1$ integer $R$-speeds are distinct and nonzero, so Theorem~\ref{thm:transfer} applies to the target $(\lambda, R)$ driven by the old admissible orbit. Since $g_j \perp Z_\infty(S)$,~\cite[\S 2.2, (13)]{CFH11} and $S$-invariance give $\|g_j \circ S^{c_j t}\|_{U^r(Y, \nu, S^p)} = 0$ for every $r \ge 2$, in particular $r = 2K + 2$. Because $(y, w, \xi) \mapsto y$ is a factor map from $(\lambda, R)$ onto $(Y, \nu, S^p)$, pullback preserves all uniformity seminorms. The distinguished observable at $R$-speed $L c_j / p$ is therefore orthogonal to $Z_{2K+1}(\lambda, R)$, and Theorem~\ref{thm:transfer} sends every residue class $0 \le t < L$ to $0$ $\lambda$-a.e. This proves~\eqref{eq:self-corr-zero}.

Disintegration of~\eqref{eq:self-corr-zero} over $y$ yields a Borel $\nu$-conull set of $y$ on which $\E_{n < N} a_n(y) \phi(A^n e) \to 0$ for $\rho_y$-a.e.\ $e = (w, \xi)$. Here $A := U \times \prod_i S^{c_i}$ and $\phi(w, \xi) := F(w) \prod_i g_i(\xi_i)$ satisfy $a_n(y) = \phi(A^n e_y)$, with $e_y = (z_0, y, \dots, y)$ generic for $\rho_y$ on all continuous tests. We repeat the continuous finite-interval cutoff estimate~\eqref{eq:bfko-bound} (as in~\cite[Lemma~2.3]{ZK14}, which needs genericity rather than ergodicity of $\rho_y$) to verify condition~$(\perp)$ of~\cite[p.~2]{ZK14} for $(a_n(y))_{n \in \Z}$. By~\cite[Theorem~1.2]{ZK14}, $(a_n(y))$ is a universally good weight with limit $0$ for every ergodic target, and hence for every general probability-preserving target by shift coding, natural extension, and ergodic decomposition. Taking the intersection of the Borel conull sets over all countable tests, decompositions, and progressions completes the proof.
\end{proof}

\subsection{Closure and nested quantifiers for arbitrary finite chains}\label{subsec:closure-thm}

\begin{theorem}[Closure and Borel iteration across arbitrary finite chains]\label{thm:closure}
Given an admissible orbit $z_n$, for every compact metric system $(Y, \nu, S)$ (possibly non-ergodic) with homeomorphism $S$ and every tuple of distinct nonzero integer speeds $b_1, \dots, b_K$, there exists a Borel set $Y' \subset Y$ with $\nu(Y') = 1$ such that the appended orbit~\eqref{eq:appended-orbit} is admissible for every $y \in Y'$. Hence, for any finite chain of $M \ge 1$ successively chosen invertible standard systems and bounded tuples with distinct nonzero speeds, nested Borel conull sets give almost-everywhere existence of the limit~\eqref{eq:chain-avg} against every nilsequence at once.
\end{theorem}

\begin{proof}
Lemmas~\ref{lem:closure-ac} and~\ref{lem:closure-b} establish closure of properties~(a), (b), and~(c) on a Borel conull set $Y' \subset Y$. With the earlier orbit fixed, every defining requirement is a countable intersection of Borel conditions: empirical convergence on a countable dense algebra, vanishing of the local seminorms $\|a(y)\|_{\mathcal{I}, l}$ for centered terms in Lemma~\ref{lem:sim-nil}, summable Birkhoff approximation sets, countable conditional fiber identities in Lemma~\ref{lem:closure-ac}, and the rational-tolerance $(\perp)$ lower-density bounds in Lemma~\ref{lem:closure-b}. Covering any conditional-law null set by a Borel null set keeps $Y'$ Borel, with no uncountable intersection over nilsequences or future systems needed.

Start from the empty one-point admissible orbit. At each stage $m = 1, \dots, M$, code the stage-$m$ bounded observables (or any prescribed countable family of bounded truncations, as in \S\ref{sec:hk-reductions}) into a compact metric two-sided shift model $(Y_m, \nu_m, S_m)$, and apply closure to obtain a Borel conull set $Y_m' \subset Y_m$ before selecting stage $m + 1$. At the final stage $M$, the full product
\[
\prod_{m=1}^M \prod_{j=1}^{J_m} f_{m, j}\bigl(T_m^{a_{m,j} n} x_m\bigr)
\]
is a single continuous test on the final appended orbit, so property~(a) yields convergence against every nilsequence. Pullback of each Borel conull set along its coding map yields a measurable conull set in the original $\sigma$-algebra $\mathcal{B}_m$.
\end{proof}

\section{Optimal characteristic factors and general reductions}\label{sec:hk-reductions}

\subsection{Optimal Host--Kra orders for iterated return times and simultaneous sharpness}\label{subsec:hk-orders}

We first prove Theorem~\ref{thm:hk-orders} for bounded observables on standard invertible probability-preserving systems (not necessarily ergodic) across arbitrary finite chains $M \ge 2$ and arbitrary nilsequence step $q \ge 0$, before extending to the full H\"older boundary in Corollary~\ref{cor:hk-holder}. When each stage has one observable ($J_1 = \dots = J_M = 1$), the orders $d_m$ in~\eqref{eq:hk-orders} match~\cite[Theorem~1.3]{ZK13} along standard intervals.

\begin{lemma}[Comparison of modified and ordinary uniformity seminorms]\label{lem:mod-seminorm}
Let $(X, \mathcal{B}, \mu, T)$ be a (not necessarily ergodic) invertible standard probability-preserving system. For every integer $m \ge 2$, every nonzero integer $c \in \Z \setminus \{0\}$, and every $v \in L^\infty(X, \mu)$,
\begin{equation}\label{eq:mod-seminorm}
\|v\|_{U^m(T, c)}^{2^m} \le |c|\, \|v\|_{U^m(T)}^{2^m}.
\end{equation}
\end{lemma}

\begin{proof}
We first establish~\eqref{eq:mod-seminorm} at $m = 2$ for ergodic $(X, \mu, T)$. The finite cyclic invariant $\sigma$-algebra $\mathcal{I}(T^c)$~\cite[(2.7)]{GHWXZ26} admits an orthonormal basis $\mathcal{E}_c$ of at most $|c|$ unimodular eigenfunctions $e$ of $T$. In this basis,
\[
\|v\|_{U^2(T, c)}^4 = \lim_{H \to \infty} \frac{1}{2H + 1} \sum_{h=-H}^H \sum_{e \in \mathcal{E}_c} \bigl|\langle v \circ T^h, v e \rangle_{L^2(\mu)}\bigr|^2.
\]
For each $e \in \mathcal{E}_c$, write $P$ for the orthogonal projection onto the $(T \times T)$-invariant subspace of $L^2(\mu \otimes \mu)$ on the independent square. Since $e \circ T = \zeta e$ for a root of unity $\zeta$, multiplication by $e \otimes \overline{e}$ is unitary and commutes with $P$. By the mean ergodic theorem and ergodicity,
\begin{align*}
\lim_{H \to \infty} \frac{1}{2H + 1} \sum_{h=-H}^H \bigl|\langle v \circ T^h, v e \rangle_{L^2(\mu)}\bigr|^2
&= \langle P(v \otimes \overline{v}), P(ve \otimes \overline{ve}) \rangle_{L^2(\mu \otimes \mu)} \\
&\le \|P(v \otimes \overline{v})\|_{L^2(\mu \otimes \mu)}^2 = \|v\|_{U^2(T)}^4.
\end{align*}
We sum over $e \in \mathcal{E}_c$ to get $\|v\|_{U^2(T, c)}^4 \le |c|\, \|v\|_{U^2(T)}^4$ in the ergodic case, with the Ces\`aro limit existing. For general (non-ergodic) standard $(X, \mu, T)$ with ergodic disintegration $\mu = \int \mu_t\, d\lambda(t)$, the inclusion $\mathcal{I}(T) \subseteq \mathcal{I}(T^c)$ gives $\|f\|_{U^1(\mu, T, c)}^2 = \int \|f\|_{U^1(\mu_t, T, c)}^2\, d\lambda(t)$ for every complex $f \in L^\infty(\mu)$. We integrate the ergodic bound over $t$ by dominated convergence and~\cite[(9)]{CFH11} to get $\|v\|_{U^2(\mu, T, c)}^4 \le |c|\, \|v\|_{U^2(\mu, T)}^4$. The recursion~\eqref{eq:hk-seminorm} then propagates~\eqref{eq:mod-seminorm} to every $m \ge 2$ on the non-ergodic system.
\end{proof}

\begin{figure}[t!]
\centering
\definecolor{hkGreen}{RGB}{14,108,54}
\definecolor{hkGreenLight}{RGB}{224,244,230}
\definecolor{hkBlue}{RGB}{28,84,152}
\definecolor{hkRed}{RGB}{186,38,38}
\definecolor{hkRedFill}{RGB}{252,232,232}
\definecolor{hkGray}{RGB}{120,126,134}

\begin{tikzpicture}[font=\footnotesize]

\begin{scope}[shift={(0,5.55)}, x=2.65cm, y=0.37cm]
  \node[anchor=west, font=\scriptsize\bfseries] at (0.35, 13.5)
    {(a) Optimal Host--Kra order $d_m = q + \sum_{r=m}^M J_r - \mathbf{1}_{\{m=1\}}$ for chain $(J_1,J_2,J_3,J_4) = (3,2,3,2)$};

  \foreach \yy in {0,2,4,6,8,10,12} {
    \draw[black!12, line width=0.45pt] (0.5, \yy) -- (4.7, \yy);
    \draw[black, line width=0.5pt] (0.5, \yy) -- (0.43, \yy) node[left, inner sep=2.5pt, font=\scriptsize] {$\yy$};
  }
  \foreach \mm/\lbl in {1/{Stage $1$ ($J_1{=}3$)}, 2/{Stage $2$ ($J_2{=}2$)}, 3/{Stage $3$ ($J_3{=}3$)}, 4/{Stage $4$ ($J_4{=}2$)}} {
    \draw[black!10, line width=0.4pt] (\mm, 0) -- (\mm, 12.8);
    \draw[black, line width=0.5pt] (\mm, 0) -- (\mm, -0.35) node[below, inner sep=2.5pt, font=\scriptsize] {\lbl};
  }
  \draw[black, line width=0.75pt] (0.5, 0) rectangle (4.7, 12.8);
  \node[rotate=90, anchor=center, font=\scriptsize\bfseries] at (0.04, 6.4) {Host--Kra order $d_m$};

  \fill[hkRedFill!75]
    (0.65, 0) -- (0.65, 10) -- (1.5, 10) -- (1.5, 8) -- (2.5, 8) -- (2.5, 6) -- (3.5, 6) -- (3.5, 3) -- (4.5, 3) -- (4.5, 0) -- cycle;

  \draw[hkRed, line width=1.05pt, dashed]
    (0.65, 10) -- (1.5, 10) -- (1.5, 8) -- (2.5, 8) -- (2.5, 6) -- (3.5, 6) -- (3.5, 3) -- (4.5, 3);
  \node[hkRed, anchor=north west, font=\scriptsize\itshape] at (0.70, 2.25)
    {Sharpness barrier ($q{=}2$, $\le d_m{-}1$): $u_n \prod f_{m,j} = 1$};

  \filldraw[fill=white, draw=hkGray, line width=0.9pt] (1.0, 12.0) circle (2.3pt);
  \draw[hkGray, line width=0.75pt, -{Latex[length=4pt,width=3pt]}] (1.0, 11.75) -- (1.0, 11.22);
  \node[hkGray, anchor=west, font=\scriptsize] at (1.14, 12.08) {unique $-\mathbf{1}_{\{m=1\}}$ drop};

  \draw[hkGreen, line width=1.45pt]
    (0.65, 11) -- (1.5, 11) -- (1.5, 9) -- (2.5, 9) -- (2.5, 7) -- (3.5, 7) -- (3.5, 4) -- (4.5, 4);
  \filldraw[fill=hkGreen, draw=black, line width=0.6pt] (1, 11) circle (2.4pt);
  \node[hkGreen, anchor=south east, inner sep=3.0pt, font=\scriptsize\bfseries] at (0.98, 11.02) {$d_1{=}11$};
  \foreach \mm/\dd in {2/9, 3/7, 4/4} {
    \filldraw[fill=hkGreen, draw=black, line width=0.6pt] (\mm, \dd) circle (2.4pt);
    \node[hkGreen, anchor=south west, inner sep=2.5pt, font=\scriptsize\bfseries] at (\mm, \dd) {$d_{\mm}{=}\dd$};
  }

  \draw[hkBlue, line width=1.15pt, dash dot]
    (0.65, 9) -- (1.5, 9) -- (1.5, 7) -- (2.5, 7) -- (2.5, 5) -- (3.5, 5) -- (3.5, 2) -- (4.5, 2);
  \foreach \mm/\dd in {1/9, 2/7, 3/5, 4/2} {
    \filldraw[fill=hkBlue, draw=black, line width=0.55pt] (\mm, \dd) circle (2.0pt);
  }

  \node[draw=black!45, fill=white, rounded corners=2pt, inner sep=3.5pt,
        anchor=north east, font=\scriptsize] at (4.62, 12.40) {%
    \begin{tabular}{@{}cl@{}}
      \tikz[baseline=-2.5pt]\draw[hkGreen, line width=1.4pt] (0,0)--(0.42,0); & Sufficient $Z_{d_m}$ ($q{=}2$) \\
      \tikz[baseline=-2.5pt]\draw[hkBlue, line width=1.15pt, dash dot] (0,0)--(0.42,0); & Sufficient $Z_{d_m}$ ($q{=}0$) \\
      \tikz[baseline=-2.5pt]\draw[hkRed, line width=1.05pt, dashed] (0,0)--(0.42,0); & Barrier $d_m{-}1$ ($q{=}2$) \\
    \end{tabular}%
  };
\end{scope}

\begin{scope}[shift={(0.35,0)}, x=0.98cm, y=0.76cm]
  \node[anchor=west, font=\scriptsize\bfseries] at (-0.85, 5.45)
    {(b) Adaptive skew-shift polynomial-phase cancellation across degrees $r = 1, \dots, 11$ ($q = 2$, Theorem~\ref{thm:hk-bounded})};

  \foreach \rr in {1,...,11} {
    \node[below, font=\scriptsize] at (\rr + 0.46, -0.10) {$r{=}\rr$};
  }
  \node[anchor=center, font=\scriptsize\bfseries] at (6.5, -0.95) {Cumulative polynomial phase degree $r$};

  \node[anchor=east, font=\scriptsize] at (0.85, 4.45) {Stage 1 ($d_1{=}11$)};
  \node[anchor=east, font=\scriptsize] at (0.85, 3.45) {Stage 2 ($d_2{=}9$)};
  \node[anchor=east, font=\scriptsize] at (0.85, 2.45) {Stage 3 ($d_3{=}7$)};
  \node[anchor=east, font=\scriptsize] at (0.85, 1.45) {Stage 4 ($d_4{=}4$)};
  \node[anchor=east, font=\scriptsize] at (0.85, 0.45) {$q$-step nilseq.};

  \foreach \rr in {1,...,9} {
    \filldraw[fill=hkBlue!16, draw=hkBlue!55, line width=0.5pt] (\rr, 4.08) rectangle (\rr+0.92, 4.82);
  }
  \foreach \rr in {10,11} {
    \filldraw[fill=hkGreenLight, draw=hkGreen, line width=0.75pt] (\rr, 4.08) rectangle (\rr+0.92, 4.82);
    \node[hkGreen, font=\scriptsize\bfseries] at (\rr+0.46, 4.45) {0};
  }

  \foreach \rr in {1,...,7} {
    \filldraw[fill=hkBlue!16, draw=hkBlue!55, line width=0.5pt] (\rr, 3.08) rectangle (\rr+0.92, 3.82);
  }
  \foreach \rr in {8,9} {
    \filldraw[fill=hkGreenLight, draw=hkGreen, line width=0.75pt] (\rr, 3.08) rectangle (\rr+0.92, 3.82);
    \node[hkGreen, font=\scriptsize\bfseries] at (\rr+0.46, 3.45) {0};
  }

  \foreach \rr in {1,...,4} {
    \filldraw[fill=hkBlue!16, draw=hkBlue!55, line width=0.5pt] (\rr, 2.08) rectangle (\rr+0.92, 2.82);
  }
  \foreach \rr in {5,6,7} {
    \filldraw[fill=hkGreenLight, draw=hkGreen, line width=0.75pt] (\rr, 2.08) rectangle (\rr+0.92, 2.82);
    \node[hkGreen, font=\scriptsize\bfseries] at (\rr+0.46, 2.45) {0};
  }

  \foreach \rr in {1,2} {
    \filldraw[fill=hkBlue!16, draw=hkBlue!55, line width=0.5pt] (\rr, 1.08) rectangle (\rr+0.92, 1.82);
  }
  \foreach \rr in {3,4} {
    \filldraw[fill=hkGreenLight, draw=hkGreen, line width=0.75pt] (\rr, 1.08) rectangle (\rr+0.92, 1.82);
    \node[hkGreen, font=\scriptsize\bfseries] at (\rr+0.46, 1.45) {0};
  }

  \foreach \rr in {1,2} {
    \filldraw[fill=hkRedFill, draw=hkRed, line width=0.75pt] (\rr, 0.08) rectangle (\rr+0.92, 0.82);
    \node[hkRed, font=\scriptsize\bfseries] at (\rr+0.46, 0.45) {0};
  }

  \node[draw=black!45, fill=white, rounded corners=2pt, inner sep=3.2pt,
        anchor=south east, align=left, font=\fontsize{6.4}{7.5}\selectfont] at (11.92, 0.02) {%
    \begin{tabular}{@{}cl@{}}
      \tikz[baseline=-2.0pt]\filldraw[fill=hkBlue!16, draw=hkBlue!55, line width=0.5pt] (0,-2.2pt) rectangle (5.5pt,3.3pt);
        & Surviving rationally independent phase \\
      \tikz[baseline=-2.0pt]\filldraw[fill=hkGreenLight, draw=hkGreen, line width=0.7pt] (0,-2.2pt) rectangle (5.5pt,3.3pt);
        & Canceled at stage $m$ (cf.~\eqref{eq:vdm-cancel}) \\
      \tikz[baseline=-2.0pt]\filldraw[fill=hkRedFill, draw=hkRed, line width=0.7pt] (0,-2.2pt) rectangle (5.5pt,3.3pt);
        & Canceled by $q$-step nilsequence $\ee(-Q(n))$ \\
    \end{tabular}%
  };
\end{scope}

\end{tikzpicture}

\caption{Optimal Host--Kra orders and adaptive sharpness for a four-stage chain $(J_1, J_2, J_3, J_4) = (3, 2, 3, 2)$ in Theorem~\ref{thm:hk-orders}. \textbf{(a)}~Exact Host--Kra characteristic-factor orders $d_m = q + \sum_{r=m}^M J_r - \mathbf{1}_{\{m=1\}}$ for $q = 2$ (solid green) and $q = 0$ (dash-dot blue), showing the unique $-\mathbf{1}_{\{m=1\}}$ stage-1 drop and the sharpness barrier $d_m - 1$ (dashed red, shaded below). \textbf{(b)}~Degree-by-degree Vandermonde cancellation of the skew-shift polynomial phase in Theorem~\ref{thm:hk-bounded}: each stage annihilates $J_m$ consecutive degrees (or $J_1 - 1$ at stage~$1$), leaving a degree-$\le q$ phase canceled identically by a $q$-step nilsequence.}
\label{fig:hk-staircase}
\end{figure}

\begin{theorem}[Optimal Host--Kra orders and simultaneous sharpness for bounded observables]\label{thm:hk-bounded}
In Theorem~\ref{thm:hk-orders}, Part~(1) holds for all bounded observables on standard invertible systems (not necessarily ergodic), and Part~(2) holds at every prescribed collection of distinct nonzero speed tuples.
\end{theorem}

\begin{proof}
\emph{One block with a prescribed past.}
Write $(J, a_i, T, f_i)$ for the stage-$m$ data on a standard invertible system $(X, \mu, T)$ and $w_n$ for the preceding product on the fixed admissible past orbit (with $w_n \equiv 1$ at stage $m = 1$). Split both the past continuous test $w_n$ and each $f_i$ into real and imaginary parts (as conditional expectation onto $Z_k$ respects real and imaginary parts) and rescale all tests to modulus at most $1$. We prove that
\[
u_n(x) := w_n \prod_{i=1}^J f_i(T^{a_i n} x)
\]
annihilates every $s$-step nilsequence (meaning the corresponding Ces\`aro averages tend to $0$) on a single $\mu$-conull Borel set whenever some $f_j$ satisfies $\E_\mu(f_j \mid Z_{J+s}(T)) = 0$ at a later stage ($m \ge 2$, $s \ge 0$), or $\E_\mu(f_j \mid Z_{J+s-1}(T)) = 0$ at the first stage ($m = 1$, $s \ge 1$).

At a later stage with $s = 0$, this is the vanishing conclusion of Theorem~\ref{thm:transfer}. Assume now $s \ge 1$ and put $l := s + 1 \ge 2$. Run the empirical shift construction and~\eqref{eq:local-ul} of Lemma~\ref{lem:sim-nil} (which use only Theorem~\ref{thm:transfer} for existence of all shift correlations) to obtain the signed cube correlations $c_h(x)$ ($h = (h_1, \dots, h_l) \in \Z^l$). Set
\[
G_{i, h} := \prod_{\omega \in \{0, 1\}^l} f_i \circ T^{a_i \omega \cdot h}, \qquad
W_{n, h} := \prod_{\omega \in \{0, 1\}^l} w_{n + \omega \cdot h}.
\]
We integrate the signed correlations $c_h(x)$ over $X$ before taking absolute values; by bounded convergence,
\[
\int_X c_h(x)\, d\mu(x) = \lim_{N \to \infty} \E_{n < N} W_{n, h} \int_X \prod_{i=1}^J \bigl(G_{i, h} \circ T^{a_i n}\bigr)\, d\mu.
\]
\begin{itemize}
\item For a later block ($m \ge 2$), Cauchy--Schwarz in $n$ and Proposition~\ref{prop:l2-unif}(1) yield $|\int_X c_h\, d\mu| \le C_a \|G_{j, h}\|_{U^J(T)}$.
\item For the first stage ($m = 1$) with $J \ge 2$, we have $W_{n, h} \equiv 1$. Choose $i_0 \in \{1, \dots, J\} \setminus \{j\}$ and shift by $T^{-a_{i_0} n}$:
\[
\int_X c_h(x)\, d\mu(x) = \lim_{N \to \infty} \int_X G_{i_0, h}\, \E_{n < N} \prod_{i \ne i_0} \bigl(G_{i, h} \circ T^{(a_i - a_{i_0})n}\bigr)\, d\mu.
\]
Cauchy--Schwarz and~\cite[Lemma~2.4]{ZK18} give $|\int_X c_h\, d\mu| \le C_a \|G_{j, h}\|_{U^{J-1}(T, c)}$, with $c := |a_j - a_{i_0}|$ if $J = 2$ and $c := |a_j - a_{i_1}|$ for any fixed $i_1 \notin \{j, i_0\}$ if $J \ge 3$ (independent of $h$).
\end{itemize}

Set $r := J, c := 1$ for $m \ge 2$ and $r := J - 1$ for $m = 1, J \ge 2$. In~\eqref{eq:local-ul}, we take successive Ces\`aro averages, exchange limits and integration by bounded convergence, apply H\"older's inequality with exponent $2^r$, enlarge each dilated range $a_j[0, H)$ to $[-|a_j| H, |a_j| H]$ as in Lemma~\ref{lem:sim-nil}, and apply~\eqref{eq:hk-seminorm} $l$ times with $c$ fixed. This gives
\[
0 \le \int_X \|u(x)\|_{\mathcal{I}, l}^{2^l}\, d\mu(x) \le C_{a, l} \|f_j\|_{U^{r+l}(T, c)}^{2^l} = 0.
\]
Vanishing follows from Lemma~\ref{lem:mod-seminorm} (since $r + l = J + s + 1 - \1_{\{m=1\}} \ge 2$) and~\eqref{eq:hk-char}, because $r + l - 1 = J + s - \1_{\{m=1\}}$. For a first block with $J = 1$, we have $\int_X c_h\, d\mu = \int_X G_{1, h}\, d\mu$. Put $H'_{h_2, \dots, h_l} := \prod_{\omega \in \{0, 1\}^{l-1}} f_1 \circ T^{a_1 \omega \cdot (h_2, \dots, h_l)}$. Averaging first in $h_1$ yields $\|\E_\mu(H'_{h_2, \dots, h_l} \mid \mathcal{I}(T^{a_1}))\|_2^2 = \|H'_{h_2, \dots, h_l}\|_{U^1(T, a_1)}^2$. We enlarge the remaining $l - 1$ ranges via~\eqref{eq:hk-seminorm} and apply Lemma~\ref{lem:mod-seminorm} ($l = s + 1 \ge 2$) to bound $\int_X \|u(x)\|_{\mathcal{I}, l}^{2^l}\, d\mu$ by $C_{a, l} \|f_1\|_{U^l(T, a_1)}^{2^l} = 0$. In every case $\|u(x)\|_{\mathcal{I}, s+1} = 0$ $\mu$-a.e., so~\cite[Corollary~2.14]{HK09} gives simultaneous annihilation of all $s$-step nilsequences on a Borel conull set.

\emph{Propagation to later stages.}
At stage $m \ge 2$, assume the preceding product $w_n$ annihilates every $s_{m-1}$-step nilsequence, where $s_{m-1} = J_m + s_m = d_m$. Expand each $f_{m, i}$ about $\tilde{f}_{m, i} := \E_{\mu_m}(f_{m, i} \mid Z_{s_{m-1}}(T_m))$. Any term containing a centered factor $f_{m, j} - \tilde{f}_{m, j}$ annihilates every $s_m$-step nilsequence $\mu_m$-a.e.\ by the one-block argument above. On the remaining term $\prod_{i=1}^{J_m} \tilde{f}_{m, i}$, we apply~\cite[Proposition~3.1]{CFH11} (using $T_m^{-1}$ for negative speeds) with summable Birkhoff errors as in Lemma~\ref{lem:sim-nil} to approximate each $\tilde{f}_{m, i}(T_m^{a_{m,i} n} x_m)$ by $s_{m-1}$-step nilsequences. The product of those approximants with any $s_m$-step nilsequence has step at most $\max(s_{m-1}, s_m) = s_{m-1}$, which $w_n$ annihilates. Thus the stage-$m$ product annihilates every $s_m$-step nilsequence $\mu_m$-a.e.

Form a compact shift model at stage $m$ containing all current observables and a countable Borel separating family so that the coding is a mod-zero isomorphism. Intersect the stage-$m$ Borel conull closure set of Theorem~\ref{thm:closure} with the countable intersection of the one-block and propagation conull sets over all $s \ge \1_{\{m=1\}}$ and all current slots. This uses only the fixed past and current system, leaving future block counts and sizes unconstrained. Starting at any centered slot $(m, j)$ with $\E_{\mu_m}(f_{m, j} \mid Z_{d_m}(T_m)) = 0$ and propagating to stage $M$ proves Part~(1) for bounded observables. At $M = 2, q = 0$, the target $Z_K(S)$ claim extends to any invertible ergodic target (including non-standard ones): $Z_K(S)$ is the join of pullbacks of $Z_K$ on countably generated invariant factors (a directed family by~\cite[Proposition~4.6]{HK05}), and passing to the standard two-sided shift factor generated by $(g_1, \dots, g_K)$ preserves uniformity seminorms and orthogonality to $Z_K$.

\emph{Simultaneous optimality at every stage (Proof of Theorem~\ref{thm:hk-orders}(2)).}
Write $\ee(t) := \exp(2\pi i t)$ and consider the Haar-preserving invertible skew shift on $\T^d = (\R/\Z)^d$:
\[
R_{d, \alpha}(x_1, \dots, x_d) := (x_1 + \alpha,\; x_2 + x_1,\; \dots,\; x_d + x_{d-1}).
\]
A finite product $\prod_v R_{v, \beta_v}$ is ergodic whenever the indexed family $(1, (\beta_v)_v)$ is linearly independent over $\Q$ (excluding duplicates). Indeed, in the Fourier expansion of an invariant $L^2$ function, every frequency not supported on the first coordinates has an infinite orbit under the transpose linear part, so its coefficient vanishes by Parseval; every remaining nonconstant character has a nontrivial rotation eigenvalue. On any such ergodic product, every character whose highest occupied coordinate index across all blocks is $r \ge 1$ is orthogonal to $Z_{r-1}$ by~\eqref{eq:hk-char}. For $r = 1$ it has mean zero ($U^1 = 0$). For $r > 1$, its multiplicative difference at every nonzero lag $h$ is a unimodular scalar times a character of highest index $r - 1$, with new frequency at index $r - 1$ equal to $h$ times the original frequency at index $r$ in each attaining block, so~\eqref{eq:hk-seminorm} yields $U^r = 0$ by induction.

With representatives in $[0, 1)$, the last coordinate of $R_{d, \alpha}^n x$ is represented modulo $1$ for every $n \in \Z$ by
\[
P_{d, x, \alpha}(n) := x_d + \sum_{r=1}^{d-1} \binom{n}{r} x_{d-r} + \alpha \binom{n}{d}.
\]
We use an elementary Vandermonde property: given $t \ge 1$ distinct nonzero integer speeds $b_1, \dots, b_t$, there exist nonzero integers $k_1, \dots, k_t \in \Z \setminus \{0\}$ such that $\sum_{i=1}^t k_i b_i^r = 0$ at any $t - 1$ prescribed consecutive positive orders, while the moments immediately above and below those orders are nonzero. For $t = 1$, there are $t - 1 = 0$ prescribed orders and $k_1 = 1$ gives $k_1 b_1^r = b_1^r \ne 0$ for all $r \ge 0$. For $t \ge 2$, deleting any column of the $(t - 1) \times t$ matrix of those $t - 1$ consecutive power rows leaves a nonzero $(t - 1) \times (t - 1)$ scaled Vandermonde determinant, so every maximal minor is nonzero; appending either neighboring power row gives an invertible $t \times t$ scaled Vandermonde matrix.

At stage $1$, take $T_1 := R_{d_1, \alpha}$ on $\T^{d_1}$ with $\alpha \in \R \setminus \Q$ and $f_{1, j}(x) := \ee(k_j x_{d_1})$. Pick $k_1, \dots, k_{J_1} \in \Z \setminus \{0\}$ by the Vandermonde property to kill orders $s_1 + 1, \dots, d_1$ of $(a_{1, j})$, so the order-$s_1$ moment is nonzero and each $f_{1, j}$ is orthogonal to $Z_{d_1 - 1}(T_1)$. The stage-$1$ product has polynomial phase $\sum_{j=1}^{J_1} k_j P_{d_1, x, \alpha}(a_{1, j} n)$ of degree at most $s_1$, because
\[
[n^r]\sum_{j=1}^{J_1} k_j P_{d_1, x, \alpha}(a_{1, j} n) = \left(\sum_{j=1}^{J_1} k_j a_{1, j}^r\right) [n^r] P_{d_1, x, \alpha}(n).
\]
Set $E_1 := \{1 \le r \le s_1 : \sum_j k_j a_{1, j}^r \ne 0\}$, which contains $s_1$. For $\mu_1$-a.e.\ $x \in \T^{d_1}$, the indexed family $(1, (u_r(x))_{r \in E_1})$ of positive-degree coefficients is linearly independent over $\Q$, so $u_r(x) \ne 0$ for every $r \in E_1$ including $r = s_1$. Indeed, in any nontrivial rational relation among them, the smallest participating index $r < d_1$ brings in $x_{d_1 - r}$ with nonzero multiplier while higher orders do not involve $x_{d_1 - r}$, cutting out a proper affine hyperplane of measure $0$; a relation involving only $r = d_1$ is ruled out by $\alpha \notin \Q$.

Inductively at stage $m \ge 2$, suppose the preceding product has polynomial phase of exact degree $d_m = s_{m-1}$ whose nonzero positive-degree coefficients form a rationally independent indexed family $(1, (u_r)_{r \in E_{m-1}})$ over $\Q$ with $d_m \in E_{m-1}$. Put $s := s_m$, $d := d_m$, and $b_i := a_{m, i}$ ($1 \le i \le J_m$, where $J_m = d - s$). For each $v \in E_{m-1} \cap \{s + 1, \dots, d\}$ (which contains $v = d$), take a torus $\T^v$ and apply the Vandermonde property to the first $v - s$ speeds $b_1, \dots, b_{v-s}$. This gives integers $l_{v, 1}, \dots, l_{v, J_m}$ supported on $1 \le i \le v - s$, with $l_{v, i} \ne 0$ for all $1 \le i \le v - s$, satisfying
\begin{equation}\label{eq:vdm-cancel}
B_{v, r} := \sum_{i=1}^{J_m} l_{v, i} b_i^r = 0 \quad (s < r < v), \qquad
B_{v, v} := \sum_{i=1}^{J_m} l_{v, i} b_i^v \ne 0.
\end{equation}
Set $\beta_v := -v!\, u_v / B_{v, v}$ and define at stage $m$
\[
T_m := \prod_{v} R_{v, \beta_v}, \qquad f_{m, i}(y) := \ee\!\left(\sum_{v} l_{v, i} y_v^{(v)}\right) \qquad (1 \le i \le J_m).
\]
Then $T_m$ is ergodic by rational independence of $(1, (\beta_v)_v)$. Since $v = d$ enters with $l_{d, i} \ne 0$ for every $1 \le i \le J_m$, each $f_{m, i}$ has maximum coordinate index $d$ and is orthogonal to $Z_{d-1}(T_m)$. The contribution at degree $r$ from torus $v$ is $B_{v, r}[n^r] P_{v, y^{(v)}, \beta_v}(n)$, so every coefficient of degree $s < r \le d$ cancels identically for every $y$ (Figure~\ref{fig:hk-staircase}).

If $s > 0$, then $B_{d, s} \ne 0$ by the lower neighboring Vandermonde row, so the residual degree-$s$ coefficient involves $y_{d-s}^{(d)}$ with nonzero multiplier and is almost surely nonzero. Set $E_m := \{1 \le r \le s : u_r \ne 0 \text{ or } \exists v \text{ with } B_{v, r} \ne 0\}$ (containing $s$ when $s > 0$). Rational independence of $1$ and the residual coefficients at all degrees in $E_m$ persists for $\mu_m$-a.e.\ $y$. In any nontrivial rational relation involving a degree $1 \le r \le s$ with some $B_{v, r} \ne 0$, the least such $r$ brings in the new independent coordinate $y_{v-r}^{(v)}$, which is absent from all higher degrees and from unchanged lower degrees; relations among unchanged coefficients are excluded by induction.

After stage $M$, only a polynomial phase $Q(n)$ of degree at most $s_M = q$ remains, including its constant term. Its negative exponential $u_n := \ee(-Q(n))$ is a $q$-step nilsequence: for $q = 0$ it is a constant of modulus $1$, while for $q > 0$ expanding $-Q(n)$ in the binomial basis realizes it as $P_{q, z, \gamma}(n)$ for $R_{q, \gamma}$ on $\T^q$. Let $A$ be the unipotent linear part of $R_{q, \gamma}$ on $\R^q$. The semidirect product Lie group
\[
G := \R^q \rtimes_A \Z, \qquad (v, k)(w, m) := (v + A^k w,\, k + m),
\]
has lower central series $G_{j+1} \subseteq (A - I)^j \R^q \times \{0\}$ for $j \ge 1$, so $G_{q+1} = \{(0, 0)\}$ and its nilpotency step is at most $q$. On the compact nilmanifold quotient $G / (\Z^q \rtimes_A \Z) \cong \T^q$, left translation by $((\gamma, 0, \dots, 0), 1)$ acts as $R_{q, \gamma}$. The product with $u_n$ therefore equals $1$ for every $n \in \Z$. Since each $T_m$ is chosen only after $x_1, \dots, x_{m-1}$ are fixed and every stage condition holds on a conull set, any proposed family of nested conull sets admits these choices. Hence no order $d_m$ can be lowered.
\end{proof}

\subsection{Completion of Theorems~\ref{thm:two-sys} and~\ref{thm:iterated} in full generality}\label{subsec:general-reductions}

We now deduce Theorems~\ref{thm:two-sys} and~\ref{thm:iterated} (and hence Corollary~\ref{cor:open-probs}) in complete generality from Theorem~\ref{thm:closure} via four direct reductions.

\paragraph{Arbitrary integer speeds (repeated and zero speeds).}
At each stage $m \in \{1, \dots, M\}$, given arbitrary integers $a_{m,1}, \dots, a_{m, J_m} \in \Z$ and observables $f_{m, j} \in L^{p_{m,j}}(\mu_m)$ satisfying~\eqref{eq:holder-chain}, group all factors sharing the same speed $a \in \Z$ into $F_{m, a} := \prod_{j : a_{m,j} = a} f_{m, j}$. By H\"older's inequality, $F_{m, a} \in L^{P_{m,a}}(\mu_m)$ with $1/P_{m,a} := \sum_{j : a_{m,j} = a} 1/p_{m,j} \le 1$. The speed-$0$ factor $F_{m, 0}(x_m)$ is finite $\mu_m$-a.e.\ and pulls outside the average over $n$, leaving pairwise distinct nonzero speeds with total reciprocal exponent sum still at most $1$. Any stage with empty remaining nonzero speed list contributes only the constant factor $F_{m,0}(x_m)$ and drops out of the induction. If every stage has empty nonzero speed list, the product is constant in $n$ and converges against every nilsequence $(u_n)$ directly by~\cite[Corollary~3.4]{HK09}. Thus we may assume every speed $a_{m,j}$ is nonzero and distinct within each stage $m$.

\paragraph{Non-standard and non-invertible stages.}
If stage $m$ is invertible on a non-standard space (with possibly negative speeds), we code a countable bounded family $\{h_{m, r}\}_{r \ge 1}$ directly into the compact metric two-sided shift $I_m^{\Z}$ (as in Theorem~\ref{thm:closure}). That reduces immediately to a standard invertible stage, and the Borel conull set pulls back to $\mathcal{B}_m$. Suppose now that at stage $m$, the map $T_m : X_m \to X_m$ is not assumed invertible and all speeds $a_{m, j} > 0$ are positive. Given a countable family $\{h_{m, r}\}_{r \ge 1}$ of bounded observables on $X_m$ (such as the bounded truncations below), pick everywhere-defined representatives on a $T_m$-invariant $\mu_m$-conull measurable set valued in the closed discs $D_{m, r} := \{z \in \C : |z| \le \|h_{m, r}\|_\infty\}$, and set $I_m := \prod_{r \ge 1} D_{m, r}$. Code the forward orbits into the compact metric one-sided shift $K_m^+ := I_m^{\N_0}$ with shift $S_m^+$ and pushforward measure $\nu_m^+$, and let $(K_m, \nu_m, S_m)$ be its stationary two-sided natural extension with forward projection $\pi_+ : K_m \to K_m^+$ obeying $\pi_+ \circ S_m = S_m^+ \circ \pi_+$ and $(\pi_+)_* \nu_m = \nu_m^+$.

Given the fixed admissible past from stages $1, \dots, m - 1$, Theorem~\ref{thm:closure} gives a Borel set $\widehat{Y}_m \subset K_m$ with $\nu_m(\widehat{Y}_m) = 1$ on which the appended orbit is admissible. Fix a regular conditional probability kernel $\nu_m(\cdot \mid \pi_+ = y^+)$ on $K_m$, and define
\[
Y_m^+ := \bigl\{y^+ \in K_m^+ : \nu_m(\widehat{Y}_m \mid \pi_+ = y^+) = 1 \text{ and } \nu_m(\pi_+^{-1}(\{y^+\}) \mid \pi_+ = y^+) = 1\bigr\}.
\]
The integral of the indicator of the closed graph $\{(\widehat{y}, y^+) \in K_m \times K_m^+ : \pi_+(\widehat{y}) = y^+\}$ against the kernel is Borel, so $Y_m^+$ is Borel with $\nu_m^+(Y_m^+) = 1$. Every $y^+ \in Y_m^+$ admits at least one lift $\widehat{y} \in \widehat{Y}_m \cap \pi_+^{-1}(\{y^+\})$. We fix any such lift $\widehat{y}$ to continue the induction to stages $m + 1, \dots, M$; no measurable selection across different $y^+$ is needed, because $y^+$ is fixed before selecting stage $m + 1$. Since all speeds $a_{m,j} > 0$ are positive, every forward sample $h_{m, r}(T_m^{a_{m,j} n} x_m)$ depends only on $y^+ = \pi_+(\widehat{y})$, so all subsequent convergence statements are independent of the chosen lift. Pullback of $Y_m^+$ along $X_m \to K_m^+$ gives a measurable conull set $X_m' \in \mathcal{B}_m$ on the original probability space.

\paragraph{Complete H\"older boundary $\sum_{m=1}^M \sum_{j=1}^{J_m} 1/p_{m,j} \le 1$, including $L^1$ endpoints and simultaneous nilsequences.}
For each stage $m \in \{1, \dots, M\}$, each $1 \le j \le J_m$, and every integer $R \ge 1$, set
\begin{equation}\label{eq:truncation}
f_{m, j}^{(R)} := \begin{cases} f_{m, j} \1_{|f_{m, j}| \le R}, & p_{m, j} < \infty, \\ f_{m, j}, & p_{m, j} = \infty, \end{cases}
\qquad
r_{m, j}^{(R)} := f_{m, j} - f_{m, j}^{(R)}.
\end{equation}
Then $r_{m, j}^{(R)} = 0$ identically whenever $p_{m, j} = \infty$, while for $p_{m, j} < \infty$ we have $|r_{m, j}^{(R)}|^{p_{m,j}} \downarrow 0$ monotonically as $R \to \infty$ with $|r_{m, j}^{(R)}|^{p_{m,j}} \le |f_{m, j}|^{p_{m,j}} \in L^1(\mu_m)$. At each stage $m$, include the entire countable bounded family $\{f_{m, j}^{(R)} : 1 \le j \le J_m,\; R \ge 1\}$ in the compact shift coding of Theorem~\ref{thm:closure} (passing through the natural-extension descent above if $T_m$ is non-invertible) to obtain a measurable conull set $\widetilde{X}_m \in \mathcal{B}_m$ (chosen prior to stages $m + 1, \dots, M$) on which the appended orbit of all truncations is admissible. Intersect $\widetilde{X}_m$ with the measurable conull set $X_m^{\mathrm{Birk}} \in \mathcal{B}_m$ where:
\begin{enumerate}
\item for every $j$ with $p_{m, j} < \infty$ and every $R \ge 1$, Birkhoff's theorem for $T_m^{a_{m,j}}$ holds for $|f_{m,j}|^{p_{m,j}}$ and $|r_{m,j}^{(R)}|^{p_{m,j}}$, and
\begin{equation}\label{eq:birk-tail}
\lim_{R \to \infty} \E_{\mu_m}\bigl(|r_{m,j}^{(R)}|^{p_{m,j}} \mid \mathcal{I}(T_m^{a_{m,j}})\bigr)(x_m) = 0;
\end{equation}
\item for every $j$ with $p_{m, j} = \infty$, $|f_{m,j}(T_m^{a_{m,j} n} x_m)| \le \|f_{m,j}\|_\infty$ for every $n \ge 0$ (and all $n \in \Z$ if $T_m$ is invertible).
\end{enumerate}
Put $X_m' := \widetilde{X}_m \cap X_m^{\mathrm{Birk}} \in \mathcal{B}_m$; then $\mu_m(X_m') = 1$ and $X_m'$ depends only on stages $1, \dots, m$ and points $x_1, \dots, x_{m-1}$.

Fix $x_1 \in X_1', \dots, x_M \in X_M'$ and any nilsequence $(u_n)_{n \in \Z}$ (such as $u_n \equiv 1$), with $U_\infty := \sup_n |u_n| < \infty$. For each $R \ge 1$, define
\begin{align*}
A_N(u; x_1, \dots, x_M) &:= \E_{n < N} u_n \prod_{m=1}^M \prod_{j=1}^{J_m} f_{m, j}\bigl(T_m^{a_{m,j} n} x_m\bigr), \\
A_N^{(R)}(u; x_1, \dots, x_M) &:= \E_{n < N} u_n \prod_{m=1}^M \prod_{j=1}^{J_m} f_{m, j}^{(R)}\bigl(T_m^{a_{m,j} n} x_m\bigr).
\end{align*}
By Theorem~\ref{thm:closure} and the non-invertible descent above, $A_N^{(R)}(u; x_1, \dots, x_M)$ converges as $N \to \infty$ for every $R \ge 1$ and every nilsequence $(u_n)$. Using $|f_{m,j}^{(R)}| \le |f_{m,j}|$ and $r_{m,j}^{(R)} = 0$ when $p_{m,j} = \infty$, we telescope the product difference and apply H\"older's inequality for normalized counting measure on $\{0, \dots, N-1\}$ with exponents $\{(p_{m,j}), r_0\}$, where $1/r_0 := 1 - \sum_{m,j} 1/p_{m,j} \ge 0$. This includes $L^1$ endpoints where one $p_{m_0, j_0} = 1$ and all other exponents equal $\infty$:
\begin{equation}\label{eq:holder-tele}
\begin{aligned}
&\bigl|A_N(u; x_1, \dots, x_M) - A_N^{(R)}(u; x_1, \dots, x_M)\bigr| \\
&\qquad \le U_\infty \sum_{(m_0, j_0) : p_{m_0, j_0} < \infty} \left(\E_{n < N} \bigl|r_{m_0, j_0}^{(R)}(T_{m_0}^{a_{m_0, j_0} n} x_{m_0})\bigr|^{p_{m_0, j_0}}\right)^{1/p_{m_0, j_0}} M_{N, -(m_0, j_0)}.
\end{aligned}
\end{equation}
Here $M_{N, -(m_0, j_0)}$ is the product of the remaining normalized $\ell^{p_{m,j}}$ norms over $\{0, \dots, N-1\}$, taking $\|f_{m,j}\|_\infty$ for $p_{m,j} = \infty$. Since $x_m \in X_m^{\mathrm{Birk}}$ for every $m$, each $M_{N, -(m_0, j_0)}$ converges as $N \to \infty$ to a finite limit $M_{\infty, -(m_0, j_0)}$ independent of $R$. Put $C(x_1, \dots, x_M) := \max_{(m_0, j_0) : p_{m_0, j_0} < \infty} M_{\infty, -(m_0, j_0)} < \infty$, or $0$ if all exponents are $\infty$. Since $A_N^{(R)}$ converges as $N \to \infty$,
\begin{align*}
&\limsup_{N_1, N_2 \to \infty} \bigl|A_{N_1}(u; x_1, \dots, x_M) - A_{N_2}(u; x_1, \dots, x_M)\bigr| \\
&\qquad \le 2 U_\infty C(x_1, \dots, x_M) \sum_{(m_0, j_0) : p_{m_0, j_0} < \infty} \E_{\mu_{m_0}}\bigl(|r_{m_0, j_0}^{(R)}|^{p_{m_0, j_0}} \mid \mathcal{I}(T_{m_0}^{a_{m_0, j_0}})\bigr)(x_{m_0})^{1/p_{m_0, j_0}}.
\end{align*}
As $R \to \infty$,~\eqref{eq:birk-tail} shows that $A_N(u; x_1, \dots, x_M)$ is Cauchy and converges for every nilsequence $(u_n)$.

\paragraph{Independence of target lengths $K$ and speeds $(b_1, \dots, b_K)$ in Theorem~\ref{thm:two-sys}.}
In Theorem~\ref{thm:two-sys} ($M = 2$), the full-measure set $X_1' \in \mathcal{B}_1$ built by the truncation reduction above depends only on $(X_1, \mu_1, T_1)$, $(a_1, \dots, a_J)$, $(p_1, \dots, p_J)$, and $(f_1, \dots, f_J)$, with no dependence on $K$, $(b_1, \dots, b_K)$, $(Y, \nu, S)$, $(q_1, \dots, q_K)$, or $(g_1, \dots, g_K)$. One measurable full-measure set $X' = X_1' \in \mathcal{B}$ therefore works simultaneously for every target length $K \ge 1$, every integer speed tuple $(b_1, \dots, b_K)$, every target system $(Y, \mathcal{C}, \nu, S)$, and every H\"older-admissible tuple $(g_1, \dots, g_K)$.

\subsection{Extension of the optimal Host--Kra orders to the complete H\"older range}\label{subsec:hk-holder}

\begin{corollary}[Optimal Host--Kra characteristic factors on the full H\"older boundary]\label{cor:hk-holder}
For standard invertible probability-preserving systems (not necessarily ergodic) and distinct nonzero integer speeds within each block, the optimal Host--Kra orders $d_m$ of Theorem~\ref{thm:hk-orders} remain valid throughout the complete joint H\"older range~\eqref{eq:holder-chain}, including the $L^1$ endpoints.
\end{corollary}

\begin{proof}
In the stagewise compact shift coding of \S\ref{subsec:general-reductions} (including a countable Borel separating family so that each coding is a mod-zero isomorphism), adjoin for each stage-$m$ observable $f = f_{m, j} \in L^p(\mu_m)$ with $p < \infty$, every $R \ge 1$, and every integer $d \ge 1$ the bounded centered truncations
\begin{equation}\label{eq:cent-trunc}
f^{(R, d)} := f^{(R)} - \E_{\mu_m}\bigl(f^{(R)} \mid Z_d(T_m)\bigr).
\end{equation}
Intersect with the countable Borel conull sets from Theorem~\ref{thm:hk-bounded} for all current truncations, centered variants~\eqref{eq:cent-trunc}, and integers $s \ge \1_{\{m=1\}}$; this uses only the countably many earlier truncated tests on the fixed past orbit and no future data (for $p = \infty$, use $f$ itself).

Suppose $\E_{\mu_m}(f \mid Z_d(T_m)) = 0$ at a distinguished slot $(m, j)$ with $d = d_m$. When $p < \infty$, we have $\E_{\mu_m}(f^{(R)} \mid Z_d(T_m)) = -\E_{\mu_m}(r^{(R)} \mid Z_d(T_m))$, so
\begin{equation}\label{eq:cent-tail}
\bigl|f - f^{(R, d)}\bigr| \le |r^{(R)}| + \E_{\mu_m}\bigl(|r^{(R)}| \mid Z_d(T_m)\bigr).
\end{equation}
The right-hand side of~\eqref{eq:cent-tail} decreases to $0$ $\mu_m$-a.e.\ as $R \to \infty$ and is dominated in $L^p(\mu_m)$ by $|f| + \E_{\mu_m}(|f| \mid Z_d(T_m)) \in L^p(\mu_m)$ via conditional Jensen's inequality. Adjoin to $X_m^{\mathrm{Birk}}$ both the $T_m^{a_{m,j}}$-invariant $\mu_m$-conull set on which~\eqref{eq:cent-tail} holds at every iterate $T_m^{a_{m,j} n} x_m$ ($n \ge 0$, all $R \ge 1$, and all $d \ge 1$ for which $\E_{\mu_m}(f \mid Z_d(T_m)) = 0$) and the Birkhoff and conditional dominated convergence conditions for the $p$-th powers of the right-hand side of~\eqref{eq:cent-tail} over all $R, d \ge 1$.

In the telescoping bound~\eqref{eq:holder-tele}, use $f^{(R, d)}$ at the distinguished slot $(m, j)$ and ordinary truncations $f_{r, i}^{(R)}$ elsewhere. Replace all other entries while keeping $f$ fixed, and replace the distinguished slot last. Because $|f^{(R, d)}|$ never enters the remaining factors $M_{N, -(m_0, j_0)}$, inequality~\eqref{eq:holder-tele} holds with the distinguished remainder $|r^{(R)}|$ replaced by the right-hand side of~\eqref{eq:cent-tail}. By Theorem~\ref{thm:hk-bounded}, every bounded approximating average converges to $0$ against every $q$-step nilsequence $(u_n)$. We multiply the vanishing tail error by $\sup_n |u_n|$ and let $R \to \infty$ to obtain vanishing across the full H\"older range~\eqref{eq:holder-chain}, including $p = 1$.

At $M = 2, q = 0$, take a non-standard invertible ergodic target $(Y, \nu, S)$ and $g_i \in L^{q_i}(\nu)$. Coding the countable family of truncations $\{g_i^{(R)}\}_{1 \le i \le K,\, R \ge 1}$ into a standard invertible ergodic two-sided shift factor $\mathcal{F}_0$ containing $g_1, \dots, g_K$ gives $Z_K(\mathcal{F}_0) \subseteq Z_K(S)$ and preserves $\E_\nu(g_j \mid Z_K(\mathcal{F}_0)) = 0$. The target $Z_K(S)$ claim therefore extends to the full H\"older range. The unimodular constructions of Theorem~\ref{thm:hk-bounded} already prove optimality throughout this range. This completes the proofs of Theorems~\ref{thm:two-sys}, \ref{thm:iterated}, and~\ref{thm:hk-orders} and Corollary~\ref{cor:open-probs}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:two-sys}--\ref{thm:hk-orders} close the universal return times problem for arbitrary linear recurrence across finite chains within the complete H\"older duality range $\sum_{m=1}^M \sum_{j=1}^{J_m} 1/p_{m,j} \le 1$. For chains of $M \ge 2$ systems, they also identify the exact sharp Host--Kra characteristic-factor orders
\[
d_m = q + \sum_{r=m}^M J_r - \1_{\{m=1\}}
\]
at every stage. Three natural frontiers remain open.

First, our H\"older truncation in \S\ref{subsec:general-reductions} uses normalized counting-measure H\"older bounds and therefore stops at the duality boundary $\sum_{m,j} 1/p_{m,j} = 1$. Pushing universal multilinear return times into the break-of-duality range $\sum_{m,j} 1/p_{m,j} > 1$ (see~\cite[Footnote~1]{AFM25}) will require genuine multilinear maximal estimates beyond Birkhoff's theorem.

Second, all progressions here are linear ($a_{m,j} n$) along a single transformation per stage and averaged along standard intervals $\{0, \dots, N-1\}$. Extending the weighted selected-law reduction of \S\ref{sec:distal-reduction} and the commuting-action direction change of \S\ref{subsec:closure-b} to polynomial iterates, commuting multi-transformation actions at a single stage, or general tempered F\o lner sequences on amenable and nilpotent groups~\cite{ZK13,ZK14} remains open. It also remains open whether the sharpness in Theorem~\ref{thm:hk-orders}(2) can be witnessed by non-adaptive target systems chosen independently of $x_1, \dots, x_{m-1}$.

Third, our arguments rely on weak-$*$ compactness for selected laws and transfinite distal towers, so they give no quantitative control on oscillations or variational norms. Proving $r$-variational or jump-inequality bounds for multilinear universal return times even at $(J, K) = (1, 2)$ is a natural next step.

\appendix
\section{Self-contained distal towers and orthonormal fiber bases}\label{app:distal-towers}

In this appendix we provide self-contained proofs of the three Furstenberg--Zimmer structural lemmas~\cite{Fur77,Zim76} used in \S\S\ref{sec:source-machinery}--\ref{sec:transfer-closure}.

\begin{lemma}[Self-contained Furstenberg--Zimmer dichotomy]\label{lem:fz-dichotomy}
Let $\pi : (Y, \mathcal{C}, \nu, S) \to (A, \mathcal{A}, \nu_A, S)$ be a factor map between ergodic invertible standard probability-preserving systems. If $Y \to A$ is not relatively weakly mixing, then $L^2(Y, \nu) \ominus L^2(A, \nu_A)$ contains a nonzero closed $S$-invariant $L^\infty(A)$-submodule of finite constant fiber rank $d \ge 1$. Consequently, every ergodic invertible standard system admits a maximal distal factor $D(Y, S)$ over which $Y \to D(Y, S)$ is relatively weakly mixing (compare~\cite{Fur77,Zim76}).
\end{lemma}

\begin{proof}
Disintegrate $\nu = \int_A \nu_a\, d\nu_A(a)$ and form the relative square $\nu \otimes_A \nu = \int_A (\nu_a \otimes \nu_a)\, d\nu_A(a)$. Since $Y \to A$ is not relatively weakly mixing, choose an $(S \times S)$-invariant function $H_0 \in L^2(\nu \otimes_A \nu)$ not $A$-measurable, and put $H_1 := H_0 - \E(H_0 \mid A) \ne 0$. At least one of the two Hermitian kernels
\[
\frac{1}{2}\bigl(H_1(y, y') + \overline{H_1(y', y)}\bigr), \qquad \frac{1}{2i}\bigl(H_1(y, y') - \overline{H_1(y', y)}\bigr)
\]
is nonzero in $L^2(\nu \otimes_A \nu)$. Call it $H$; then $H$ is $(S \times S)$-invariant and satisfies $H(y', y) = \overline{H(y, y')}$.

The marginal $u(y) := \int_Y H(y, y')\, d\nu_{\pi(y)}(y')$ is $S$-invariant on $Y$, hence constant $\nu$-a.e.\ by ergodicity. Since $\int u\, d\nu = \int H\, d(\nu \otimes_A \nu) = 0$, we have $u = 0$ $\nu$-a.e. In the same way, $\Phi(a) := \iint |H|^2\, d(\nu_a \otimes \nu_a)$ is $S$-invariant on $A$ and equals $c := \|H\|_{L^2(\nu \otimes_A \nu)}^2 > 0$ for $\nu_A$-a.e.\ $a$. For $\nu_A$-a.e.\ $a$, the self-adjoint Hilbert--Schmidt operator
\[
(K_a f)(y) := \int_Y H(y, y') f(y')\, d\nu_a(y')
\]
on $L^2(\nu_a)$ satisfies $U_a K_{Sa} U_a^{-1} = K_a$, where $U_a f = f \circ S$. By ergodicity of $A$, for every integer $m \ge 2$ the measurable $S$-invariant trace $\tr(K_a^m) = \int \cdots \int H(y_1, y_2)\cdots H(y_m, y_1)\, d\nu_a^{\otimes m}$ is constant $\nu_A$-a.e. By Weierstrass, these moments determine the finite discrete measure $\sum_j \lambda_j(a)^2 \delta_{\lambda_j(a)}$ on $[-\sqrt{c}, \sqrt{c}]$, so the nonzero eigenvalues and multiplicities of $K_a$ are constant $\nu_A$-a.e.

Since $\tr(K_a^2) = c > 0$, $K_a$ has a nonzero real eigenvalue $\lambda$ of constant finite multiplicity $1 \le d \le c/\lambda^2$, isolated from the rest of the spectrum. Pick real polynomials $p_n(t)$ uniformly bounded on $[-\sqrt{c}, \sqrt{c}]$ converging pointwise to $\1_{\{\lambda\}}(t)$ on the spectrum of $K_a$. The spectral projections $P_{\lambda, a} := \lim_{n \to \infty} p_n(K_a)$ vary measurably in $a$. We apply $P_{\lambda, a}$ to a countable $L^2$-dense family $\{w_k\}_{k \ge 1} \subset L^2(Y, \nu)$ to get measurable elements of
\[
\mathcal{M} := \bigl\{f \in L^2(Y, \nu) : K_a f_a = \lambda f_a \text{ for } \nu_A\text{-a.e.\ } a\bigr\}
\]
spanning each fiber eigenspace $\mathcal{M}_a$. Thus $\mathcal{M}$ is a nonzero closed $S$-invariant $L^\infty(A)$-submodule of constant fiber rank $d \ge 1$, orthogonal to $L^2(A)$ since $K_a(1) = u = 0$.

Now let $Y_\alpha$ be any factor of $Y$, and let $\mathcal{U}_\alpha$ be the union of all closed $S$-invariant finite-rank $L^\infty(Y_\alpha)$-submodules of $L^2(Y, \nu)$. By Lemma~\ref{lem:fiber-basis}(1)--(2) below (assuming neither compactness of $Y \to Y_\alpha$ nor $Z_\infty \subseteq Y_\alpha$), every element of $\mathcal{U}_\alpha$ is approximated in $L^2$ by bounded elements of $\mathcal{U}_\alpha$. Given two modules $\mathcal{M}, \mathcal{N}$ in $\mathcal{U}_\alpha$ with bounded fiberwise orthonormal bases $\{e_r\}$ and $\{e'_s\}$, the $L^2$-closed $L^\infty(Y_\alpha)$-modules spanned by $\{e_r e'_s\}$ and by $\{\overline{e_r}\}$ are again $S$-invariant of finite fiber rank. Hence $\mathcal{U}_\alpha \cap L^\infty(Y, \nu)$ is a unital $S$-invariant $^*$-subalgebra of $L^\infty(Y, \nu)$. Its $L^2$-closure equals $L^2(Y_{\alpha+1}, \nu)$ for a unique $S$-invariant factor $Y_{\alpha+1} \supseteq Y_\alpha$ with $Y_{\alpha+1} \to Y_\alpha$ compact. Taking joins at limit ordinals, separability of $L^2(Y, \nu)$ forces stabilization at a countable ordinal $\eta$, which gives a distal factor $D(Y, S) = Y_\eta$ with $Y \to Y_\eta$ relatively weakly mixing. By relative disjointness~\cite[(2.6)]{GHWXZ26} (or by relativizing its distal tower over $Y_\eta$), every distal factor $D'$ of $Y$ lies in $Y_\eta$, so $D(Y, S)$ is maximal.
\end{proof}

\begin{lemma}[Relativized distal tower over $Z_\infty$]\label{lem:rel-tower}
Let $(Y, \mathcal{C}, \nu, S)$ be an ergodic invertible distal standard system and put $Z_\infty := Z_\infty(Y, S) \subseteq \mathcal{C}$. There exist a countable ordinal $\eta$ and an increasing tower of $S$-invariant factors $\{\widetilde{Y}_\alpha\}_{\alpha \le \eta}$ with $\widetilde{Y}_0 = Z_\infty$, $\widetilde{Y}_\eta = Y$, $\widetilde{Y}_{\alpha+1} \to \widetilde{Y}_\alpha$ compact for every $\alpha < \eta$, and $\widetilde{Y}_\lambda = \bigvee_{\alpha < \lambda} \widetilde{Y}_\alpha$ at every limit ordinal $\lambda \le \eta$.
\end{lemma}

\begin{proof}
Start from a countable distal tower $\{Y_\alpha\}_{\alpha \le \eta}$ between the trivial factor $Y_0$ and $Y_\eta = Y$, and set $\widetilde{Y}_\alpha := Y_\alpha \vee Z_\infty$. Whenever $\mathcal{M} \subset L^2(Y_{\alpha+1})$ is a finite-rank $S$-invariant $L^\infty(Y_\alpha)$-module, the $L^2$-closure of $L^\infty(\widetilde{Y}_\alpha) \cdot \mathcal{M}$ is a finite-rank $S$-invariant $L^\infty(\widetilde{Y}_\alpha)$-module of no larger rank. Since products $f \cdot \varphi$ ($f \in L^\infty(Y_{\alpha+1})$, $\varphi \in L^\infty(Z_\infty)$) span a dense subspace of $L^2(\widetilde{Y}_{\alpha+1})$, every step $\widetilde{Y}_{\alpha+1} \to \widetilde{Y}_\alpha$ is compact.
\end{proof}

\begin{lemma}[Bounded orthonormal fiber bases and $Z_\infty$-orthogonality]\label{lem:fiber-basis}
Let $\pi : (Y, \mathcal{C}, \nu, S) \to (A, \mathcal{A}, \nu_A, S)$ be a factor map of ergodic invertible standard systems.
\begin{enumerate}
\item Every closed $S$-invariant $L^\infty(A)$-submodule $\mathcal{M} \subset L^2(Y, \nu)$ of finite fiber rank has constant rank $d \ge 0$ and admits measurable functions $e_1, \dots, e_d \in \mathcal{M}$ satisfying $\E(e_r \overline{e_s} \mid A) = \delta_{r,s}$ $\nu_A$-a.e., $g = \sum_{r=1}^d \E(g \overline{e_r} \mid A) e_r$ for every $g \in \mathcal{M}$, and
\begin{equation}\label{eq:unitary-norm}
\sum_{r=1}^d |e_r(y)|^2 = d \qquad \text{for } \nu\text{-a.e.\ } y \in Y,
\end{equation}
so $\|e_r\|_\infty \le \sqrt{d}$.
\item For every $g \in L^\infty(Y, \nu)$, its orthogonal projection $P_{\mathcal{M}} g = \sum_{r=1}^d \E(g \overline{e_r} \mid A) e_r$ satisfies $\|P_{\mathcal{M}} g\|_\infty \le \sqrt{d}\|g\|_\infty$.
\item Assume in addition that $Y \to A$ is compact. Then bounded elements of finite-rank $S$-invariant $L^\infty(A)$-submodules are dense in $L^2(Y, \nu)$. If $Z_\infty(Y, S) \subseteq A$ and $g \in L^\infty(Y, \nu)$ satisfies $\E(g \mid Z_\infty) = 0$, then for every $\varepsilon > 0$ there exist a finite-rank $S$-invariant $L^\infty(A)$-submodule $\mathcal{N}$ and $\tilde{g} \in \mathcal{N} \cap L^\infty(Y, \nu)$ with $\|\tilde{g} - g\|_{L^2(\nu)} < \varepsilon$ and $\E(\tilde{g} \mid Z_\infty) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), pick a countable sequence $\{h_k\}_{k \ge 1} \subset \mathcal{M}$ dense in $\mathcal{M}$ in $L^2(Y, \nu)$ (or a finite generating set over $L^\infty(A)$ when one exists). By $S$-invariance and ergodicity of $A$, the fiber dimension $d(a) = \dim \overline{\spn}\{h_k\} \subset L^2(\nu_a)$ is a constant $d \ge 0$ $\nu_A$-a.e. If $d \ge 1$, enumerate all $d$-element index subsets $I_1, I_2, \dots$, form the conditional Gram matrix
\[
G^{(r)}(a) := \bigl(\E(h_p \overline{h_q} \mid A)(a)\bigr)_{p,q \in I_r}, \qquad \Delta_r(a) := \det G^{(r)}(a),
\]
and disjointify the covering sets $B_r = \{\Delta_r > 0\}$ via $A_r := B_r \setminus \bigcup_{s < r} B_s$. Algebraic Gram--Schmidt with respect to $\E(u\overline{v} \mid A)$ on each $A_r$ glues together measurable functions $e_1, \dots, e_d$ satisfying $\E(e_p \overline{e_q} \mid A) = \delta_{p,q}$ $\nu_A$-a.e. Finite sums over $r \le R$ on $\{\Delta_r \ge 1/M,\; \max_{p,q \in I_r} |G^{(r)}_{p,q}| \le M\}$ give bounded $L^\infty(A)$-combinations inside $\mathcal{M}$, and dominated convergence yields $e_p \in \mathcal{M}$. The expansion
\[
e_p \circ S = \sum_{q=1}^d u_{p,q}(\pi(y)) e_q(y)
\]
produces a $d \times d$ matrix $U(a)$ satisfying $U(a)U(a)^* = I_d$. Because $S$ is invertible and $U(a)$ is finite-dimensional, $U(a)$ is unitary, so $e_q \circ S^{-1} = \sum_{p=1}^d \overline{u_{p,q} \circ S^{-1}}\, e_p \in \mathcal{M}$ and $\mathcal{M}$ is $S^{-1}$-invariant. Thus $\Phi(y) := \sum_{p=1}^d |e_p(y)|^2$ is $S$-invariant, hence constant $\nu$-a.e.\ by ergodicity of $Y$, with value $\int \Phi\, d\nu = d$. This proves~\eqref{eq:unitary-norm}.

For (2), conditional Bessel's inequality and Cauchy--Schwarz give
\[
|P_{\mathcal{M}} g(y)| \le \E(|g|^2 \mid A)^{1/2} \Phi(y)^{1/2} \le \sqrt{d}\, \|g\|_\infty.
\]
For (3), a finite sum of finite-rank invariant submodules lies inside a single closed finite-rank invariant submodule, establishing $L^2$-density. When $\E(g \mid Z_\infty) = 0$, choose $\mathcal{M}$ with $\|P_{\mathcal{M}} g - g\|_2 < \varepsilon$, set $\mathcal{N} := \overline{\mathcal{M} + L^2(A)\cdot 1}$, and put $\tilde{g} := P_{\mathcal{M}} g - \E(P_{\mathcal{M}} g \mid Z_\infty)$. Since $Z_\infty \subseteq A$, we have $\E(P_{\mathcal{M}} g \mid Z_\infty) \in L^\infty(A)\cdot 1 \subset \mathcal{N}$, so $\tilde{g} \in \mathcal{N} \cap L^\infty(Y, \nu)$, $\E(\tilde{g} \mid Z_\infty) = 0$, and $\|\tilde{g} - g\|_2 \le \|P_{\mathcal{M}} g - g\|_2 < \varepsilon$.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}